\pdfoutput=1
\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Ing}{\mathrm{Ing}}
\newcommand{\supp}{\operatorname{supp}}

\title[The Four-Slope Katz--Tao Sum--Difference Exponent]{The Four-Slope Katz--Tao Sum--Difference Exponent: Finite-Support Non-Attainment, Combinatorial-Entropic Reductions, and Linear-Rank Obstructions}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}
\thanks{ORCID: \href{https://orcid.org/0009-0006-0452-8314}{0009-0006-0452-8314}.}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
For a finitely supported random pair $(X,Y)$ in a discrete abelian group, set $D = H(X-Y)$ and $M = \max(H(X),H(Y),H(X+Y),H(X+2Y))$. The four-slope Katz--Tao sum--difference exponent $C_{3c} = \mathrm{SD}(\{0,1,2,\infty\};-1)$ is the supremum of $D/M$ over finitely supported $\Z^2$-laws with $M > 0$ ($C_{3c}^{\mathrm{all}} \ge C_{3c}$ over all discrete abelian groups); following Katz and Tao's (1999) bound $C_{3c}^{\mathrm{all}} \le 7/4$, December 2026 work established $1.699226404943128 < C_{3c} \le 4466/2553$ (Xu; Watson).

Every finite $\Z^2$-law with $1 < D/M \le 1.707036313$ admits a strict support-enlarging improvement, two $73$- and $75$-atom laws obey dimension-free $\chi^2$ product curvature (gap $1/256$), and $2$-torsion forces $w_y + w_s \ge 1$ on all-group weights. A four-corner cycle bound proves $D/M < 7/4$ pointwise ($< 3/2$ on zero self-glue), Lean~4 verifies a three-row multiplicity bound, and rectangle overlap obeys $F^{-11/2} \le \rho(E) \le F^{-1/6}$ ($F = N^{7/4}/|E|$). Integer parabolas give $G_{\square} < \ln 16$ with $D/M > 1.5337875$, one-corner rigidity forces $D/M \to 1$ on independent $\Z$-boxes, sifted fans reach $N^{1/4}$, proper shadows of $\mathcal{U}_{\Z}$ contain $[\alpha,1]^d$ ($\alpha = 1/\log_2(2\sqrt{3})$), exponent-$4$ groups ($4G=\{0\}$) satisfy $C_{3c}(G) \le 5/3$ ($32$-atom sharp) while $8G=\{0\}$ and $722$-flat $\Z$-module models hit $7/4$, and binary-residue Gaussian lifts cap at $(2\log_2 5 + 1)/(\log_2 5 + 1)$ while a pure $2$-adic $(\Z/2\Z)^n\times(\Z/4\Z)^{r_4}$ syndrome lift exceeds $1.6992261807$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Partial sum--difference exponents originated in Bourgain's work on the Kakeya conjecture~\cite{Bourgain1999} and Katz and Tao's arithmetic projection framework~\cite{KatzTao1999,KatzTao2002}; see Gyarmati, Hennecart, and Ruzsa~\cite{GHR2007}, Lemm~\cite{Lemm2015}, and Green and Ruzsa~\cite{GreenRuzsa2019} for systematic developments. Given rational slopes $R \subset \Q \cup \{\infty\}$ and a target slope $s_0 \notin R$, the constant $\mathrm{SD}(R; s_0)$ governs how large the partial image along $s_0$ of a bipartite graph $\mathcal{G} \subseteq A \times B \subset \R^2$ can be when the images along all slopes in $R$ have cardinality at most $N$.

For the four-slope set $R = \{0, 1, 2, \infty\}$ and target slope $s_0 = -1$ (tracked as Problem~$3\mathrm{c}$ in Tao's optimization benchmark~\cite{TaoOpt3c}, with projection conventions $\pi_r(a,b) = a + rb$ for finite $r \in \Q$ and $\pi_\infty(a,b) = b$), write $A \stackrel{\mathcal{G}}{\pm} rB := \{a \pm rb : (a,b) \in \mathcal{G}\}$. The constant $C_{3c} := \mathrm{SD}(\{0,1,2,\infty\}; -1)$ is the smallest exponent such that
\begin{equation}\label{eq:c3c-comb}
  \bigl|A \stackrel{\mathcal{G}}{-} B\bigr| \;\le\; \max\bigl(|A|,\, |B|,\, \bigl|A \stackrel{\mathcal{G}}{+} B\bigr|,\, \bigl|A \stackrel{\mathcal{G}}{+} 2B\bigr|\bigr)^{C_{3c}}
\end{equation}
for all finite nonempty $A, B \subset \R$ and $\mathcal{G} \subseteq A \times B$ (equivalently $A, B \subset \Z$, by applying a $\Q$-linear functional on $\operatorname{span}_{\Q}(A \cup B)$ that avoids the finitely many collisions among distinct values of the five projections and clearing denominators). By the typical-type-class equivalence of Green and Ruzsa~\cite[\S 2]{GreenRuzsa2019}, $C_{3c}$ coincides with the entropic supremum
\begin{equation}\label{eq:c3c-ent}
  C_{3c} \;=\; \sup_{(X,Y)} \frac{H(X - Y)}{\max\bigl(H(X),\, H(Y),\, H(X + Y),\, H(X + 2Y)\bigr)}
\end{equation}
over finitely supported $\Z^2$-valued random pairs $(X,Y)$ with $\max\bigl(H(X),H(Y),H(X+Y),H(X+2Y)\bigr) > 0$. Allowing $(X,Y)$ in~\eqref{eq:c3c-ent} to take values in $G \times G$ for an arbitrary discrete abelian group $G$ defines the all-group constant $C_{3c}^{\mathrm{all}} \ge C_{3c}$. For any abelian group $G$, we write $G[2] := \{x \in G : 2x = 0\}$ for its $2$-torsion subgroup.

In 1999, Katz and Tao~\cite{KatzTao1999} proved $C_{3c} \le C_{3c}^{\mathrm{all}} \le 7/4 = 1.75$ using the weighted projection bound with weights $(\tfrac12, \tfrac12, \tfrac12, \tfrac14)$ on $(X, Y, X+Y, X+2Y)$. Over $\Z$, lower bounds have progressed from $1.61226$~\cite{Lemm2015} and $1.668$~\cite{GGSWT2025} through recent finite-support entropy certificates: $1.67473389$ on $26$ atoms~\cite{Griego2026}, $1.6747338950208249$ on $95$ atoms~\cite{MI2026}, $1.6747338950414058$ on $147$ atoms~\cite{Lin2026,Toledo2026a}, $1.67489421130711622876434373706$ on $51+47$ two-factor atoms~\cite{Jaswal2026,Toledo2026b}, and Pinho's $71+71$-atom bound~\cite{Pinho2026c}
\[
  C_{3c} \;>\; 1.6748942113071162302168908054267773235059960164986
\]
(subsequently extended along the same two-factor support family to $73+75$ atoms in Theorem~\ref{thm:z-lower}, independently replayed in~\cite{Kawane2026}, and further to $81+79$ and $111+109$ atoms~\cite{Tiruviluamala2026a,Seelman2026,Tiruviluamala2026b}; see also~\cite{PohoataZakharov2024,Tao2025} for homogeneous and rational-complexity sum--difference asymptotics).
In the sibling benchmarks $C_{3a}$ (Gyarmati--Hennecart--Ruzsa sum--difference, classical bound $4/3$) and $C_{3b} = \mathrm{SD}(\{0,1,\infty\};-1)$ (three-slope Katz--Tao, classical bound $11/6$), classical upper bounds were recently broken using two-copy Mat\'u\v{s}--Csirmaz non-Shannon cuts~\cite{Kleinwaks2026c,Eriksson2026} and seven-vertex conditional-copy exchangeability with non-Shannon cuts~\cite{Farnamfar2026,Iqbal2026f,Dimitrov2026}, while on the lower-bound side high-dimensional Euclidean-ball parity slicing with a shared modular hash raised $C_{3b} \ge \log_2(2\sqrt{3}) \approx 1.79248125$~\cite{Singletaps2026}. Following the initial December~21 release of this paper, two major advances reshaped the torsion-free $C_{3c}$ window: on December~22, Xu~\cite{Xu2026} combined wide discrete binomial noise over a Slepian--Wolf $(\Z/2\Z)^n \times (\Z/4\Z)^{r_4} \times (\Z/5\Z)^{r_5}$ residue code with random linear hash amplification $\Phi(M,D,J) = (2D-J)/(M+D-J)$ to prove $C_{3c} > 1.699226404943128$ (alongside a quantitative $O(1/\log N)$ single-set version of Theorem~\ref{thm:selfglue}(i) and upper bounds for lifted-Gaussian classes); and on December~23--24, Watson~\cite{Watson2026a,Watson2026b} broke the torsion-free $7/4$ barrier, first via non-Shannon conditional-copy graphs ($C_{3c} \le 603/344$, then $477/272$) and then via a pure-Shannon doubled-collision tree over equal-sum bridge labels $x - y \pm y'$ to prove $C_{3c} \le 4466/2553 \approx 1.74931453$ (with torsion-free weights $w = (1298,1255,1271,642)/2553$ satisfying $w_y + w_s = 2526/2553 < 1$). Because division by~$2$ fails in the presence of $2$-torsion (where Theorem~\ref{thm:finab}(i) forces $w_y + w_s \ge 1$), whether $C_{3c}^{\mathrm{all}} < 7/4$ holds---and whether $C_{3c} < C_{3c}^{\mathrm{all}}$---remains open.

\subsection{Main results and reader's guide}
\label{subsec:main-results}

Our results organize around four complementary phenomena governing $C_{3c} \in (1.699226404943128,\allowbreak 4466/2553]$ and $C_{3c}^{\mathrm{all}} \in (1.699226404943128, 7/4]$:

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=*]
  \item \textbf{Support-enlarging improvement vs.\ fixed-support product rigidity, and torsion lower bounds and weight floors (Sections~\ref{sec:constructions}--\ref{sec:rigidity}).} After proving that the suprema of $D/M$ over difference-injective laws ($Q_{\mathrm{dec}} = 0$) equal $C_{3c}$ and $C_{3c}^{\mathrm{all}}$ (Lemma~\ref{lem:qdec-zero}), we show in Theorem~\ref{thm:nonattainment} that \emph{every} finitely supported $\Z^2$-law with $1 < D/M \le 1.707036313$ admits a strict finite improvement by adjoining fresh boundary differences (so no finite $\Z^2$-law attains $C_{3c}$ if $C_{3c} \le 1.707036313$). Extending Pinho's $71+71$-atom laws~\cite{Pinho2026c} by $\pm(26,-10)$ and $\pm(22,-14),\pm(22,-16)$ to $73$ and $75$ atoms certifies the $50$-digit lower bound~\eqref{eq:z-enclosure} on $C_{3c}$ (Theorem~\ref{thm:z-lower}, gain $\approx +7.4002 \times 10^{-42}$). Conversely, on the fixed support of any $k$-fold product $P$ ($k \ge 1$) of these $73$- and $75$-atom laws, exact Bareiss integer elimination certifies a dimension-independent Hessian spectral gap $\delta = 1/256$ and local upper envelope $R_{w^*}(Q) \le k \cdot 10^{-48} - \frac{1}{1024}\chi^2(Q\Vert P)$ for $\|dQ/dP - 1\|_\infty \le 1/1024$ (Theorem~\ref{thm:curvature}), while Proposition~\ref{prop:chain-rule} bounds fixed-price reduced cost ($w \in [0,\infty)^4$) under one-way conditioning over difference-injective first stages. Over discrete abelian groups with $G[2] \ne \{0\}$, $2$-torsion forces $w_y + w_s \ge 1$ in every all-group weighted inequality and yields $C_{3c}^{\mathrm{all}} \ge 1.6780073994137329$ (Theorem~\ref{thm:finab}).
  \item \textbf{Four-corner rectangle/cycle bounds, universal finite non-attainment at $7/4$, and overlap equivalence (Sections~\ref{sec:combinatorial}--\ref{sec:selfglue}).} For any finite nonempty difference-injective $E \subset \Z^2$ of size $L = N^{7/4}/F$ (defined in Section~\ref{sec:combinatorial}), Theorem~\ref{thm:kt4} (formalized in Lean~4) proves that at least $L/2$ differences $d$ admit, separately in each row, at least $N/(2K^2)$ shifts $t \in \mathcal{T}$ satisfying $R_1(2d+t) \ge L/(32NK^2)$, $R_2(d+t) \ge L/(32NK^2)$, and $R_3(d+2t) \ge L/(32NK^2)$ ($K = 4096 F^2$). Theorem~\ref{thm:bohr} and Proposition~\ref{prop:two-block} establish conditional circularity of $\min_i M_i \le C K^q N^{7/4-\eta}$ ($0 \le q \le 25.5$) in $F \le N^{1/100}$ given any seed with $L_0 > N_0^{1.74}$ and unconditionally refute $\min_i M_i \le C K^2 N^{7/4-\eta}$ in every window $F \le N^\kappa$ with $\kappa > 0.07511$. Passing to four-edge ordered rectangles in $E^4$ yields the injective reversible code $t_h - y_f - 2y_g = d_e$, a tensor-multiplicative three-row overlap statistic satisfying $F^{-11/2} \le \rho(E) \le F^{-1/6}$---establishing that a uniform power saving $\exists\, C_0,\sigma > 0\ \forall E : \rho(E) \le C_0 N^{-\sigma}$ is \emph{equivalent} to $C_{3c} < 7/4$---and $2 \times 2$ common-$C$ bipartite square counts (Theorem~\ref{thm:rectangles}). Entropically, the same four-corner code refines Katz--Tao's weighted bound to $4D + 3Q_{\mathrm{dec}} + \max(I_{s\text{-}x\text{-}s}, I_{x\text{-}s\text{-}x}) \le 2H_x + 2H_y + 2H_s + H_t \le 7M$ (Theorem~\ref{thm:selfglue}), proving that \emph{no} finitely supported law with $M > 0$ in \emph{any} discrete abelian group attains $D/M = 7/4$; moreover, on the exact zero-glue slice ($I_{\mathrm{self}} = 0$) every finitely supported law with $M > 0$ in \emph{any} discrete abelian group satisfies $D/M < 3/2$ strictly, whereas across finite abelian groups an affine-plane incidence family $Z_q$ achieves $D/M = 3/2$ with $I_{\mathrm{self}}/M = 1/(2q) \to 0$.
  \item \textbf{Finite-field linear-rank obstructions at $7/4$ (Section~\ref{sec:polymatroid}).} Over $\mathbb{F}_{10007}$ (where $2$ and $3$ are invertible), an explicit $12$-dimensional subspace model realizes the $106$-flat $\Q$-closed lattice of the minimal four-slope page $M_4^*$ at $7/4$, absorbs $201$ of $203$ unanchored cross-forms in $[-2,2]^4$ individually on a fixed draw, and absorbs both remaining exceptions $(\Delta_y, w_3)$ simultaneously on an $(A,B)$-swap involution-aligned draw (Theorem~\ref{thm:m4-linear}). For arbitrary numbers of independent copies, a $7$-dimensional Vandermonde block construction over $\mathbb{F}_{10007}^{7k}$ satisfies all scalar rational determinations, copy permutations, universal homogeneous information inequalities, $\mathbb{F}_{10007}$-valid linear-rank inequalities (including Ingleton), and scalar conditional Katz--Tao cuts at $7/4$, while Möbius cross-ratio inspection excludes projective $\mathrm{GL}_2(\Q)$ selector symmetries fixing target slope $-1$ (Theorem~\ref{thm:vandermonde-7d}). Finally, a non-generic subspace model in $\mathbb{F}_{10007}^{20}$ satisfies the frozen $2 \times 2$ common-$C$ rectangle-square relaxation at deficit $\gamma = 0$, isolating four broader target-cell conditional Katz--Tao cuts omitted by the frozen generator rules (Theorem~\ref{thm:square-20d}).
  \item \textbf{Rectangle-excess separation, one-corner decoder rigidity, sifting and shared-hash obstructions, the arithmetic entropy body, $2$-power filtration dichotomy, and lifted syndrome decomposition (Section~\ref{sec:separations}).} Optimizing over all four-corner couplings $\Pi_4(Z)$ defines the rectangle excess $G_{\square}(Z) \ge I_{\mathrm{self}}(Z)$, whose small-excess integer ceiling $R_{\square}^{\Z}$ satisfies $R_{\square}^{\Z} < 7/4 \iff R_{\mathrm{self}}^{\Z} < 7/4 \iff C_{3c} < 7/4$ (hence both $R_{\square}^{\Z}$ and $R_{\mathrm{self}}^{\Z}$ lie strictly below $7/4$ by~\cite{Watson2026b}). Although arboricity-$k$ graphs obey $G_{\square}(Z) \ge Q_{\square}(Z) - \ln(4k)$ ($Q_{\square} = D - H_y - \tfrac12 H_t$) and $G_{\square}$ is non-decreasing under arbitrary local endpoint refinements (unlike normalized $4$-cycle counts, which drop on a variable-fiber $\mathbb{F}_{13}$ lift), stepped $4\times 4$ ($C_4$-free) and field-compressed $8\times 4$ integer parabolas achieve $I_{\mathrm{self}}(Z_m) \le G_{\square}(Z_m) < \ln 16$ with $\lim D(Z_m)/M(Z_m) > 1.5337875 > 3/2$ (within a restricted family capped at $5/3$), unconditionally refuting $I_{\mathrm{self}}(Z) \ge c_0(D - \tfrac32 M)_+$ and $G_{\square}(Z) \ge c_0 Q_{\square}(Z)_+$ over $\Z^2$ (Theorem~\ref{thm:rect-excess}). On the complementary decoded-triple correlation $\tau_{\square}(Z)$, enforcing one corner marginal defines $K_{\mathrm{type}}^{(1)}(Z) \le \tau_{\square}(Z)$, which obeys quotient parity lower bounds and forces $D/M \to 1$ across all independent difference-injective $\Z$-boxes via a factor-of-two removal lemma, though growing $[2m+3]\times [2]$ alphabets achieve $G_{\square}=0$, $K_{\mathrm{type}}^{(1)} < 8\ln 2$, and $D - M \to \infty$ (Theorem~\ref{thm:one-corner}). Proposition~\ref{prop:sift-fiber} constructs difference-injective sets $E_{\mathrm{sift}} \subset \Z^2$ realizing full $r = N^{1/4}$ single-fiber decoded-triple sifted fans with $|T_{\mathrm{common}}| = N$ and all four projections $O(N)$, while Proposition~\ref{prop:hash-4slope} proves that the fourth slope caps shared-hash Euclidean-ball covariance determinants at $1/4$ (rates $1$ mod~$2$ and $2 - \ln 2/\ln 3 \approx 1.36907$ mod~$3$) and certifies $107$-flat $4$-cycle Shannon feasibility at $7/4$. Inside the closed convex normalized entropy body $\mathcal{U}_{\Z} \subseteq [0,1]^4$ of difference-injective $\Z^2$-laws, Theorem~\ref{thm:entropy-body} transfers parity-unique three-slope triples~\cite{Singletaps2026} across all four projection omissions to embed $[\alpha, 1]^4 \setminus \{(\alpha,\alpha,\alpha,\alpha)\}$ ($\alpha = 1/\log_2(2\sqrt{3}) \approx 0.557886 < 4/7$) into $\mathcal{U}_{\Z}$---so every proper coordinate shadow contains $[\alpha, 1]^J$, every optimal normalized dual vector obeys $\bar{w}_\pi \ge (\rho - \alpha)/(1 - \alpha) > 0.030631$ ($> 0.031138$ via $\rho \ge 2553/4466$~\cite{Watson2026b}) and $\bar{w}_{\pi_1} + \bar{w}_{\pi_2} \ge 2\rho - 1 \ge 1/7$ ($\ge 320/2233$), forcing four-way asymptotic balance $u(Z_k) \to (\rho,\rho,\rho,\rho)$, and every unbalanced finite $\Z^2$-law admits a strict finite improvement that is \emph{exactly balanced} ($H_x = H_y = H_s = H_t$). Finally, Theorem~\ref{thm:filtration-2power} establishes a sharp $2$-power torsion dichotomy---every abelian group with $4G=\{0\}$ obeys $3D + Q_{\mathrm{dec}} \le H_x + H_y + 2H_s + H_t \le 5M$, with $D/M = 5/3$ attained pointwise on $32$ atoms in $(\Z/4\Z)^3$, whereas $8G=\{0\}$ ($28$ submodules) and general $\Z$-module $(X,S)$-rectangles ($722$ flats) admit explicit Ingleton-feasible polymatroid witnesses at $7/4$---and Proposition~\ref{prop:lifted-backbone} proves that binary-residue ($2\mathcal{G}=\{0\}$) Gaussian lifts cap sharply at $(2\log_2 5 + 1)/(\log_2 5 + 1) \approx 1.6989700043$ across all $u^2 + v^2 < 1$ while a one-parameter pure $2$-adic $(\Z/2\Z)^n \times (\Z/4\Z)^{r_4}$ syndrome lift already achieves $C_{3c} > 1.6992261807$ ($> 99.91\%$ of the post-binary gain in~\cite{Xu2026}).
\end{enumerate}

Using the notation of Section~\ref{sec:prelims} ($H_\pi = H(\pi(Z))$, $M = \max_\pi H_\pi$, $D = H(X-Y)$, $Q_{\mathrm{dec}} = H(Z \mid X-Y)$, $R_w = D - \sum_\pi w_\pi H_\pi$ for $w \in [0,\infty)^4$), Section~\ref{sec:combinatorial} ($L = |E|$, $N = \max_\pi |\pi(E)|$, $F = N^{7/4}/L$, $K = 4096 F^2$), Section~\ref{sec:selfglue} ($I_{\mathrm{self}} = \tfrac12(I_{s\text{-}x\text{-}s} + I_{x\text{-}s\text{-}x})$), and Section~\ref{sec:separations} ($G_{\square}$, $Q_{\square} = D - H_y - \tfrac12 H_t$, $R_{\square}^{\Z}$, $K_{\mathrm{type}}^{(1)}$, $\mathcal{U}_{\Z}$, $\alpha = 1/\log_2(2\sqrt{3})$, $\rho = 1/C_{3c}$), Table~\ref{tab:summary} indexes the proved statements; full verification commands appear in Section~\ref{sec:repro}.

\begin{table}[ht]
\centering
\caption{Summary of proved bounds, reductions, and linear-rank obstructions.}\label{tab:summary}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}@{}}
\toprule
\textbf{Result} & \textbf{Domain} & \textbf{Proved Statement} \\
\midrule
$73+75$-atom rationalized truncation (Thm.~\ref{thm:z-lower}) & $\Z$ (torsion-free) & $C_{3c} > \text{lower endpoint of~\eqref{eq:z-enclosure}}$ (beats~\cite{Jaswal2026,Pinho2026c} by $\approx +1.45\cdot 10^{-18}$, $\approx +7.40\cdot 10^{-42}$) \\
Finite-abelian witness \& weight floors (Thm.~\ref{thm:finab}) & Discrete abelian $G$; $\lambda_{\mathrm{KT}}$ on $\Z^2$ & $C_{3c}^{\mathrm{all}} \ge 1.6780073994137329$; all-group weights obey $w_y + w_s \ge 1$; $\sup_{Z\text{ on }\Z^2,\,M>0} D/(\lambda_{\mathrm{KT}}\cdot H) > 1.6922150216249658$ \\
Two-stage chain-rule bound (Prop.~\ref{prop:chain-rule}) & Arbitrary abelian $G_1, G_2$ & For $w \in [0,\infty)^4$ and $Q_{\mathrm{dec}}(Z_1)=0$, $R_w(Z_1,Z_2) \le R_w(Z_1) + \max_{z_1\in\supp Z_1} R_w(Z_2 \mid Z_1=z_1)$ \\
Finite-support non-attainment (Thm.~\ref{thm:nonattainment}) & Finite laws on $\Z^2$ & Every finite $\Z^2$-law with $1 < D/M \le 1.707036313$ admits a strict finite improvement \\
All-$k$ product $\chi^2$ curvature (Thm.~\ref{thm:curvature}) & $73/75$-atom products $P$ on $\Omega$ & If $\|dQ/dP - 1\|_\infty \le 1/1024$ on $\Omega=\supp P$, $R_{w^*}(Q) \le k \cdot 10^{-48} - \chi^2(Q\Vert P)/1024$ (gap $1/256$) \\
Shared-difference triple multiplicity (Thm.~\ref{thm:kt4}) & Finite nonempty $d$-inj.\ $E \subset \Z^2$ & $\ge L/2$ differences $d$ admit $\ge N/(2K^2)$ shifts $t\in\mathcal{T}$ per row with $R_1(2d+t),R_2(d+t),R_3(d+2t) \ge \frac{L}{32NK^2}$ (Lean~4) \\
Bohr-hash \& base-$64$ splits (Thm.~\ref{thm:bohr}, Prop.~\ref{prop:two-block}) & Finite nonempty $d$-inj.\ $E \subset \Z^2$ & Refutes $\min_i M_i \le C K^2 N^{7/4-\eta}$ for $\kappa > 0.07511$ (cond.\ for $q\le 25.5$ at $\kappa=1/100$); $M_i = N^{3.39364682\dots+o(1)}$ at $F \asymp N^{0.15+o(1)}$ \\
Rectangle overlap \& $K_{2,2}$ squares (Thm.~\ref{thm:rectangles}) & Finite nonempty $d$-inj.\ $E \subset \Z^2$ & $F^{-11/2} \le \rho(E) \le F^{-1/6}$ ($\exists C_0,\sigma>0\,\forall E:\rho(E) \le C_0 N^{-\sigma} \iff C_{3c} < 7/4$); $\sum_C \#K_{2,2}(C) \ge N^{5-16\gamma}/256$ ($N>1$, $L'=N^{7/4-\gamma}$) \\
Subgroup \& four-corner cycle bounds (Prop.~\ref{prop:subgroup}, Thm.~\ref{thm:selfglue}) & Arbitrary abelian $G$ ($M > 0$) & Uniform finite-coset cap $3/2$ ($4/3$ if $G[2]=\{0\}$); $4D + 3Q_{\mathrm{dec}} + \max(I_{s\text{-}x\text{-}s},I_{x\text{-}s\text{-}x}) \le 2H_x+2H_y+2H_s+H_t \le 7M$; $D/M < 7/4$ ($<3/2$ if $I_{\mathrm{self}}=0$) \\
$\mathbb{F}_{10007}$ linear obstructions (Thms.~\ref{thm:m4-linear}--\ref{thm:square-20d}) & Subspace polymatroids & $\Q$-closed $M_4^*$ ($\dim 12$, joint $\Delta_y,w_3$), all-$k$ copies ($\dim 7k$, homog.\ entropic \& scalar KT), and frozen $2\times 2$ square ($\dim 20$) hit $7/4$ \\
Rectangle-excess separation (Thm.~\ref{thm:rect-excess}) & Discrete abelian $G$; parabolas on $\Z^2$ & $R_{\square}^{\Z} < 7/4 \iff C_{3c} < 7/4$; arboricity-$k$: $G_{\square} \ge Q_{\square} - \ln(4k)$; $G_{\square}$ refinement-monotone; $\Z^2$ parabolas give $R_{\mathrm{self}}^{\Z} \ge R_{\square}^{\Z} > 1.5337875$ (family cap $5/3$) \\
One-corner decoder rigidity (Thm.~\ref{thm:one-corner}) & Finite $d$-inj.\ laws on $\Z^2$ & Quotient parity floors; on all independent $\Z$-boxes, $K_{\mathrm{type}}^{(1)} = o(D) \implies D/M \to 1$; $[2m+3]\times [2]$ has $G_{\square}=0, K_{\mathrm{type}}^{(1)} < 8\ln 2, D - M \to \infty$ \\
Single-fiber sifting \& hash caps (Props.~\ref{prop:sift-fiber}, \ref{prop:hash-4slope}) & $E_{\mathrm{sift}} \subset \Z^2$; ball hash; $107$ flats & $E_{\mathrm{sift}}$ realizes $|B_c|=N^{1/4}$, $|T_{\mathrm{common}}|=N$ with $O(N)$ projections; $4$-slope ball-hash rate $\le 2 - \ln 2/\ln 3$; $107$-flat $4$-cycle hits $7/4$ \\
Arithmetic entropy body \& balancing (Thm.~\ref{thm:entropy-body}) & $\mathcal{U}_{\Z} \subseteq [0,1]^4$; finite $\Z^2$-laws & $[\alpha,1]^4 \setminus \{(\alpha)^4\} \subset \mathcal{U}_{\Z}$ (proper shadows $\supseteq [\alpha,1]^J$); optimal duals $\bar{w}_\pi > 0.030631$ ($>0.031138$), $\bar{w}_{\pi_1}+\bar{w}_{\pi_2} \ge 1/7$; exact finite balancing \\
$2$-power torsion dichotomy \& $\Z$-HNF rectangle (Thm.~\ref{thm:filtration-2power}) & $4G=\{0\}$; $8G=\{0\}$; all-group $\Z^4$ & $4G=\{0\} \implies 3D + Q_{\mathrm{dec}} \le H_x+H_y+2H_s+H_t \le 5M$ ($32$-atom sharp on $(\Z/4\Z)^3$); $28$-submod.\ $8G=\{0\}$ \& $722$-flat $\Z$-HNF Ingleton hit $7/4$ \\
Sharp binary lifted cap \& $2$-adic syndrome (Prop.~\ref{prop:lifted-backbone}) & $2\mathcal{G}=\{0\} + P_G(u,v)$; $(\Z/2\Z)^n\times(\Z/4\Z)^{r_4}$ & $\Phi \le \frac{2\log_2 5 + 1}{\log_2 5 + 1}$ across all $u^2+v^2<1$; $1$-param.\ pure $2$-adic syndrome lift gives $C_{3c} > 1.6992261807$ ($>99.91\%$ of~\cite{Xu2026} gain) \\
\bottomrule
\end{tabular}
\end{table}

\begin{conjecture}[All-group gap below $7/4$ and optimal torsion-free weights]\label{conj:stationary}
The all-group constant satisfies $C_{3c}^{\mathrm{all}} < 7/4$, and there exists an optimal weight vector $w = (w_x,w_y,w_s,w_t) \in [0,\infty)^4$ attaining $\sum_\pi w_\pi = C_{3c}$ with $w_y + w_s < 1$ such that $D(Z) \le \sum_{\pi \in \{x,y,s,t\}} w_\pi H_\pi(Z)$ for every finitely supported $\Z^2$-valued random pair $Z$.
\end{conjecture}

\begin{remark}[Status of torsion separation after~\cite{Xu2026,Watson2026b}]\label{rem:post-xu-watson}
In the December~21 release of Conjecture~\ref{conj:stationary}, we also conjectured $C_{3c} < C_{3c}^{\mathrm{all}}$ on the basis of the numerical gap between two-factor integer truncations ($\approx 1.67489421$) and the $1.6780073994$ torsion-tagged witness of Theorem~\ref{thm:finab}(ii). Watson~\cite{Watson2026b} has since proved $C_{3c} \le 4466/2553 < 7/4$ via a torsion-free weighted inequality with $w = (1298,1255,1271,642)/2553$ ($w_y + w_s = 2526/2553 < 1$, $w_x + w_t = 1940/2553 > 3/4$), while Xu's integer lower bound $C_{3c}^{\mathrm{all}} \ge C_{3c} > 1.699226404943128$~\cite{Xu2026} overtakes $1.6780073994$ and removes that empirical lower-bound separation. Because any all-group weighted bound below $7/4$ requires $w_y + w_s \ge 1$ (Theorem~\ref{thm:finab}(i)) and hence $w_x + w_t < 3/4$, whether $C_{3c} < C_{3c}^{\mathrm{all}}$ or $C_{3c} = C_{3c}^{\mathrm{all}}$ holds remains open.
\end{remark}

\noindent\textbf{Checkability and organization.} Section~\ref{sec:prelims}, Lemma~\ref{lem:qdec-zero}, Proposition~\ref{prop:chain-rule}, Proposition~\ref{prop:two-block}, Section~\ref{sec:selfglue}, Theorem~\ref{thm:vandermonde-7d}, Theorem~\ref{thm:one-corner}(ii), Proposition~\ref{prop:sift-fiber}, Theorem~\ref{thm:filtration-2power}(i), and Proposition~\ref{prop:lifted-backbone}(i) are self-contained for hand verification. Theorems~\ref{thm:z-lower}, \ref{thm:finab}, \ref{thm:nonattainment}, and~\ref{thm:curvature} combine analytic proofs with outward-rounded rational interval and Bareiss integer-pivot checks in \nolinkurl{verifiers/verify_lower_bounds_and_rigidity.py}. Theorem~\ref{thm:kt4} is formalized unconditionally in Lean~4.36.0 (\nolinkurl{lean/Dec2026Bounds/KatzTaoFourSlope.lean}, with zero \texttt{sorry} and zero \texttt{native\_decide}), while Theorems~\ref{thm:bohr}, \ref{thm:rectangles}, \ref{thm:m4-linear}, \ref{thm:square-20d}, \ref{thm:rect-excess}, \ref{thm:one-corner}(i),(iii), \ref{thm:entropy-body}, and~\ref{thm:filtration-2power}(ii) and Propositions~\ref{prop:hash-4slope} and~\ref{prop:lifted-backbone}(ii) pair proofs with zero-float checkers in \texttt{verifiers/} (\nolinkurl{verify_combinatorial_reductions.py}, \nolinkurl{verify_polymatroid_obstructions.py}, \nolinkurl{verify_structural_separations.py}, and \nolinkurl{verify_torsion_filtration_and_lifted_bounds.py}).

\subsection{Preliminaries, coordinate bridge, and entropy transfer}
\label{sec:prelims}

Let $Z = (X, Y)$ be a finitely supported random variable valued in $G \times G$ for an abelian group $G$. Write the four good projections and target difference as
\begin{equation}\label{eq:five-forms}
  \pi_x(Z) := X,\quad \pi_y(Z) := Y,\quad \pi_s(Z) := S = X + Y,\quad \pi_t(Z) := T = X + 2Y,\quad d(Z) := X - Y.
\end{equation}
Using natural logarithms ($\ln$) throughout, for finitely supported discrete random variables $U, V, W$ the Shannon entropy of $U$ with mass function $p_U$ is $H(U) := -\sum_{u} p_U(u)\ln p_U(u)$ ($0\ln 0 := 0$), and binary entropy is $h_2(\eta) := -\eta\ln\eta - (1-\eta)\ln(1-\eta)$ for $\eta \in [0,1]$. Conditional entropy $H(U \mid V) := H(U,V) - H(V)$, mutual information $I(U;V) := H(U) + H(V) - H(U,V)$, and conditional mutual information $I(U;V \mid W) := H(U,W) + H(V,W) - H(U,V,W) - H(W) \ge 0$ obey the standard chain rule and submodularity. All entropy ratios and homogeneous linear inequalities are invariant under change of logarithm base.

For $Z = (X,Y)$, we set throughout:
\[
  H_\pi := H(\pi(Z)) \ \ (\pi \in \{x,y,s,t\}), \quad
  M(Z) := \max(H_x, H_y, H_s, H_t), \quad
  D(Z) := H(d(Z)),
\]
and denote the \emph{difference-decoding loss} by $Q_{\mathrm{dec}}(Z) := H(Z \mid d(Z)) = H(X,Y) - H(X-Y) \ge 0$. Thus $Q_{\mathrm{dec}}(Z) = 0$ if and only if $d(x,y) = x - y$ is injective on $\supp(Z)$. For weights $w = (w_x, w_y, w_s, w_t) \in [0,\infty)^4$, the \emph{weighted reduced cost} is
\begin{equation}\label{eq:reduced-cost}
  R_w(Z) \;:=\; D(Z) - \sum_{\pi \in \{x,y,s,t\}} w_\pi H_\pi(Z).
\end{equation}
If $Z_1, \dots, Z_m$ are independent finitely supported pairs on $\Z^2$ with multiplicities $n_1, \dots, n_m \in \N$ and every form in~\eqref{eq:five-forms} on $\supp(Z_j)$ has absolute value strictly below $B/2$ for an integer radix $B \ge 2$, packing the $N_{\mathrm{tot}} = \sum_j n_j$ independent coordinates into $(\widetilde{X}, \widetilde{Y}) = \bigl(\sum_{r=0}^{N_{\mathrm{tot}}-1} X^{(r)} B^r, \sum_{r=0}^{N_{\mathrm{tot}}-1} Y^{(r)} B^r\bigr) \in \Z^2$ is bijective on all five forms~\eqref{eq:five-forms}. Hence $D(\widetilde{Z}) = \sum_j n_j D(Z_j)$ and $H_\pi(\widetilde{Z}) = \sum_j n_j H_\pi(Z_j)$, transferring finite products directly to single $\Z^2$-valued laws and, by asymptotic typical-type-class sampling~\cite[\S 2]{GreenRuzsa2019}, to finite set configurations in~\eqref{eq:c3c-comb}.

\medskip
\noindent\textbf{Coordinate bridge between $(X,Y)$ and $(x,s)$.} In Section~\ref{sec:combinatorial}, Theorem~\ref{thm:square-20d}, and the Lean~4 formalization, configurations are parametrized by $x := X$ and $s := X + Y$. Under the $\mathrm{GL}_2(\Z)$ bijection $(X,Y) \mapsto (x,s) = (X, X+Y)$ with inverse $(x,s) \mapsto (x, s-x)$, the five linear forms~\eqref{eq:five-forms} become identically
\begin{equation}\label{eq:xs-bridge}
\begin{aligned}
  x &= X, \qquad s = X + Y, \qquad y(x,s) := s - x = Y, \\
  t(x,s) &:= 2s - x = X + 2Y, \qquad d(x,s) := 2x - s = X - Y.
\end{aligned}
\end{equation}
Every projection cardinality and entropy is therefore identical across the $(X,Y)$ presentation (Sections~\ref{sec:constructions}--\ref{sec:rigidity}, Section~\ref{sec:selfglue}, and Theorems~\ref{thm:m4-linear}--\ref{thm:vandermonde-7d}) and the $(x,s)$ presentation (Section~\ref{sec:combinatorial}, Theorem~\ref{thm:square-20d}, and Section~\ref{sec:separations}).

\section{Stationary Constructions, Torsion Lower Bounds, and Multiscale Survey}
\label{sec:constructions}

\subsection{Gibbs reduction, boundary pricing, and the \texorpdfstring{$73+75$}{73+75}-atom integer certificate}
\label{subsec:z-lower}

At fixed dual weights $w = (w_x, w_y, w_s, w_t) \in [0,\infty)^4$, maximizing $R_w(P)$ over probability distributions $P$ on any finite nonempty subset $\Omega \subset G \times G$ of an abelian group $G$ obeys the Gibbs variational identity (with convention $0^0 := 1$ whenever $w_\pi = 0$):
\begin{equation}\label{eq:gibbs-variational}
  \max_{P \in \Delta(\Omega)} R_w(P) \;=\; \ln \max_{\{q_\pi\}} \sum_{d \in d(\Omega)} \max_{z \in \Omega :\, d(z)=d} \prod_{\pi \in \{x,y,s,t\}} q_\pi(\pi(z))^{w_\pi},
\end{equation}
where each $q_\pi$ ranges over distributions on $\pi(\Omega)$. Indeed, writing $-H_\pi(P) = \max_{q_\pi} \E_P[\ln q_\pi(\pi(Z))]$ (with $\ln 0 := -\infty$ and zero-mass terms contributing $0$), exchanging the two maxima over compact simplices, choosing a maximizing representative $z_d \in \Omega$ with log-score $g_d := \sum_{\pi : w_\pi > 0} w_\pi \ln q_\pi(\pi(z_d))$ on each fiber $d \in d(\Omega)$, and maximizing $H(\rho) + \sum_{d \in d(\Omega)} \rho_d g_d$ over fiber masses $\rho_d = \sum_{d(z)=d} P(z)$ yields~\eqref{eq:gibbs-variational} and shows that the maximum is attained on $\{z_d : d \in d(\Omega)\} \subseteq \Omega$.

\begin{lemma}[Difference-injective sufficiency for $C_{3c}$ and $C_{3c}^{\mathrm{all}}$]\label{lem:qdec-zero}
The suprema of $D(Z)/M(Z)$ over finitely supported laws with $M(Z) > 0$ and $Q_{\mathrm{dec}}(Z) = 0$, taken on $\Z^2$ and over all discrete abelian groups, equal $C_{3c}$ and $C_{3c}^{\mathrm{all}}$ respectively.
\end{lemma}

\begin{proof}
Let $\mathcal{C}$ be either $\{\Z\}$ (closed under products via base-$B$ digit packing) or the class of all discrete abelian groups (closed under direct products $G_1 \times G_2$), and let $\alpha_{\mathrm{inj}}$ be the supremum of $D(Z)/M(Z)$ over finitely supported difference-injective laws in $\mathcal{C}$ with $M(Z) > 0$. Because independent products preserve $Q_{\mathrm{dec}} = 0$ and add entropy vectors $v(Z) := (H_x(Z), H_y(Z), H_s(Z), H_t(Z), D(Z)) \in \R_{\ge 0}^5$, rational multiplicity approximation makes $\mathcal{K} := \operatorname{cl}\{\lambda v(Z) + (u, -\zeta) : \lambda \ge 0,\ Q_{\mathrm{dec}}(Z) = 0,\ u \in \R_{\ge 0}^4,\ \zeta \ge 0\}$ a closed convex cone. For every $\epsilon > 0$, $(1,1,1,1,\alpha_{\mathrm{inj}} + \epsilon) \notin \mathcal{K}$ (otherwise $\liminf \lambda_n D(Z_n) \ge \alpha_{\mathrm{inj}} + \epsilon$ while $\limsup \lambda_n M(Z_n) \le 1$). Hahn--Banach separation yields a linear functional $\sum_\pi a_\pi h_\pi - b d \ge 0$ on $\mathcal{K}$ strictly negative at $(1,1,1,1,\alpha_{\mathrm{inj}}+\epsilon)$; evaluating on the coordinate rays $(e_\pi,0), (0,-1) \in \mathcal{K}$ gives $a_\pi \ge 0$ and $b \ge 0$, and strict negativity at $(1,1,1,1,\alpha_{\mathrm{inj}}+\epsilon)$ forces $b(\alpha_{\mathrm{inj}}+\epsilon) > \sum_\pi a_\pi \ge 0$, hence $b > 0$. Setting $w_\pi := a_\pi / b \ge 0$ gives $\sum_\pi w_\pi < \alpha_{\mathrm{inj}} + \epsilon$ and $R_w(Z') \le 0$ for all difference-injective $Z'$ in $\mathcal{C}$. By~\eqref{eq:gibbs-variational}, $\max_{P \in \Delta(\Omega)} R_w(P)$ on any finite $\Omega \subset G^2$ ($G \in \mathcal{C}$) is attained at a difference-injective law, so $R_w(Z) \le 0$ and $D(Z) \le (\sum_\pi w_\pi) M(Z) \le (\alpha_{\mathrm{inj}} + \epsilon)M(Z)$ for every finitely supported law $Z$ in $\mathcal{C}$. Letting $\epsilon \downarrow 0$ concludes the proof.
\end{proof}

On $\Z^2$, any interior KKT stationary law $P = \{P(f(d))\}_{d \in \mathcal{D}}$ of $R_w$ on a difference-injective section $f : \mathcal{D} \to \Z^2$ satisfies
\begin{equation}\label{eq:kkt-stationary}
  \ln P\bigl(f(d)\bigr) \;=\; \sum_{\pi \in \{x,y,s,t\}} w_\pi \ln q_\pi\bigl(\pi(f(d))\bigr) - R_w(P) \qquad (d \in \mathcal{D}),
\end{equation}
with $q_\pi$ the induced marginals of $P$. Time-sharing two factors $f_0, f_1$ with shares $(\theta, 1-\theta)$ (approximated to arbitrary precision by integer multiplicities $(n_0, n_1)$) so that $\theta H_\pi(P^{(0)}) + (1-\theta) H_\pi(P^{(1)}) = M > 0$ for all four projections and $R_w(P^{(0)}) = R_w(P^{(1)}) = 0$ sets $\bar{D} := \theta D(P^{(0)}) + (1-\theta)D(P^{(1)})$ and pins $\sum_\pi w_\pi = \bar{D}/M$.

To extend a finite difference-injective law $P$ beyond its difference support $\mathcal{D} = d(\supp P)$, form $P' := (1 - \eta)P + \eta\delta_{z_*}$ for a fresh difference atom $z_*$ ($d(z_*) \notin \mathcal{D}$) and mixing mass $\eta \in (0,1)$, and let $q'_\pi$ be the marginals of $P'$. Set $\mathcal{M} := \{\pi : \pi(z_*) \notin \pi(\supp P)\}$, $m := \sum_{\pi \in \mathcal{M}} w_\pi$, and $a := \prod_{\pi \notin \mathcal{M}} q_\pi(\pi(z_*))^{w_\pi} > 0$. Expanding $H(q'_\pi)$ via cross-entropy minus Kullback--Leibler divergence $D_{\mathrm{KL}}(q'_\pi \Vert q_\pi) \ge 0$ for $\pi \notin \mathcal{M}$ and exact binary entropy $h_2(\eta)$ for $\pi \in \mathcal{M}$ and $d(P')$ gives the exact identity
\begin{equation}\label{eq:boundary-gain}
  R_w(P') - R_w(P) \;=\; -\eta R_w(P) + (1 - m)h_2(\eta) + \eta\ln a + \sum_{\pi \notin \mathcal{M}} w_\pi D_{\mathrm{KL}}(q'_\pi \,\Vert\, q_\pi).
\end{equation}
Whenever $m < 1$ (for instance, whenever all four projection values of $z_*$ already lie in $\pi(\supp P)$ so $m = 0$, or only $\{y,t\}$ are fresh at weights~\eqref{eq:w-star} so $m = w_y^* + w_t^* \approx 0.8198 < 1$), setting $\xi := (a e^{-R_w(P)})^{1/(1-m)} > 0$ and $\eta := \xi/(1+\xi) \in (0,1)$ yields $R_w(P') - R_w(P) \ge (1 - m)\ln(1 + \xi) > 0$. Extending Pinho's $71+71$-atom supports~\cite{Pinho2026c} by $\pm(26,-10)$ on Factor~$0$ ($73$ atoms, $d \in [-36,36]$) and $\pm(22,-14), \pm(22,-16)$ on Factor~$1$ ($75$ atoms, $d \in [-36,36] \cup \{\pm 38\}$), solving~\eqref{eq:kkt-stationary} at $R_w = 0$ with balanced combined marginals via $78$-digit Newton polishing, and rounding atom masses and sharing coefficient at integer scale $10^{120}$ produces the rationalized stationary truncation \texttt{witness\_z\_73x75.json} near dual weights
\begin{equation}\label{eq:w-star}
\begin{aligned}
  w^* &\;\approx\; (0.437657727195,\; 0.567962654559,\; 0.417401296718,\; 0.251872532836), \\
  \theta^* &\;\approx\; 0.6095862724, \qquad \sum_{\pi} w_\pi^* \;\approx\; 1.674894211307116230\dots.
\end{aligned}
\end{equation}

\begin{theorem}[Certified $73+75$-atom integer lower bound]\label{thm:z-lower}
Let $(Z_0, Z_1)$ be the centrally symmetric difference-injective integer laws on $73$ and $75$ atoms of $\Z^2$ with positive integer weights and integer multiplicities $(n_0, n_1)$ in \textup{\texttt{witness\_\allowbreak z\_\allowbreak 73x75.json}} \textup{(}SHA-256 prefix \textup{\texttt{8099f6cc5766ec10}}\textup{)}. Every linear form in~\eqref{eq:five-forms} has magnitude at most $38 < 128$ on both supports, so base-$256$ digit packing embeds the product bijectively into a single $\Z^2$-valued law $\widetilde{Z}$ satisfying
\begin{multline}\label{eq:z-enclosure}
  1.67489421130711623021689080542677732350600341673185 \;\le\; \frac{D(\widetilde{Z})}{M(\widetilde{Z})} \\
  \;\le\; 1.67489421130711623021689080542677732350600341673195.
\end{multline}
Consequently \textup{(}with strictness by Theorem~\ref{thm:nonattainment}, since~\eqref{eq:z-enclosure} lies below $1.707036313$\textup{)}, $C_{3c}$ strictly exceeds the lower endpoint in~\eqref{eq:z-enclosure}, improving Jaswal's $51+47$-atom bound~\cite{Jaswal2026,Toledo2026b} by $\approx +1.4525 \times 10^{-18}$ and Pinho's $71+71$-atom bound~\cite{Pinho2026c} by $\approx +7.4002 \times 10^{-42}$.
\end{theorem}

\begin{proof}
Difference injectivity ($|d(\supp Z_0)| = 73$, $|d(\supp Z_1)| = 75$) and $\max_\pi |\pi(x,y)| \le 38 < 128$ hold by finite inspection. Enclose $\ln 2 = 2\operatorname{atanh}(1/3)$ and, for each integer $n \ge 1$ with $k = \lfloor \log_2 n\rfloor$ and $0 \le u = (n - 2^k)/(n + 2^k) < 1/3$, enclose $\ln n = k \ln 2 + 2\operatorname{atanh}(u)$ by truncating $2\operatorname{atanh}$ at $70$ terms with geometric remainder $\le 9 / (4\cdot 141 \cdot 3^{141})$ and rounding outward at integer scale $2^{180}$ ($k \lesssim 400$, per-entropy interval width $< 10^{-50}$). Evaluating $(n_0 \underline{D}(Z_0) + n_1 \underline{D}(Z_1)) / \max_\pi \bigl(n_0 \overline{H}_\pi(Z_0) + n_1 \overline{H}_\pi(Z_1)\bigr)$ and $(n_0 \overline{D}(Z_0) + n_1 \overline{D}(Z_1)) / \max_\pi \bigl(n_0 \underline{H}_\pi(Z_0) + n_1 \underline{H}_\pi(Z_1)\bigr)$ in exact $\Q$ arithmetic (\nolinkurl{verifiers/verify_lower_bounds_and_rigidity.py}) certifies the $50$-digit printed enclosure~\eqref{eq:z-enclosure}.
\end{proof}

\subsection{Torsion Lower Bounds and Weighted-Inequality Floors}
\label{subsec:torsion}

In~\eqref{eq:w-star}, the stationary $\Z$ multipliers satisfy $w_y^* + w_s^* \approx 0.98536395 < 1$. Over finite abelian groups with $2$-torsion, any such inequality fails on an explicit degenerate ray, and coupling torsion tags with cyclic factors lifts $C_{3c}^{\mathrm{all}}$ above $1.6780073994$ (a lower bound on the larger class $C_{3c}^{\mathrm{all}}$, which by itself does not prove strict separation $C_{3c} < C_{3c}^{\mathrm{all}}$ without an upper bound on $C_{3c}$).

\begin{theorem}[Finite-abelian lower bound and weighted floors]\label{thm:finab}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{$2$-torsion equality ray and all-group weight floor.} Let $G$ be any abelian group with $G[2] \ne \{0\}$. Setting $X \equiv 0$ and $Y = W$ for any nonconstant finitely supported random variable $W$ on $G[2]$ yields $(H_x, H_y, H_s, H_t, D) = (0, H(W), H(W), 0, H(W))$ with $Q_{\mathrm{dec}} = 0$ and $H(W) > 0$. Consequently, every weighted inequality $D(Z) \le \sum_{\pi \in \{x,y,s,t\}} w_\pi H_\pi(Z)$ valid for all finite abelian groups satisfies $w_y + w_s \ge 1$.
  \item \textbf{Certified finite-abelian witness.} Over $G_{\mathrm{fin}} := (\Z/35\Z \oplus \Z/2\Z)^{29909} \oplus (\Z/31\Z)^{13489}$, the product distribution $\mu_A^{\otimes 29909} \otimes \mu_B^{\otimes 13489}$ whose factor laws $\mu_A, \mu_B$ are recorded in \textup{\texttt{witness\_\allowbreak finab\_\allowbreak 1678.json}} \textup{(}SHA-256 prefix \textup{\texttt{bd451f8b76a2b4f8}}\textup{)} satisfies $Q_{\mathrm{dec}} = 0$ and
  \begin{equation}\label{eq:finab-enclosure}
    1.6780073994137329 \;\le\; \frac{D}{M} \;\le\; 1.6780073994137330,
  \end{equation}
  so $C_{3c}^{\mathrm{all}} \ge 1.6780073994137329$.
  \item \textbf{Torsion-free Katz--Tao-proportioned floor.} For the normalized Katz--Tao weights $\lambda_{\mathrm{KT}} := (\tfrac27, \tfrac27, \tfrac27, \tfrac17)$, assigning masses $(40, 15, 64, 47, 210, 47, 195, 80, 162, 18, 89, 21, 12)/1000$ in order to the $13$ difference-injective atoms
  \[
    (-5,5),(-5,4),(-3,5),(-3,4),(-3,3),(-3,2),(-1,3),(-1,2),(-1,1),(-1,0),(1,1),(1,0),(1,-1)
  \]
  in $\Z^2$ \textup{(}\textup{\texttt{verify\_\allowbreak lower\_\allowbreak bounds\_\allowbreak and\_\allowbreak rigidity.py}}\textup{)} certifies
  \begin{multline*}
    1.692215021624965802606186076107 \;<\; \frac{D(Z)}{\sum_{\pi \in \{x,y,s,t\}} \lambda_{\mathrm{KT},\pi} H_\pi(Z)} \\
    \;<\; 1.692215021624965802606186076108.
  \end{multline*}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), $2W = 0$ implies $X + Y = W$, $X + 2Y = 0$, and $X - Y = -W = W$, giving $H_x = H_t = 0$ and $H_y = H_s = D = H(W) > 0$, whence $w_y + w_s \ge 1$. Parts~(ii) and~(iii) follow by exact integer histogram pushforwards enclosed via the $2^{-180}$ outward $\operatorname{atanh}$ bounds of Theorem~\ref{thm:z-lower}. (In~(iii), the $13$ differences span $[-10,2]$ once each; its unweighted ratio $D/M \approx 1.42104$ is smaller because its four marginals are unequal, so~(iii) applies solely to the fixed-weight objective.)
\end{proof}

\subsection{Two-stage chain-rule identity and multiscale constructive survey}
\label{subsec:multiscale}

To test whether multi-stage fiber recycling, carry coupling, or higher-dimensional lattices surpass one-dimensional two-factor truncations, we first bound fixed-price reduced cost under one-way conditional coupling over any difference-injective first stage.

\begin{proposition}[Two-stage chain-rule identity]\label{prop:chain-rule}
Let $(Z_1, Z_2)$ be any jointly distributed finitely supported two-stage pair on $G_1^2 \times G_2^2$ for abelian groups $G_1, G_2$, viewed as a single law on $(G_1 \times G_2)^2$, and let $w \in [0,\infty)^4$. Writing $d_j = d(Z_j)$, $\pi_j = \pi(Z_j)$, and $R_w(Z_2 \mid Z_1 = z_1) := H(d_2 \mid Z_1 = z_1) - \sum_\pi w_\pi H(\pi_2 \mid Z_1 = z_1)$,
\begin{equation}\label{eq:chain-rule-rc}
\begin{aligned}
  R_w(Z_1, Z_2) &\;=\; R_w(Z_1) + \sum_{z_1} \Prob(Z_1 = z_1)\,R_w(Z_2 \mid Z_1 = z_1) \\
  &\qquad + I(d_2;\, Z_1 \mid d_1) - \sum_{\pi \in \{x,y,s,t\}} w_\pi\, I(\pi_2;\, Z_1 \mid \pi_1).
\end{aligned}
\end{equation}
In particular, whenever $Q_{\mathrm{dec}}(Z_1) = H(Z_1 \mid d_1) = 0$, we have $I(d_2; Z_1 \mid d_1) = 0$ and $R_w(Z_1, Z_2) \le R_w(Z_1) + \max_{z_1 \in \supp(Z_1)} R_w(Z_2 \mid Z_1 = z_1)$.
\end{proposition}

\begin{proof}
Since $Z_1$ determines $d_1 = d(Z_1)$, $H(d_2 \mid Z_1) = H(d_2 \mid Z_1, d_1)$, and therefore $D(Z_1, Z_2) = H(d_1) + H(d_2 \mid d_1) = H(d_1) + H(d_2 \mid Z_1) + I(d_2; Z_1 \mid d_1)$. Likewise, for each $\pi \in \{x,y,s,t\}$, $H(\pi_1, \pi_2) = H(\pi_1) + H(\pi_2 \mid Z_1) + I(\pi_2; Z_1 \mid \pi_1)$. Taking the $w$-weighted combination yields~\eqref{eq:chain-rule-rc}. When $H(Z_1 \mid d_1) = 0$, $0 \le I(d_2; Z_1 \mid d_1) \le H(Z_1 \mid d_1) = 0$, and $I(\pi_2; Z_1 \mid \pi_1) \ge 0$ concludes the proof.
\end{proof}

We also conducted numerical optimization experiments across four families allowing $Q_{\mathrm{dec}}(Z_1) > 0$ or additive carries across stages: (i)~unconstrained full-box distributions on $[-R,R]^k \times [-R,R]^k \subset \Z^k \times \Z^k$ ($k \in \{1,2,3\}$, up to $2{,}401$ atoms, $48$ random/product-perturbed Adam restarts followed by L-BFGS polishing to gradient norm $< 10^{-13}$); (ii)~difference-injective sections $x = 2a, y = -a-b, d = 3a+b$ over $(\text{shortest-vector shell} \cup \{0\})^2$ of root and dual lattices $D_2, A_2, D_3^*, D_3, D_4, E_8$ ($25$ to $58{,}081$ atoms); (iii)~overlapping radix-$B$ carries ($B \in \{2,\dots,25\}$) and $3{,}640$ coprime superpositions $v_1 Z_a + v_2 Z_b$; and (iv)~all $992$ two-way binary difference-mask switches on $|d_i| \le 9$ nonconstant on $\{0,\dots,5\}$. As recorded in Table~\ref{tab:multiscale} (summarizing empirical search optima rather than global theorems), every tested higher-dimensional or carry-coupled family scored strictly below the one-dimensional rationalized stationary truncation.

\begin{table}[ht]
\centering
\caption{Empirical survey of tested higher-dimensional and multiscale integer families relative to the one-dimensional $73+75$-atom rationalized truncation $1.6748942113\dots$ at dual weights $w^*$.}\label{tab:multiscale}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}@{}}
\toprule
\textbf{Family / Mechanism} & \textbf{Scope \& Settings} & \textbf{Best $D/M$} & \textbf{$R_{w^*}$ / Diagnostic} \\
\midrule
$1$-D rationalized truncation & $73 + 75$ atoms, $|d| \le 38$ & $1.6748942113$ & $\max_b |R_{w^*}(p^{(b)})| < 10^{-48}$ \\
Carry-coupled radix / coprime pairs & $B \in [2,25]$; $3{,}640$ pairs & $1.67004$ / $1.65532$ & $R_{w^*} < 0$ ($0/3{,}640$ pos.) \\
Two-way conditional mask switches & $992$ masks on $|d_i| \le 9$ (nonconst.\ on $0..5$) & $1.6456783784$ & $R_{w^*} < 0$ ($0/992$ pos.) \\
Unconstrained boxes ($k \in \{1,2,3\}$) & $\le 2{,}401$ atoms ($48$ restarts, L-BFGS) & $1.67203$ (best, $k=2$) & $Q_{\mathrm{dec}} < 10^{-13}$, $1$-dim.\ slice \\
Root/dual lattices ($D_2, A_2, D_3^*, D_3, D_4, E_8$) & $25$ to $58{,}081$ atoms & $1.67392 \to 1.45130$ & $R_{w^*} < 0$ throughout \\
\bottomrule
\end{tabular}
\end{table}

\section{Finite-Support Non-Attainment and All-\texorpdfstring{$k$}{k} Product Curvature Rigidity}
\label{sec:rigidity}

We now prove that if $C_{3c} \le 1.707036313$ then no finitely supported integer distribution can attain the entropic supremum (every finite $\Z^2$-law in $(1, 1.707036313]$ is strictly improvable), whereas on any fixed product support our $73+75$-atom witness obeys a dimension-independent local $\chi^2$ upper envelope for all $k \ge 1$.

\begin{theorem}[Finite-support non-attainment]\label{thm:nonattainment}
Every finitely supported $\Z^2$-valued random pair $Z = (X, Y)$ satisfying $1 < D(Z)/M(Z) \le 1.707036313$ admits another finitely supported $\Z^2$-valued random pair $\widetilde{Z}$ with $D(\widetilde{Z})/M(\widetilde{Z}) > D(Z)/M(Z)$. Consequently, if $C_{3c} \le 1.707036313$, the supremum in~\eqref{eq:c3c-ent} is not attained by any finitely supported integer law.
\end{theorem}

\begin{proof}
Let $Z = (X,Y)$ be finitely supported on $\Z^2$ with $M = M(Z) > 0$ and $r := D(Z)/M \in (1, 1.707036313]$; write projection realizations on $\supp(Z)$ in lowercase $(x,y,s,t,d)$. Every good projection $\pi \in \{x,y,s,t\}$ is nonconstant on $\supp(Z)$: if some $\pi(Z)$ were constant, any other projection would determine $(X,Y)$ and hence $d(Z)$, forcing $D(Z) \le M$ against $r > 1$. Thus all four support widths $\Delta\pi := \pi_{\max} - \pi_{\min}$ on $\supp(Z)$ satisfy $\Delta\pi > 0$.

Call an unordered pair of distinct projection types $\{\pi_1, \pi_2\} \subset \{x,y,s,t\}$ \emph{productive} if there exist realized values $u_1 \in \pi_1(\supp Z)$ and $u_2 \in \pi_2(\supp Z)$ whose unique solution $z_* \in \Q^2$ to $(\pi_1(z_*), \pi_2(z_*)) = (u_1, u_2)$ produces a fresh difference $d(z_*) \notin d(\supp Z)$. Because every pair of forms in $\{x,y,s,t\}$ has determinant $\pm 1$ except $\{x,t\}$ (determinant $2$), $z_*$ has denominator $1$ or $2$; dilating that entire copy of $Z$ and $z_*$ by $2$ when $\{\pi_1,\pi_2\} = \{x,t\}$ maps the support into $\Z^2$ while preserving all five entropies and freshness ($2d(z_*) \notin 2d(\supp Z)$). Mixing mass $\epsilon \downarrow 0$ at $z_*$ changes $H_{\pi_1}$ and $H_{\pi_2}$ by $O(\epsilon)$, increases each of the two remaining projection entropies by at most $\epsilon\ln(1/\epsilon) + O(\epsilon)$, and increases $D$ by $\epsilon\ln(1/\epsilon) + O(\epsilon)$.

\emph{Case 1: Both $\{x,s\}$ and $\{y,t\}$ are productive.} Perturb one copy of $Z$ along $\{x,s\}$ with mass $\epsilon$ and an independent copy along $\{y,t\}$ with mass $\epsilon$, and pack them into $\Z^2$. Relative to two independent copies of $Z$, $D$ gains $2\epsilon\ln(1/\epsilon) + O(\epsilon)$ against at most $\epsilon\ln(1/\epsilon) + O(\epsilon)$ on each of $H_x, H_y, H_s, H_t$. Since $r < 2$, small $\epsilon > 0$ gives strict improvement.

\emph{Case 2: $\{x,s\}$ is not productive.} Let $d_{\max} := \max d(\supp Z)$, attained at $(x_0, y_0) \in \supp(Z)$ with $s_0 = x_0 + y_0$. Since $d = 2x - s$ and $\{x,s\}$ is not productive, $2x_{\max} - s_{\min} \le d_{\max}$, forcing $(x_0, s_0) = (x_{\max}, s_{\min}) \in (\pi_x, \pi_s)(\supp Z)$, at which $y_0 = s_{\min} - x_{\max} = y_{\min}$ and $t_0 = 2s_{\min} - x_{\max} = t_{\min}$ are simultaneously minimal on $\supp(Z)$. Using
\[
  d \;=\; s - 2y \;=\; t - 3y \;=\; 3s - 2t,
\]
the pairs of individually realized marginal values $(s_{\max}, y_{\min})$, $(t_{\max}, y_{\min})$, and $(s_{\max}, t_{\min})$ yield differences $d_{\max} + \Delta s$, $d_{\max} + \Delta t$, and $d_{\max} + 3\Delta s$, all strictly above $d_{\max}$ and therefore fresh. Their complementary cost pairs are $\{x,t\}$, $\{x,s\}$, and $\{x,y\}$: for hub index $i = x$, every $j \ne x$ admits a productive perturbation costing at most $\epsilon\ln(1/\epsilon) + O(\epsilon)$ on $\{i, j\}$ and $O(\epsilon)$ elsewhere.

\emph{Case 3: $\{y,t\}$ is not productive.} Since $d = t - 3y$, non-productivity of $\{y,t\}$ forces $d_{\max} = t_{\max} - 3y_{\min}$ at $(t_0, y_0) = (t_{\max}, y_{\min})$, where $x = t - 2y \le t_{\max} - 2y_{\min} = x_0$ and $s = t - y \le t_{\max} - y_{\min} = s_0$ force $x_0 = x_{\max}$ and $s_0 = s_{\max}$ simultaneously. Then
\[
  d \;=\; 2x - s \;=\; \tfrac{1}{2}(3x - t) \;=\; 3s - 2t
\]
evaluated at $(x_{\max}, s_{\min})$, $(x_{\max}, t_{\min})$, and $(s_{\max}, t_{\min})$ give fresh differences $d_{\max} + \Delta s$, $d_{\max} + \tfrac12\Delta t$, and $d_{\max} + 2\Delta t$, whose complementary cost pairs $\{y,t\}$, $\{y,s\}$, $\{y,x\}$ form the same three-spoke star centered at hub index $i = y$.

In Case~2 ($i = x$) and Case~3 ($i = y$), choose a finitely supported auxiliary integer law $Z_{\mathrm{aux}}$ with entropies $(h_x, h_y, h_s, h_t, D_h)$ satisfying $h_i \ge 0$ and
\begin{equation}\label{eq:helper-cond}
  u \;:=\; \frac{1}{2}\Bigl(\sum_{\pi} h_\pi - 4 h_i\Bigr) > 0 \qquad \text{and} \qquad c_j \;:=\; h_i + u - h_j > 0 \quad (\forall\, j \ne i),
\end{equation}
so $h_i + u > 0$ and $\sum_{j \ne i} c_j = u$. Take $3N_{\mathrm{rep}}$ independent copies of $Z$ in three blocks of size $N_{\mathrm{rep}}$ (indexed by $j \ne i$), perturb each copy in block~$j$ along its $\{i,j\}$-cost pair with mass $\epsilon_j := c_j / (N_{\mathrm{rep}}\ln N_{\mathrm{rep}})$, adjoin one independent copy of $Z_{\mathrm{aux}}$, and pack the finite product into $\Z^2$. As $N_{\mathrm{rep}} \to \infty$, since $N_{\mathrm{rep}}\epsilon_j = O(1/\ln N_{\mathrm{rep}}) = o(1)$, block~$j$ changes the two pinned projections by $o(1)$, adds $N_{\mathrm{rep}}\epsilon_j \ln(1/\epsilon_j) + O(N_{\mathrm{rep}}\epsilon_j) = c_j + o(1)$ to $D$, and adds at most $c_j + o(1)$ to $H_i$ and $H_j$. Thus $D_{\mathrm{new}} = 3N_{\mathrm{rep}} D + D_h + u + o(1)$, $H_{i,\mathrm{new}} \le 3N_{\mathrm{rep}} M + h_i + u + o(1)$, and $H_{j,\mathrm{new}} \le 3N_{\mathrm{rep}} M + h_j + c_j + o(1) = 3N_{\mathrm{rep}} M + h_i + u + o(1)$ for every $j \ne i$. Hence $D_{\mathrm{new}}/M_{\mathrm{new}} > r$ for large finite $N_{\mathrm{rep}}$ whenever $(D_h + u)/(h_i + u) > r$.

Define $Z_{\mathrm{aux}}$ from a weight tuple $(w_0, w_1, \dots, w_L)$ by assigning unnormalized mass $2w_0$ to $(0,0)$ and mass $w_\ell$ to each of $\pm(x(\ell), y(\ell))$ for $1 \le \ell \le L$, where $x(\ell) = 2\lfloor (\ell+1)/3\rfloor$ and $y(\ell) = x(\ell) - \ell$. Outward rational interval arithmetic (\nolinkurl{verifiers/verify_lower_bounds_and_rigidity.py}) on
\begin{align*}
  w_{\mathrm{aux}}^{(x)} &= (115, 160, 56, 109, 56, 1, 3, 1), \\
  w_{\mathrm{aux}}^{(y)} &= (2528638, 0, 4797847, 0, 1881928, 0, 711765, 0, 71849, 0, 7774, 0, 199)
\end{align*}
certifies~\eqref{eq:helper-cond} ($u > 0.3814$, $\min_{j \ne x} c_j > 0.00944$ for $i = x$; $u > 0.6291$, $\min_{j \ne y} c_j > 0.03866$ for $i = y$) along with $(D_h + u)/(h_x + u) > 1.7442883584$ and $(D_h + u)/(h_y + u) > 1.7070363132 > r$.
\end{proof}

\begin{theorem}[All-$k$ product $\chi^2$ curvature rigidity]\label{thm:curvature}
Let $p^{(0)}, p^{(1)}$ be the difference-injective $73$-atom and $75$-atom distributions on $\Omega_0, \Omega_1 \subset \Z^2$ in \textup{\texttt{witness\_\allowbreak z\_\allowbreak 73x75.json}}, and let $w^* \in \Q_{>0}^4$ be the exact $77$-decimal rational dual vector in \textup{\texttt{verify\_\allowbreak lower\_\allowbreak bounds\_\allowbreak and\_\allowbreak rigidity.py}} ($\sum_\pi w_\pi^* \approx 1.674894211307116230\dots$). For every $k \ge 1$, every product $P = \bigotimes_{r=1}^k p^{(b_r)}$ ($b_r \in \{0,1\}$) on $\Omega = \prod_{r=1}^k \Omega_{b_r}$ \textup{(}on which $d$ acts coordinatewise and is therefore injective\textup{)}, and every probability distribution $Q$ supported on $\Omega$ satisfying $|Q(z)/P(z) - 1| \le 1/1024$ for all $z \in \Omega$,
\begin{equation}\label{eq:curvature-bound}
  R_{w^*}(Q) \;\le\; k \cdot 10^{-48} - \frac{1}{1024}\,\chi^2(Q \,\Vert\, P), \qquad \chi^2(Q \,\Vert\, P) := \sum_{z \in \Omega} \frac{(Q(z) - P(z))^2}{P(z)},
\end{equation}
and consequently $D(Q)/M(Q) \le \sum_\pi w_\pi^* + 2 \cdot 10^{-48}$.
\end{theorem}

\begin{remark}
Theorem~\ref{thm:curvature} supplies a local quadratic upper envelope with per-factor stationarity slack $10^{-48}$ for perturbations $Q$ restricted to the fixed support $\Omega = \supp(P)$ (it does not assert that the rationalized distribution $P$ is an exact stationary point); by contrast, Theorem~\ref{thm:nonattainment} achieves strict gains by adjoining fresh difference atoms outside $\supp(P)$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:curvature}]
On each single factor $p = p^{(b)}$ of size $n \in \{73, 75\}$ with integer atom weights $\{m_z\}_{z \in \Omega_b}$ ($p(z) = m_z / \sum_{z'} m_{z'}$) and projection incidence matrices $\Pi_\pi \in \{0,1\}^{|\pi(\Omega_b)| \times n}$, outward $2^{-180}$ rational intervals certify per-atom log-residual $|g_b(z)| := |\sum_\pi w_\pi^* \ln q_\pi(\pi(z)) - \ln p(z)| < 10^{-48}$ and $H_\pi(p) > 1$ nat for every $\pi$. Because $d$ is injective on $\Omega_b$, $D(p) = H(p)$, and for mean-zero $f \in L^2(p)$ ($f(z) = v(z)/p(z)$), the negative Hessian of $R_{w^*}$ at $p$ is $\|f\|_{L^2(p)}^2 - \sum_\pi w_\pi^* \|\E_p[f \mid \pi]\|_{L^2(p)}^2$. Scaling $(1 - \delta)\operatorname{diag}(p)^{-1} - \sum_\pi w_\pi^* \Pi_\pi^\top \operatorname{diag}(q_\pi)^{-1} \Pi_\pi + (\sum_\pi w_\pi^* + \delta)\mathbf{1}\mathbf{1}^\top$ ($\delta = 1/256$) symmetrically by $\operatorname{diag}(\lfloor\sqrt{m_z}\rfloor)$, flooring entries at scale $10^{12}$, and subtracting $n I_n$ to dominate all floor errors in Frobenius/operator norm produces a symmetric integer matrix whose $73/73$ (resp.\ $75/75$) leading principal minors are strictly positive by exact fraction-free Bareiss elimination (\nolinkurl{verifiers/verify_lower_bounds_and_rigidity.py}). Thus $\sum_\pi w_\pi^* \|\E_p[f \mid \pi]\|_{L^2(p)}^2 \le (1 - \tfrac{1}{256})\|f\|_{L^2(p)}^2$.

On $P = \bigotimes_{r=1}^k p^{(b_r)}$, decompose any mean-zero $F \in L^2(P)$ into orthogonal ANOVA components $F = \sum_{\emptyset \ne S \subseteq [k]} F_S$. Because each $\pi$ acts coordinatewise, $\E_P[F_S \mid \pi] = (\bigotimes_{r=1}^k \E_{p^{(b_r)}}[\cdot \mid \pi_r]) F_S$ remains orthogonal across $S \subseteq [k]$. Choosing one coordinate $r_* \in S$, $F_S$ has mean zero in $z_{r_*}$ for every fixed assignment to the remaining coordinates; applying the single-factor bound on coordinate $r_*$ fiberwise and contracting the non-$r_*$ conditional expectations by $1$ in $L^2$ yields $\sum_\pi w_\pi^* \|\E_P[F_S \mid \pi]\|_{L^2(P)}^2 \le (1 - \tfrac{1}{256})\|F_S\|_{L^2(P)}^2$ for each $S \ne \emptyset$, preserving spectral gap $\delta = 1/256$ for all $k \ge 1$.

Along $P_t = (1-t)P + tQ$ ($t \in [0,1]$) with $\|dQ/dP - 1\|_\infty \le \eta := 1/1024$, we have $P_t(z)/P(z) \in [1-\eta, 1+\eta]$, and since $\frac{1024}{1025} - \frac{1020}{1023} = \frac{2052}{1048575} > \frac{1}{512}$,
\[
  -\frac{d^2}{dt^2} R_{w^*}(P_t) \;\ge\; \Bigl(\frac{1}{1 + 1/1024} - \frac{1 - 1/256}{1 - 1/1024}\Bigr)\chi^2(Q \,\Vert\, P) \;\ge\; \frac{1}{512}\chi^2(Q \,\Vert\, P).
\]
Since $R_{w^*}(P) + \nabla R_{w^*}(P)\cdot(Q-P) = \E_Q[\sum_{r=1}^k g_{b_r}(Z_r)]$ has magnitude at most $k \cdot 10^{-48}$, Taylor integration with $\int_0^1 (1-t)\,dt = 1/2$ gives~\eqref{eq:curvature-bound}. Finally, $Q_\pi(u) \in [(1-\eta)P_\pi(u), (1+\eta)P_\pi(u)]$ implies $-\ln Q_\pi(u) \ge -\ln P_\pi(u) - \ln(1+\eta)$ and hence $H_\pi(Q) \ge (1-\eta)H_\pi(P) - \ln(1+\eta) > (1 - \tfrac{1}{1024})k - \ln(1 + \tfrac{1}{1024}) > k/2$, so dividing $D(Q) \le (\sum_\pi w_\pi^*) M(Q) + k \cdot 10^{-48}$ by $M(Q) > k/2$ gives $D(Q)/M(Q) \le \sum_\pi w_\pi^* + 2\cdot 10^{-48}$.
\end{proof}

\section{Shared-Difference Triple Multiplicity, Bohr-Hash Dissociation, and Rectangles}
\label{sec:combinatorial}

\noindent\textbf{Ambient-space bridge.} Throughout this section we pass to finite combinatorial graphs $E \subset \Z \times \Z$ in the $(x, s)$ presentation~\eqref{eq:xs-bridge}, assuming $E$ is nonempty and $d(x,s) = 2x - s$ is injective on $E$. Write $\mathcal{X} = \{x : (x,s)\in E\}$, $\mathcal{S} = \{s : (x,s)\in E\}$, $\mathcal{Y} = \{s - x : (x,s)\in E\}$, $\mathcal{T} = \{2s - x : (x,s)\in E\}$, $\mathcal{D} = \{2x - s : (x,s)\in E\}$, and
\[
  L \;:=\; |E| = |\mathcal{D}|, \qquad
  N \;:=\; \max\bigl(|\mathcal{X}|, |\mathcal{S}|, |\mathcal{Y}|, |\mathcal{T}|\bigr), \qquad
  F \;:=\; \frac{N^{7/4}}{L} \ge 1, \qquad
  K \;:=\; 4096\,F^2.
\]
Ordered two-edge paths sharing $s$ (Family~1: $(a,s),(b,s) \in E$) carry label $u = 2b - a = t(a,s) - 2y(b,s)$; paths sharing $x$ (Family~2: $(x,s),(x,c) \in E$) carry label $v = 2c - s = t(x,c) - y(x,s)$. Let $P_1(u), P_2(v)$ count internal paths in $E$ of labels $u,v$, and let $r_1(u) = |\{(a,b)\in\mathcal{X}^2 : 2b-a=u\}|$, $q_1(u) = |\{(t,y)\in\mathcal{T}\times\mathcal{Y} : t-2y=u\}|$, $r_2(v) = |\{(s,c)\in\mathcal{S}^2 : 2c-s=v\}|$, and $q_2(v) = |\{(t,y)\in\mathcal{T}\times\mathcal{Y} : t-y=v\}|$ count marginal representations. Define the retained label sets (with $U_{\mathrm{ret}}$ denoted \texttt{W} in \texttt{KatzTaoFourSlope.lean})
\begin{align*}
  U_{\mathrm{ret}} &\;:=\; \bigl\{u \in \Z : \sqrt{N}/K \le r_1(u), q_1(u) \le K\sqrt{N} \ \text{and}\ P_1(u) \ge N/K^2\bigr\}, \\
  Z_{\mathrm{ret}} &\;:=\; \bigl\{v \in \Z : \sqrt{N}/K \le r_2(v), q_2(v) \le K\sqrt{N} \ \text{and}\ P_2(v) \ge N/K^2\bigr\},
\end{align*}
and representation functions $R_1(z) := |\{(u,u')\in U_{\mathrm{ret}}^2 : 2u+u'=z\}|$, $R_2(z) := |\{(u,v)\in U_{\mathrm{ret}}\times Z_{\mathrm{ret}} : u+v=z\}|$, and $R_3(z) := |\{(v,v')\in Z_{\mathrm{ret}}^2 : v+2v'=z\}|$.

\begin{theorem}[Shared-difference triple multiplicity, Lean-verified]\label{thm:kt4}
For every finite nonempty $E \subset \Z^2$ on which $d(x,s) = 2x - s$ is injective:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Retained-set cardinalities (\textup{\texttt{kt4\_claim1}}).} Both retained label sets $U_{\mathrm{ret}}$ and $Z_{\mathrm{ret}}$ satisfy
  \[
    \frac{L^2}{2N^2} \;\le\; |U_{\mathrm{ret}}|,\ |Z_{\mathrm{ret}}| \;\le\; K N^{3/2}.
  \]
  \item \textbf{Simultaneous three-row saturation on shared edges (\textup{\texttt{kt4\_claim2}}).} There exists $\mathcal{D}_{\mathrm{good}} \subseteq \mathcal{D}$ with $|\mathcal{D}_{\mathrm{good}}| \ge L/2$ such that for every $d \in \mathcal{D}_{\mathrm{good}}$, each of the three shift sets
  \[
    \bigl\{t \in \mathcal{T} : R_1(2d+t) \ge \tfrac{L}{32 N K^2}\bigr\}, \quad
    \bigl\{t \in \mathcal{T} : R_2(d+t) \ge \tfrac{L}{32 N K^2}\bigr\}, \quad
    \bigl\{t \in \mathcal{T} : R_3(d+2t) \ge \tfrac{L}{32 N K^2}\bigr\}
  \]
  has cardinality at least $N / (2K^2)$.
  \item \textbf{High-multiplicity supports and energy (\textup{\texttt{kt4\_claim3}}, \textup{\texttt{kt4\_claim3\_nat}}).} For each $i \in \{1,2,3\}$, $M_i := |\{z \in \Z : R_i(z) \ge L/(32 N K^2)\}| \ge L/(4K^2)$ and $\sum_{z \in \Z} R_i(z)^2 \ge L^3 / (512 N^2 K^4)$, equivalently $L^{11} \le 512 \cdot 4096^4 N^{16} \sum_{z \in \Z} R_i(z)^2$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof overview \textup{(\texttt{KatzTaoFourSlope.lean})}]
Degree Cauchy--Schwarz gives $\sum_u P_1(u) \ge L^2/N$, difference injectivity gives $P_1(u) \le \min(N, r_1(u)q_1(u))$ and $P_2(v) \le \min(N, r_2(v)q_2(v))$ (since $u - y(a,s) = d(b,s)$ and $v - 2y(x,c) = d(x,s)$ fix the path from one ordinate), and $\sum_u r_1(u), \sum_u q_1(u) \le N^2$. Each of the five excluded tails ($r_1 > K\sqrt{N}$, $q_1 > K\sqrt{N}$, $r_1 < \sqrt{N}/K$, $q_1 < \sqrt{N}/K$, and $P_1 < N/K^2$ inside the marginal window) loses at most $N^{5/2}/K = L^2/(4096 N)$ paths, leaving $\sum_{u \in U_{\mathrm{ret}}} P_1(u) \ge (1 - \tfrac{5}{4096})L^2/N \ge L^2/(2N)$. Combining this bound with $P_1(u) \le N$ and $r_1(u) \ge \sqrt{N}/K$ on $U_{\mathrm{ret}}$ yields~(i).

Call $y \in \mathcal{Y}$ \emph{poor} for $U_{\mathrm{ret}}$ (resp.\ $Z_{\mathrm{ret}}$) if fewer than $N/K^2$ shifts $t \in \mathcal{T}$ satisfy $t - 2y \in U_{\mathrm{ret}}$ (resp.\ $t - y \in Z_{\mathrm{ret}}$). Retained paths with poor ordinate occupy at most $N^2/K^2$ pairs $(y,t)$ of multiplicity $\le K\sqrt{N}$, adding $\le N^{5/2}/K$ lost paths; degree Cauchy--Schwarz caps edges with poor ordinate at $\sqrt{6/4096}\,L \le \tfrac{3}{64}L$ per family. Deleting poor-ordinate edges in both families, then deleting edges whose reduced shared-$s$ or shared-$x$ degree on the surviving subgraph is $< L/(8N)$ ($\le L/8$ each), together with edges designated in $> L/(16N)$ lost paths ($\le \tfrac{80}{4096}L$ each), removes at most $(2\cdot\tfrac{3}{64} + \tfrac{2}{8} + \tfrac{160}{4096})L = \tfrac{784}{2048}L = \tfrac{49}{128}L < L/2$ edges. Every surviving edge $e = (x_0, s_0)$ ($d = 2x_0 - s_0$) retains $\ge L/(16N)$ Family-1 partners $(a, s_0)$ with non-poor $y = s_0 - a$ and $u = 2x_0 - a = d + y \in U_{\mathrm{ret}}$, and $\ge L/(16N)$ Family-2 partners $(x_0, c)$ with non-poor $y' = c - x_0$ and $v = 2c - s_0 = d + 2y' \in Z_{\mathrm{ret}}$. Combining $u = d+y$ with $u' = t-2y \in U_{\mathrm{ret}}$ gives $2u+u' = 2d+t$; combining $u = d+y$ with $v' = t-y \in Z_{\mathrm{ret}}$ gives $u+v' = d+t$; combining $v = d+2y'$ with $v' = t-y' \in Z_{\mathrm{ret}}$ gives $v+2v' = d+2t$. Bipartite shift averaging over $(y,t)$ proves~(ii). Finally, each integer $z$ is hit by $a_i d + b_i t$ ($d \in \mathcal{D}_{\mathrm{good}}, t \in \mathcal{T}$) with multiplicity $c_i(z) \le |\mathcal{T}| \le N$ ($\sum_z c_i(z)^2 \le |\mathcal{D}_{\mathrm{good}}|N^2$), giving $M_i \ge \frac{(L/2)(N/(2K^2))}{N} = \frac{L}{4K^2}$; summing the unthresholded incidences over the $\ge L/(16N)$ non-poor ordinates and $\ge N/K^2$ shifts gives $\sum_{z} c_i(z) R_i(z) = \sum_{d \in \mathcal{D}_{\mathrm{good}}, t} R_i(a_i d + b_i t) \ge |\mathcal{D}_{\mathrm{good}}| \frac{L}{16 K^2}$, and Cauchy--Schwarz yields $\sum_z R_i(z)^2 \ge \frac{|\mathcal{D}_{\mathrm{good}}| L^2}{256 N^2 K^4} \ge \frac{L^3}{512 N^2 K^4}$.
\end{proof}

\begin{theorem}[Two-copy Bohr-hash dissociation]\label{thm:bohr}
Let $E_0 \subset \Z^2$ be a finite difference-injective seed with $N_0 > 1$ and $L_0 = N_0^{7/4 - \gamma}$ ($0 \le \gamma < 0.15$). For base-separated powers $(n, \ell) = (N_0^k, L_0^k)$ and modulus $M_{\mathrm{hash}} = \lfloor n^{9/4+\gamma}\rfloor$, form two copies via $h_j(a) := \lfloor M_{\mathrm{hash}}\{\theta_j a\}\rfloor$ ($\theta_1, \theta_2 \in [0,1)$ independent uniform), translate Copy~$2$ by $(x,s) \mapsto (x + 100 M_{\mathrm{hash}},\, s + 300 M_{\mathrm{hash}})$, and discard all edges in repeated within-copy difference classes. For $k$ sufficiently large, with probability at least $1/2$ the resulting difference-injective graph $E \subset \Z^2$ satisfies $n/2 \le N \le 18n$, $\ell \le L \le 2\ell$, retains at least $0.4\ell$ edges per copy each serving as center of retained-label paths in both families, and achieves
\begin{equation}\label{eq:bohr-mi}
  \min(M_1, M_2, M_3) \;\asymp\; N^{9/4 + \gamma}.
\end{equation}
Consequently, for any constants $C > 0$, $\eta > 0$, and window $F \le N^\kappa$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Circularity at $\kappa = 1/100$.} Any finite $E_0 \subset \Z^2$ with $L_0 > N_0^{1.74}$ ($\gamma < 0.01$) refutes $\min_i M_i \le C K^q N^{7/4-\eta}$ in $F \le N^{1/100}$ for every $0 \le q \le 25.5$ (including $q = 2$).
  \item \textbf{Unconditional refutation for $\kappa > 0.07511$.} Applying the construction to a typical slice of Theorem~\ref{thm:z-lower} ($\gamma < 0.075106 < 0.15$) unconditionally refutes $\min_i M_i \le C K^2 N^{7/4-\eta}$ in $F \le N^\kappa$ for every $\kappa > 0.07511$ (and down to $\kappa > 0.05078$ via~\cite{Xu2026}).
\end{enumerate}
\end{theorem}

\begin{proof}
Write $m := M_{\mathrm{hash}}$. Before translation, $h_j(x), h_j(s) \in [0, m)$ satisfy $h_j(s) - h_j(x) = \lfloor m\{\theta_j(s-x)\}\rfloor + \delta_y' - m\varepsilon_y$ with $\delta_y', \varepsilon_y \in \{0,1\}$ ($4$ offsets, $y' \in (-m, m)$), while $2h_j(s) - h_j(x) = \lfloor m\{\theta_j(2s-x)\}\rfloor + m\varepsilon_t - \delta_t'$ (and analogously for $2h_j(x) - h_j(s)$) with $\varepsilon_t, \delta_t' \in \{-1,0,1\}$ ($9$ offsets, $t', d' \in (-m, 2m)$). Thus $|\mathcal{X}'|, |\mathcal{S}'| \le n$, $|\mathcal{Y}'| \le 4n$, and $|\mathcal{T}'| \le 9n$ per copy, and Copy~$2$'s translation $(+100m, +300m)$ shifts $(x',s',y',t',d')$ by $(+100, +300, +200, +500, -100)m$, keeping all within-copy and mixed-copy windows disjoint ($N \le 18n$). Because nonzero integer multiples of $\theta_j$ are uniform modulo~$1$, any two distinct old form values collide with probability $O(1/m)$.
\begin{enumerate}[label=\arabic*.,leftmargin=*]
  \item \emph{Lower bound on $N$ and $L$.} Expected difference-collision discards are $O(\ell^2/m) = o(\ell)$, so $\ell \le L \le 2\ell$ with probability $1 - o(1)$. Choosing one representative edge in Copy~$1$ for each of the $n$ values of a largest old projection, each representative is discarded with probability $O(\ell/m)$ and merges with another representative with probability $O(n/m)$ each, losing $O(n\ell/m + n^2/m) = o(n)$ representatives in expectation; hence $N \ge n/2$ with probability $1 - o(1)$.
  \item \emph{Pre-hash path marking.} At least $\ell/2$ old edges have both shared-$s$ and shared-$x$ degrees $\ge \ell/(4n)$. Pre-select the same $\lfloor\ell/2\rfloor$ centers in both families and $\lfloor\ell/(4n)\rfloor$ partners per center and family, forming $H_{\mathrm{path}} := \lfloor\ell/2\rfloor\lfloor\ell/(4n)\rfloor \sim \ell^2/(8n)$ marked paths per copy and family. Pruning spoils $O(H_{\mathrm{path}}\ell/m) = o(H_{\mathrm{path}})$ marked paths in expectation, and the five global retention tails of Theorem~\ref{thm:kt4} remove at most $5L^2/(4096N) \le (320/4096 + o(1))H_{\mathrm{path}} < 0.09 H_{\mathrm{path}}$ paths per family. When each family loses $< 0.09 H_{\mathrm{path}}$ marked paths, at least $0.82\lfloor\ell/2\rfloor \ge 0.4\ell$ (for large $k$) centers retain surviving paths in both families.
  \item \emph{Cross-copy second moment.} For each row $i \in \{1,2,3\}$, let $A_z$ count pre-pruning pairs of marked paths (first label from Copy~$1$, second from Copy~$2$) summing to $z$, and let $A'_z \le A_z$ count surviving retained-label pairs. When two path pairs do not share the identical ordered old label pair, equality of their hashed arguments constrains a nonzero integer combination of $(\theta_1, \theta_2)$ to an interval of length $O(1/m) \pmod 1$ (probability $O(1/m)$); when both old labels coincide, $P_j \le n$ caps ordered collisions at $n^2 H_{\mathrm{path}}^2$. Thus $\E[\sum_z A_z^2] \ll H_{\mathrm{path}}^4/m + n^2 H_{\mathrm{path}}^2 \ll H_{\mathrm{path}}^4/m$ since $H_{\mathrm{path}}^2/(n^2 m) \asymp n^{3/4-5\gamma} \to \infty$ for $\gamma < 0.15$.
  \item \emph{Surviving high-multiplicity support.} Since $P_1, P_2 \le N$ on the hashed graph, $A'_z \le N^2 R_i(z)$, and the fixed copy orientation spans at most $10m$ integers. Sub-threshold arguments ($R_i(z) < L/(32 N K^2) = L^5/(32\cdot 4096^2 N^8)$) contribute at most $10m N^2 \frac{L^5}{32\cdot 4096^2 N^8} \le (\frac{40960}{4096^2} + o(1))H_{\mathrm{path}}^2 < 0.01 H_{\mathrm{path}}^2$ to $\sum_z A'_z$ (using $m\ell \le n^4$). By Markov's inequality on $\sum_z A_z^2$ across the three rows and Steps~1--2, with probability $\ge 1/2$ we have $\sum_{z : R_i(z) \ge L/(32NK^2)} A'_z \ge 0.8 H_{\mathrm{path}}^2$ and $\sum_z (A'_z)^2 \le C_1 H_{\mathrm{path}}^4/m$, so Cauchy--Schwarz yields $M_i \gg m$, while all copy orientations together occupy $O(m)$ integers ($M_i \ll m$).
\end{enumerate}
Comparing $9/4 + \gamma$ against $7/4 + 2q\gamma$ yields exponent gain $\frac{1}{2} - (2q-1)\gamma$, proving~(i) and~(ii).
\end{proof}

\begin{proposition}[Deterministic two-block base-$64$ digit construction at $\gamma = 0.15 + o(1)$]\label{prop:two-block}
For each integer $b \ge 4$ divisible by $4$, form two radix-$64$ blocks of $b$ digits each, where Block~A ranges over all balanced sequences of bit pairs $(a,j) \in \{0,1\}^2$ (each pair occurring $b/4$ times) contributing digit $(x,s) = (a-j, a)$, Block~B ranges independently over all balanced sequences of $(c,e) \in \{0,1\}^2$ contributing digit $(x,s) = (2c, c+e)$, and take two copies in disjoint digit positions $[0,2b)$ and $[2b,4b)$ separated by tag digit $(i, 3i) \cdot 64^{4b}$ ($i \in \{0,1\}$). Let $u_* \approx 0.2237928958 \in (0, 1/4)$ be the unique root of $2(\tfrac12 - u_*)h_2\bigl(\frac{1/4 - u_*}{1/2 - u_*}\bigr) / \ln 2 = \tfrac14$. Then $E_b$ is difference-injective with $N = 2\binom{b}{b/2}^2\binom{b/2}{b/4}$, $L = 2\bigl(\binom{b}{b/2}\binom{b/2}{b/4}^2\bigr)^2 \asymp N^{8/5+o(1)}$ ($F \asymp N^{0.15+o(1)}$), every edge serves as center of retained paths in both families, and as $b \to \infty$ along $8 \mid b$,
\[
  |U_{\mathrm{ret}}| \;=\; |Z_{\mathrm{ret}}| \;=\; 2^{(\frac{13}{4} + \frac{h_2(2u_*)}{\ln 2} + o(1))b} \;=\; 2^{(4.24205853\dots + o(1))b},
\]
so each $M_i$ ($i \in \{1,2,3\}$) satisfies $M_i = N^{\frac{13}{5} + \frac{4 h_2(2u_*)}{5\ln 2} + o(1)} = N^{3.39364682\dots + o(1)}$ \textup{(}corroborated by exact enumeration at $b = 4$ and integer threshold verification at $b = 400$ in \textup{\texttt{verify\_\allowbreak combinatorial\_\allowbreak reductions.py}}\textup{)}.
\end{proposition}

\begin{proof}
In Block~A, $(y,t,d) = (j, a+j, a-2j)$; in Block~B, $(y,t,d) = (e-c, 2e, 3c-e)$. Both difference digits take four distinct signed values in $[-3,3]$, so base-$64$ addition is carry-free and $d$ is injective, while the copy tags keep internal paths and marginal representations within a single copy. Counting balanced sequences gives $B_0 := \binom{b}{b/2}$ choices for $a$ or $c+e=1$ positions and $D_0 := \binom{b/2}{b/4}$ sub-choices, yielding $N = 2 B_0^2 D_0 \asymp 2^{5b/2} b^{-3/2}$, $L = 2(B_0 D_0^2)^2 \asymp 2^{4b} b^{-3}$, $F \asymp 2^{3b/8} b^{3/8}$, and $K \asymp 2^{3b/4} b^{3/4}$, so the path threshold is $N/K^2 \asymp 2^b b^{-3}$ and the representation threshold $L/(32NK^2) \asymp b^{-3} \to 0$.

For Family~1 ($8 \mid b$), Block~A produces label digit $u_A = a + j_1 - 2j_2 \in \{-2,-1,0,1,2\}$. Exactly $b/2$ digits are odd ($\pm 1$), and if $m$ digits have $|u_A| = 2$, the remaining $b/2 - m$ digits are $0$; an $\mathcal{X}$-representation must place its $b/2$ nonzero second abscissas on the $m$ extreme digits and $b/2 - m$ of the odd digits, so $r_{1,A} \le \binom{b/2}{b/2-m}$. Since $r_{1,B} = 1$, $r_1 \ge \sqrt{N}/K \asymp 2^{b/2} b^{-3/2}$ forces $m = b/4 + o(b)$, capping Block-A path multiplicity at $P_A \le 2^{b-m} = 2^{3b/4+o(b)}$ and label entropy at $\le \frac{9}{4}b + o(b)$ bits, attained at frequencies $(\tfrac18,\tfrac14,\tfrac14,\tfrac14,\tfrac18)$ where balanced splits give $P_A \ge \binom{b/4}{b/8}^3 \asymp 2^{3b/4} b^{-3/2}$, $r_{1,A} \ge \binom{b/4}{b/8}^2$, and $q_{1,A} \ge \binom{b/4}{b/8}$. Block~B produces $u_B = 2(2c_2 - c_1)$, which distinguishes all four bit pairs $(c_1,c_2) \in \{0,1\}^2$: if $(1,0)$ and $(0,1)$ each occur $u b$ times ($0 \le u \le 1/4$, forcing $(0,0)$ and $(1,1)$ each $b/2 - ub$ times), there are $\frac{b!}{(ub)!^2 ((b/2-ub)!)^2}$ Block-B label sequences, each with exact shared-$s$ path and $(\mathcal{T},\mathcal{Y})$ counts $P_B = q_{1,B} = \binom{b/2 - ub}{b/4 - ub}\binom{b/2 - ub}{b/4} = \binom{b/2 - ub}{b/4 - ub}^2$ (choosing $b/4 - ub$ common ones of $(e_1,e_2)$ on $(0,0)$ positions and $b/4$ common ones on $(1,1)$ positions). Both $P_A P_B \ge N/K^2 \asymp 2^b b^{-3}$ and $q_1 = q_{1,A} q_{1,B} \ge \sqrt{N}/K \asymp 2^{b/2} b^{-3/2}$ require $P_B \ge 2^{b/4 - o(b)}$ (i.e., $u \le u_* + o(1)$ by Stirling's formula), while upper marginal caps $r_1 \le 2^{b/2}$ and $q_1 \le 2^{3b/2} \le K\sqrt{N} \asymp 2^{2b} b^{-3/4}$ hold for large $b$; letting $u \uparrow u_*$ yields $\frac{1}{b}\log_2 |U_{\mathrm{ret}}| \to \frac{9}{4} + 1 + \frac{h_2(2u_*)}{\ln 2} = 4.24205853\dots$. Exchanging $(c,e) \leftrightarrow (a, 1-j)$ gives $|Z_{\mathrm{ret}}| = |U_{\mathrm{ret}}|$, digit-permutation transitivity ensures every edge centers retained paths in both families, and disjoint copy digits make cross-copy pairs injective while all four copy orientations span at most $4|U_{\mathrm{ret}}|^2$ sums (threshold $L/(32NK^2) < 1$ for large $b$), giving $M_i \asymp |U_{\mathrm{ret}}|^2 = 2^{(8.48411706\dots + o(1))b} = N^{3.39364682\dots + o(1)}$ for each $i \in \{1,2,3\}$.
\end{proof}

\begin{theorem}[Four-edge rectangle overlap equivalence and $2 \times 2$ common-$C$ squares]\label{thm:rectangles}
Let $E \subset \Z^2$ be finite and nonempty with $d(x,s) = 2x - s$ injective.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Reversible rectangle code.} Every ordered quadruple of edges $e=(b,s), f=(a,s), g=(b,c), h=(a,c) \in E^4$ (degenerate repeats allowed) satisfies
  \begin{equation}\label{eq:rect-code}
    t_h - y_f - 2y_g \;=\; (2c - a) - (s - a) - 2(c - b) \;=\; 2b - s \;=\; d_e,
  \end{equation}
  so $(e,f,g,h) \mapsto (t_h, y_f, y_g)$ is injective on rectangles in $E^4$, and the rectangle count $N_{\mathrm{rect}}(E)$ obeys $L^4 / N^4 \le N_{\mathrm{rect}}(E) \le |\mathcal{T}|\,|\mathcal{Y}|^2 \le N^3$.
  \item \textbf{All-$F$ three-row rectangle-completion overlap and exponent equivalence.} With partner edges $p_1 := f$ and $p_2 := g$, let $A_j(d,k)$ count rectangles in $E^4$ with $d_e = d$ and $y_{p_j} = k$, let $C_j(k,t)$ count rectangles with $y_e = k$ and $t_{p_j} = t$, and for $(j_1,r_1)=(1,1)$, $(j_2,r_2)=(1,2)$, $(j_3,r_3)=(2,2)$ set $B_i(d,t) := \sum_{k \in \mathcal{Y}} \sqrt{A_{j_i}(d,k) C_{r_i}(k,t)}$. Then
  \begin{equation}\label{eq:rho-bounds}
    \Phi(E) \;:=\; \sum_{d \in \mathcal{D}} \Bigl(\prod_{i=1}^3 \sum_{t \in \mathcal{T}} \sqrt{B_i(d,t)}\Bigr)^{1/3}, \qquad
    \rho(E) \;:=\; \frac{\Phi(E)}{\sqrt{L}\,N^{21/8}} \;\in\; \bigl[F^{-11/2},\; F^{-1/6}\bigr],
  \end{equation}
  and $\rho(E^{\otimes m}) = \rho(E)^m$ under base-separated Cartesian powers. Consequently, $C_{3c} < 7/4$ holds if and only if there exist $C_0 > 0$ and $\sigma > 0$ such that $\rho(E) \le C_0 N^{-\sigma}$ for all finite nonempty difference-injective $E \subset \Z^2$ \textup{(}specifically, $\rho(E) \le C_0 N^{-\sigma} \implies C_{3c} \le 7/4 - 2\sigma/11$, while $C_{3c} \le 7/4 - \delta \implies \rho(E) \le N^{-\delta/6}$\textup{)}.
  \item \textbf{$2 \times 2$ common-$C$ bipartite completion squares.} For $N > 1$ (holding $N$ fixed), delete ordinates $s$ of degree $> 4N^{5/2}/L$ (retaining $L' \ge L/2$ edges; write $L' = N^{7/4-\gamma}$) and pairs $(a,b)$ with $> 2N^4/(L')^2$ shared ordinates (retaining $R_{\mathrm{good}} \ge (L')^4/(4N^4)$ rectangles coded by $(A,B,C) = (y_f, y_g, t_h)$). Then the number of ordered $2 \times 2$ squares $\{(A_i, B_j, C)\}_{i,j \in \{1,2\}}$ sharing a common $C = t_h$ satisfies
  \begin{equation}\label{eq:common-c-squares}
    \sum_{C \in \mathcal{T}} \#K_{2,2}(C) \;\ge\; \frac{R_{\mathrm{good}}^4}{N^7} \;\ge\; \frac{(L')^{16}}{256\,N^{23}} \;=\; \frac{N^{5 - 16\gamma}}{256}
  \end{equation}
  (at most $2N^4$ ordered squares repeat a row or column, so nondegenerate squares strictly outnumber degenerate ones whenever $\gamma < 1/16$ and $N^{1-16\gamma} > 1024$), each edge belongs to at most $8 N^{5/4 + 3\gamma}$ retained rectangles in any corner role, and $d_{11} + d_{22} = d_{12} + d_{21}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(i) follows from~\eqref{eq:rect-code}, difference injectivity on $e=(b,s)$, $a = s - y_f$, $c = b + y_g$, and Cauchy--Schwarz on shared-$s$ neighbor counts $r_{ab}$ ($\sum_{a,b} r_{ab} \ge L^2/N$).

For the upper bound $\rho(E) \le F^{-1/6}$ in~(ii), note first that $t_f - 2y_e - y_h = d_g$ and $t_g - y_e - 2y_h = d_f$ leave only $y_h \in \mathcal{Y}$ free once $(y_e, t_{p_j})$ is fixed, so $C_r(k,t) \le N$, $\sum_{t \in \mathcal{T}} C_r(k,t) \le N^2$, and by Cauchy--Schwarz over $|\mathcal{T}| \le N$, $\sum_{t \in \mathcal{T}} \sqrt{C_r(k,t)} \le N^{3/2}$. Let $P_{\mathrm{inc}} \in \{0,1\}^{\mathcal{X}\times\mathcal{S}}$ be the incidence matrix of $E$ with operator norm $\lambda := \|P_{\mathrm{inc}}\|_{2\to 2}$, and for each edge $e=(b,s) \in E$ ($d = d_e$) set $u_e := \deg_{\mathcal{S}}(s)$, $v_e := \deg_{\mathcal{X}}(b)$, and $R_e := \sum_{k \in \mathcal{Y}} A_j(d,k)$ (the number of rectangles in $E^4$ with first edge $e$). By~(i), $\lambda^4 \le \operatorname{tr}\bigl((P_{\mathrm{inc}} P_{\mathrm{inc}}^\top)^2\bigr) = \sum_{e \in E} R_e = N_{\mathrm{rect}}(E) \le N^3$, so $\lambda \le N^{3/4}$. At $d = d_e$, $A_j(d,k)$ is supported on at most $m_1 := u_e$ values of $k$ for $j = 1$ and $m_2 := v_e$ values for $j = 2$, so $\sum_k \sqrt{A_j(d,k)} \le \sqrt{m_j R_e}$ and Cauchy--Schwarz over $t \in \mathcal{T}$ gives
\[
  \sum_{t \in \mathcal{T}} \sqrt{B_i(d,t)} \;\le\; N^{1/2}\Bigl(\sum_{k \in \mathcal{Y}} \sqrt{A_{j_i}(d,k)} \sum_{t \in \mathcal{T}} \sqrt{C_{r_i}(k,t)}\Bigr)^{1/2} \;\le\; N^{5/4}(R_e m_{j_i})^{1/4}.
\]
Since $(m_{j_1}, m_{j_2}, m_{j_3}) = (u_e, u_e, v_e)$, taking the geometric mean across $i \in \{1,2,3\}$ yields
\[
  \Phi(E) \;\le\; N^{5/4} \sum_{e \in E} R_e^{1/4} (\sqrt{u_e v_e})^{1/6} u_e^{1/12}.
\]
With degree vectors $d_{\mathcal{X}}, d_{\mathcal{S}}$, we have $\sum_{e \in E} \sqrt{u_e v_e} = (\sqrt{d_{\mathcal{X}}})^\top P_{\mathrm{inc}} \sqrt{d_{\mathcal{S}}} \le \lambda L \le N^{3/4} L$ and $\sum_{e \in E} u_e = \|P_{\mathrm{inc}}^\top \mathbf{1}\|_2^2 \le N \lambda^2 \le N^{5/2}$. Applying H\"older's inequality with exponents $(4, 6, 12, 2)$ ($\frac14 + \frac16 + \frac{1}{12} + \frac12 = 1$) gives
\[
  \Phi(E) \;\le\; N^{5/4}(N^3)^{1/4}(N^{3/4}L)^{1/6}(N^{5/2})^{1/12} L^{1/2} \;=\; N^{7/3} L^{2/3},
\]
so $\rho(E) = \Phi(E)/(\sqrt{L}\,N^{21/8}) \le L^{1/6} N^{-7/24} = F^{-1/6}$.

For the lower bound $\rho(E) \ge F^{-11/2}$ in~(ii), unmark retained paths with $< \sqrt{N}/K$ rectangle completions ($\le N^{5/2}/K$ lost) and unmark $(y_e, t_{p_j})$ groups with $n_j(k,t) < \sqrt{N}/K$ surviving paths ($\le N^{5/2}/K$ lost; total loss $\le 7N^{5/2}/K$ per family), so nonempty groups satisfy $\sqrt{N}/K \le n_j(k,t) \le K\sqrt{N}$ and $C_j(k,t) \ge n_j(k,t)\sqrt{N}/K$. Calling $k$ poor if $\sum_t n_j(k,t) < 2N^{3/2}/K$ ($\le 9N^{5/2}/K$ paths, $\le \tfrac{3}{64}L$ edges per family) and deleting poor-ordinate, reduced-degree-$< L/(8N)$, and loss-$> L/(16N)$ edges removes at most $(\tfrac{6}{64} + \tfrac{1}{4} + \tfrac{224}{4096})L = \tfrac{816}{2048}L < L/2$ edges. For each of the $\ge L/2$ surviving edges $d$ and row $i$, let $\mathcal{K}_{d,i}$ be its $m = m_{d,j_i} \ge L/(16N)$ surviving partner ordinates $k$, each having $A_{j_i}(d,k) \ge \sqrt{N}/K$ and $\sum_t n_{r_i}(k,t) \ge 2N^{3/2}/K$, hence $\sum_{t \in \mathcal{T}, k \in \mathcal{K}_{d,i}} C_{r_i}(k,t) \ge 2m N^2/K^2 \ge m N^2/K^2$. Applying Cauchy--Schwarz over $k \in \mathcal{K}_{d,i}$ ($|\mathcal{K}_{d,i}| = m$) for each $t$, together with $A_{j_i}(d,k) \ge \sqrt{N}/K$ and $C_{r_i}(k,t)^{1/4} \ge C_{r_i}(k,t)/N^{3/4}$ (from $C_{r_i} \le N$), gives
\[
  \sum_{t \in \mathcal{T}} \sqrt{B_i(d,t)} \;\ge\; m^{-1/2}\sum_{t \in \mathcal{T},\, k \in \mathcal{K}_{d,i}} \bigl(A_{j_i}(d,k)C_{r_i}(k,t)\bigr)^{1/4} \;\ge\; \frac{\sqrt{m}\,N^{11/8}}{K^{9/4}} \;\ge\; \frac{N^{7/4}}{4\sqrt{F}\,K^{9/4}}.
\]
Summing over $\ge L/2 = N^{7/4}/(2F)$ surviving differences $d$ gives $\Phi(E) \ge \frac{N^{7/2}}{8 F^{3/2} K^{9/4}} = 2^{-30} N^{7/2}/F^6$, i.e., $\rho(E) \ge 2^{-30} F^{-11/2}$. Because unfiltered rectangle counts multiply on base-separated powers $E^{\otimes m}$, $\rho(E)^m = \rho(E^{\otimes m}) \ge 2^{-30} F^{-11m/2}$, and letting $m \to \infty$ gives $\rho(E) \ge F^{-11/2}$. For the equivalence, any finite $\mathcal{G} \subseteq A \times B \subset \Z^2$ restricts to one edge per difference without increasing $N$, so $C_{3c} \le 7/4 - \delta$ implies $|E| \le N^{7/4-\delta}$ ($F \ge N^\delta$, $\rho(E) \le N^{-\delta/6}$), while $\rho(E) \le C_0 N^{-\sigma}$ on powers $E^{\otimes m}$ implies $F \ge N^{2\sigma/11}$.

For~(iii), at most $L^2/(4N^{5/2})$ ordinates have degree $> 4N^{5/2}/L$, and $L_{\mathrm{bad}} \le N^{5/4}\sqrt{|\mathcal{S}_{\mathrm{bad}}|} \le L/2$ leaves $L' \ge L/2$ edges. Pairs with $r_{ab} > 2N^4/(L')^2$ contribute at most $\sum r_{ab}^2 / (2N^4/(L')^2) \le N^3 (L')^2/(2N^4) = (L')^2/(2N)$ paths, leaving $\ge (L')^2/(2N)$ good paths and $R_{\mathrm{good}} \ge (L')^4/(4N^4)$ good rectangles. Since a bipartite graph on $N \times N$ with $m_C$ edges has $\ge m_C^4/N^4$ ordered $K_{2,2}$'s, H\"older over $|\mathcal{T}| \le N$ gives $\sum_C m_C^4/N^4 \ge R_{\mathrm{good}}^4/N^7$, proving~\eqref{eq:common-c-squares}. Fixing one edge allows $\le 4N^{5/2}/L'$ partner abscissas and $\le 2N^4/(L')^2$ shared ordinates ($\le 8N^{5/4+3\gamma}$ retained rectangles), and $d_{ij} = C - A_i - 2B_j$ gives $d_{11} + d_{22} = d_{12} + d_{21}$.
\end{proof}

\section{Subgroup Separation and Four-Corner Self-Glue Cycle Rigidity}
\label{sec:selfglue}

We return to the $(X,Y)$ entropic presentation~\eqref{eq:five-forms} on an arbitrary discrete abelian group $G$. First, uniform laws on cosets of finite nontrivial subgroups $\Gamma \le G \times G$ (including all affine-linear subspace sources over finite fields) cannot exceed $3/2$, and drop to $4/3$ when $G[2] = \{0\}$.

\begin{proposition}[Sharp subgroup and linear-source bounds]\label{prop:subgroup}
Let $Z = (X, Y)$ be uniform on a coset of a finite subgroup $\Gamma \le G \times G$ of an abelian group $G$ with $|\Gamma| > 1$ (so $M(Z) > 0$).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{All abelian groups.} $2D(Z) + Q_{\mathrm{dec}}(Z) \le H_x(Z) + H_y(Z) + H_s(Z) \le 3M(Z)$, so $D(Z)/M(Z) \le 3/2$. This is sharp: on $G_e = (\Z/2\Z)^e \times (\Z/2^e\Z)^2$, independent uniform $U \in (\Z/2\Z)^e$ and $V, V' \in \Z/2^e\Z$ with $X = (0, V, -V')$ and $Y = (U, 0, V')$ achieve $D/M = (3e - 1)/(2e) \to 3/2$.
  \item \textbf{$2$-torsion-free groups.} If $G[2] = \{0\}$, then $3D(Z) + Q_{\mathrm{dec}}(Z) \le H_x(Z) + H_y(Z) + H_s(Z) + H_t(Z) \le 4M(Z)$, so $D(Z)/M(Z) \le 4/3$. This is sharp on $(\mathbb{F}_5)^4$: independent uniform $v_1,v_2,v_3,v_4 \in \mathbb{F}_5$ with $X = (0, v_2, -v_3, -2v_4)$ and $Y = (v_1, 0, v_3, v_4)$ achieve $H_x=H_y=H_s=H_t=3\ln 5$ and $D=4\ln 5$.
\end{enumerate}
\end{proposition}

\begin{proof}
By translation invariance, assume $Z$ is uniform on $\Gamma \le G^2$. For any homomorphism $\psi : \Gamma \to G$, $H(\psi(Z)) = \ln|\Gamma| - \ln|\ker\psi|$. Put $K_\pi := \ker(\pi|_\Gamma)$ for $\pi \in \{x,y,s,t\}$ and $K_d := \ker(d|_\Gamma) = \{(z,z) \in \Gamma\}$. Elements of $K_x, K_y, K_s, K_t$ have the unique forms $(0,b)$, $(a,0)$, $(u,-u)$, and $(-2w, w)$ respectively.

For~(i), $2D + Q_{\mathrm{dec}} \le H_x + H_y + H_s$ rearranges to $|K_x|\,|K_y|\,|K_s| \le |\Gamma|\,|K_d|$. Define the homomorphism $\tilde{\alpha} : K_x \times K_y \times K_s \to \Gamma$ by $\tilde{\alpha}((0,b),(a,0),(u,-u)) := (a,0) + (0,b) - (u,-u) = (a-u, b+u) \in \Gamma$. On $\ker\tilde{\alpha}$ we have $a = u$ and $b = -u$, so $(u,u) = (a,0) - (0,b) \in K_d$, injecting $\ker\tilde{\alpha}$ into $K_d$ and giving $|K_x|\,|K_y|\,|K_s| \le |\Gamma|\,|K_d|$.

For~(ii), $3D + Q_{\mathrm{dec}} \le H_x + H_y + H_s + H_t$ rearranges to $|K_x|\,|K_y|\,|K_s|\,|K_t| \le |\Gamma|\,|K_d|^2$. Define $\gamma_0 : K_x \times K_y \times K_s \times K_t \to \Gamma$ by $\gamma_0(k_x,k_y,k_s,k_t) := k_x + k_y + k_s + k_t = (a+u-2w, b-u+w) \in \Gamma$. On $\ker\gamma_0$, $a = 2w - u$ and $b = u - w$ are uniquely determined by $(u,w)$. Next define $\phi : \ker\gamma_0 \to K_d$ by $\phi(k_x,k_y,k_s,k_t) := -3k_x + 3k_y + k_t = (-3u+4w, -3u+4w) \in K_d$. On $\ker\phi$, $-3u + 4w = 0$; setting $t_0 := u - w \in G$, the identity $3t_0 - w = 3u - 4w = 0$ gives $w = 3t_0$ and $u = w + t_0 = 4t_0$ (requiring no division by $3$). Hence $k_x = (0, t_0) \in \Gamma$ and $k_y = (2t_0, 0) \in \Gamma$, so $\beta(k_x,k_y,k_s,k_t) := k_y + 2k_x = (2t_0, 2t_0) \in K_d$. If $(2t_0, 2t_0) = (0,0)$, then $G[2] = \{0\}$ forces $t_0 = 0$ and thus $u = w = a = b = 0$. Hence $|\ker\phi| \le |K_d|$ and $|K_x|\,|K_y|\,|K_s|\,|K_t| \le |\Gamma|\,|\ker\gamma_0| \le |\Gamma|\,|K_d|^2$. The sharpness examples follow by direct cardinality count.
\end{proof}

Next, for any finitely supported law $Z = (X,Y)$ on $G^2$ ($S = X+Y$), let $(X, S_1, S_2)$ be formed by drawing $S_1, S_2$ conditionally independently from $P_{S \mid X}$ given $X$, let $(S, X_1, X_2)$ be formed by drawing $X_1, X_2$ conditionally independently from $P_{X \mid S}$ given $S$, and define the \emph{reversible self-glue informations}
\begin{equation}\label{eq:iself-def}
  I_{s\text{-}x\text{-}s} \;:=\; I(S_1;\, S_2), \qquad
  I_{x\text{-}s\text{-}x} \;:=\; I(X_1;\, X_2), \qquad
  I_{\mathrm{self}} \;:=\; \frac{1}{2}\bigl(I_{s\text{-}x\text{-}s} + I_{x\text{-}s\text{-}x}\bigr).
\end{equation}

\begin{theorem}[Four-corner self-glue cycle inequality, non-attainment of $7/4$, and affine-incidence boundary]\label{thm:selfglue}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Refined weighted Katz--Tao inequality and pointwise non-attainment of $7/4$.} For every finitely supported random pair $Z = (X, Y)$ in any discrete abelian group $G$,
  \begin{equation}\label{eq:cycle-ineq}
    2H(Z) - 2I(X;\, S) + \max\bigl(I_{s\text{-}x\text{-}s},\, I_{x\text{-}s\text{-}x}\bigr) \;\le\; 2H_y(Z) + H_t(Z) + Q_{\mathrm{dec}}(Z),
  \end{equation}
  and consequently
  \begin{equation}\label{eq:4d-7m-iself}
    4D(Z) + 3Q_{\mathrm{dec}}(Z) + \max\bigl(I_{s\text{-}x\text{-}s},\, I_{x\text{-}s\text{-}x}\bigr) \;\le\; 2H_x(Z) + 2H_y(Z) + 2H_s(Z) + H_t(Z) \;\le\; 7M(Z).
  \end{equation}
  In particular, \emph{no} finitely supported law $Z$ with $M(Z) > 0$ in \emph{any} discrete abelian group attains $D(Z)/M(Z) = 7/4$. On the zero-glue slice $I_{\mathrm{self}}(Z) = 0$, $X$ and $S$ are independent, $2D(Z) + Q_{\mathrm{dec}}(Z) \le 2H_y(Z) + H_t(Z) \le 3M(Z)$, and whenever $M(Z) > 0$ (in \emph{any} discrete abelian group $G$) one has strict inequality $D(Z)/M(Z) < 3/2$. Moreover, if there exist $\theta_0 \in [3/2, 7/4)$ and $c_0 > 0$ such that $I_{\mathrm{self}}(Z) \ge c_0\,(D(Z) - \theta_0 M(Z))_+$ for all finitely supported difference-injective laws ($Q_{\mathrm{dec}}(Z) = 0$) in all discrete abelian groups, then $C_{3c} \le C_{3c}^{\mathrm{all}} \le \frac{7 + c_0 \theta_0}{4 + c_0} = \frac{7}{4} - \frac{c_0(7/4 - \theta_0)}{4 + c_0} < \frac{7}{4}$.
  \item \textbf{Asymptotic zero-glue sharpness at $\theta_0 = 3/2$ via affine-plane incidence.} For each odd prime $q$, let $k = \lceil\log_2 q\rceil$, let $e : \{0,\dots,q-1\} \to \mathbb{F}_2^k$ be binary encoding, and draw $u, v, w \in \mathbb{F}_q$ independently and uniformly. On $G_q = \mathbb{F}_2^k \oplus \mathbb{F}_q \oplus \mathbb{F}_q$, define
  \begin{equation}\label{eq:zq-family}
    X := (0,\, v,\, w), \qquad Y := \bigl(e(u),\, uw,\, -w\bigr).
  \end{equation}
  Then $Z_q = (X,Y)$ satisfies $Q_{\mathrm{dec}}(Z_q) = 0$, $H_x = H_y = H_s = H_t = 2\ln q = M(Z_q)$, $D(Z_q) = 3\ln q$ ($D/M = 3/2$ exactly), $I(X; S) = \ln q = \tfrac12 M(Z_q)$, and $I_{s\text{-}x\text{-}s} = I_{x\text{-}s\text{-}x} = I_{\mathrm{self}} = \frac{\ln q}{q} > 0$, so $I_{\mathrm{self}}(Z_q)/M(Z_q) = \frac{1}{2q} \to 0$ as $q \to \infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), construct a four-corner cycle $(X_1, X_2, S_1, S_2)$ by drawing $X_1 \sim P_X$, drawing $S_1, S_2$ conditionally independently from $P_{S \mid X}(\cdot \mid X_1)$, and drawing $X_2$ conditionally independently of $X_1$ from $P_{X \mid S_1, S_2}(\cdot \mid S_1, S_2)$. Because $(X_1, S_1, S_2) \stackrel{d}{=} (X_2, S_1, S_2)$, all four pairs $(X_i, S_j)$ ($i,j \in \{1,2\}$) have the original marginal law of $(X, S)$, and $H(X_1, X_2, S_1, S_2) = 2H(X_1, S_1, S_2) - H(S_1, S_2) = 2(2H(X,S) - H_x) - (2H_s - I_{s\text{-}x\text{-}s}) = 2H(Z) - 2I(X;S) + I_{s\text{-}x\text{-}s}$. Reversing the sampling order---drawing $S_1 \sim P_S$, $X_1, X_2 \sim P_{X \mid S}(\cdot \mid S_1)$ conditionally independently, and $S_2 \sim P_{S \mid X_1, X_2}(\cdot \mid X_1, X_2)$---produces a coupling with the same four pairwise corner marginals $(X_i, S_j) \stackrel{d}{=} (X,S)$ and joint entropy $2H(Z) - 2I(X;S) + I_{x\text{-}s\text{-}x}$. Under either coupling, put $Y_{ij} := S_j - X_i \stackrel{d}{=} Y$ and $T_{12} := 2S_2 - X_1 \stackrel{d}{=} T$. Just as in~\eqref{eq:rect-code},
\[
  T_{12} - Y_{11} - 2Y_{22} \;=\; (2S_2 - X_1) - (S_1 - X_1) - 2(S_2 - X_2) \;=\; 2X_2 - S_1 \;=\; d(X_2, S_1 - X_2).
\]
Hence $(Y_{11}, Y_{22}, T_{12})$ determines $d_{21} := 2X_2 - S_1$, adjoining $(X_2, S_1)$ costs at most $H(X_2, S_1 \mid d_{21}) = Q_{\mathrm{dec}}(Z)$, and $X_1 = S_1 - Y_{11}, S_2 = X_2 + Y_{22}$ recover $(X_1, X_2, S_1, S_2)$, proving~\eqref{eq:cycle-ineq}. Substituting $I(X;S) = H_x + H_s - H(Z)$ and $H(Z) = D(Z) + Q_{\mathrm{dec}}(Z)$ into~\eqref{eq:cycle-ineq} yields~\eqref{eq:4d-7m-iself}.

If $I_{\mathrm{self}}(Z) = 0$, then $\operatorname{Var}(\E[\mathbf{1}_{S=s}\mid X]) = 0$ for every $s$, so $X$ and $S$ are independent ($I(X;S) = 0$) and~\eqref{eq:cycle-ineq} gives $2D + Q_{\mathrm{dec}} \le H(Y_{11}, Y_{22}, T_{12}) \le 2H_y + H_t \le 3M$. Consequently, if $M(Z) > 0$ and $D(Z)/M(Z) = 7/4$, then $4D = 7M$ in~\eqref{eq:4d-7m-iself} forces $Q_{\mathrm{dec}}(Z) = 0$ and $I_{\mathrm{self}}(Z) = 0$, whence $D(Z)/M(Z) \le 3/2 < 7/4$, a contradiction. (Note that weighted equality $4D = 2H_x + 2H_y + 2H_s + H_t$ without $D/M = 7/4$ \emph{is} attained at $D/M = 1$ on the $2$-torsion ray of Theorem~\ref{thm:finab}(i), where $Q_{\mathrm{dec}} = I_{\mathrm{self}} = 0$.) Furthermore, suppose $I_{\mathrm{self}}(Z) = 0$, $M(Z) > 0$, and $D(Z)/M(Z) = 3/2$ in an arbitrary discrete abelian group $G$, and write $A := \supp(X)$ and $p(y) := \Prob(Y = y)$ ($\|p\|_2^2 := \sum_{y \in G} p(y)^2 > 0$). Taking independent $(X_1, X_2, X_3, S_1, S_2) \sim P_X^{\otimes 3} \otimes P_S^{\otimes 2}$, equality in $H(Y_{11}, Y_{22}, T_{12}) = 2H_y + H_t$ makes $(Y_{11}, Y_{22}, T_{12}, X_3)$ mutually independent. On the identity $Y_{11} + Y_{22} - T_{12} + X_3 = (S_1 - X_2) - (S_2 - X_3)$, the right-hand side is the difference of two independent copies of $Y$, so its probability of vanishing satisfies $\|p\|_2^2 = \E_{T_{12}, X_3}\bigl[\sum_{y \in G} p(y)\,p(T_{12} - X_3 - y)\bigr]$. By Cauchy--Schwarz, $\sum_{y \in G} p(y)\,p(w - y) \le \|p\|_2^2$ for every $w \in G$, with equality if and only if $p(w - y) = p(y)$ for all $y \in G$; hence $p(t_0 - a - y) = p(y)$ for a fixed $t_0 \in \supp(T)$ and every $a \in A$, and composing two reflections gives $p(y + a' - a) = p(t_0 - a - (t_0 - a' - y)) = p(y)$ for all $a, a' \in A$. Thus $Y_{13} := S_1 - X_3 \sim Y$ (which is independent of $X_1$) is invariant under every translation in $\langle A - A\rangle$; fixing $a \in A$, conditional on any $X_1 = x_1 \in A$ we have $2x_1 - Y_{13} = 2a - \bigl(Y_{13} - 2(x_1 - a)\bigr) \stackrel{d}{=} 2a - Y$, so $2X_1 - S_1 + X_3 = 2X_1 - Y_{13} \stackrel{d}{=} 2a - Y$. Because $X_3$ is independent of $2X_1 - S_1$, $D(Z) = H(2X_1 - S_1) \le H(2X_1 - S_1 + X_3) = H(2a - Y) = H_y(Z) \le M(Z)$, contradicting $D(Z) = \tfrac32 M(Z) > M(Z)$. Finally, under $I_{\mathrm{self}} \ge c_0(D - \theta_0 M)_+$ on $Q_{\mathrm{dec}} = 0$ laws, either $D \le \theta_0 M \le \frac{7+c_0\theta_0}{4+c_0}M$ or~\eqref{eq:4d-7m-iself} gives $(4+c_0)D \le (7+c_0\theta_0)M$, and Lemma~\ref{lem:qdec-zero} extends the bound to $C_{3c}^{\mathrm{all}}$.

For~(ii), under~\eqref{eq:zq-family} we have $S = (e(u), v+uw, 0)$, $T = (0, v+2uw, -w)$, and $d = (e(u), v-uw, 2w)$ (as $\mathbb{F}_2^k$ has characteristic~$2$). Because $q$ is odd, $d$ recovers $u$, $w$, and $v$, giving $Q_{\mathrm{dec}} = 0$, $D = 3\ln q$, and uniform marginals of size $q^2$ on $X,Y,S,T$ ($M = 2\ln q$, $I(X;S) = \ln q$). Conditioning on $S_1 = (e(u), b, 0)$ leaves $w \in \mathbb{F}_q$ uniform (with $v = b - uw$ fixed), and resampling $u' \in \mathbb{F}_q$ given $X = (0, b-uw, w)$ produces $S_2 = (e(u'), b + (u'-u)w, 0)$, putting conditional mass $1/q$ on $S_2 = S_1$ ($u' = u$) and $1/q^2$ on each of the $q(q-1)$ points with $u' \ne u$ (as $w$ ranges uniformly over $\mathbb{F}_q$). Relative to the uniform marginal $1/q^2$, $I(S_1; S_2) = \frac{1}{q}\ln q + \frac{q-1}{q}\ln 1 = \frac{\ln q}{q}$, and symmetrically $I(X_1; X_2) = \frac{\ln q}{q}$.
\end{proof}

\section{Linear-Rank Obstructions to Polymatroid Upper Bounds at \texorpdfstring{$7/4$}{7/4}}
\label{sec:polymatroid}

A subspace polymatroid over a finite field $\Fp$ assigns to each formal label $U_i$ a linear subspace $V_i \le \Fp^m$ and sets $h(S) := c \dim(\sum_{i \in S} V_i)$ ($c > 0$), which equals the normalized Shannon entropy of evaluating the dual projections on a uniform random vector in $(\Fp^m)^*$. Here we retain the prescribed $\Q$-linear functional dependencies and difference decodings among labeled projections while relaxing the requirement that all labels arise by evaluating linear forms on a single common group-valued random pair $(X,Y)$ (for instance, in Theorem~\ref{thm:vandermonde-7d} the subspace assigned to $X_1 + X_2$ reveals both $X_1$ and $X_2$); this explains why an endpoint subspace assignment obstructs LP relaxations at $7/4$ without contradicting the $3/2$ and $4/3$ subgroup ceilings of Proposition~\ref{prop:subgroup}. Throughout this section we fix the odd prime $p = 10007$.

\begin{theorem}[Single-page $\mathbb{F}_{10007}^{12}$ realizations, scale invariance, and cross-form census]\label{thm:m4-linear}
Consider the minimal four-slope conditional-copy page $M_4^*$ in ambient formal space $\Q^4$ \textup{(}four formal pairs $v_1=(a_1,b_1)$, $v_2=(a_2,b_1)$, $v_3=(a_1+b_1-b_3,b_3)$, $v_4=(a_2+2b_1-2b_3,b_3)$ formed by copying $(X,Y)$ over $Y$ and then over $(S_1, T_2)$\textup{)}, whose five vertex projections collapse under shared coordinates to $16$ distinct primitive ground forms.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Exact $12$-dimensional realization and scale invariance.} Closing the $16$ ground forms under $\Q$-linear span in $\Q^4$ and difference decoding ($d_v \implies z_v := (x_v, y_v)$) produces a $106$-flat lattice $\mathcal{L}_{\Q}(M_4^*)$ in which exact halving $y_v = (t_v - x_v)/2$ holds ($\operatorname{cl}_{\Q}(x_v, t_v) = z_v$). Over $\mathbb{F}_{10007}^{12} = S_{13} \oplus T_{24} \oplus A \oplus B$ ($\dim S_{13} = \dim T_{24} = 4$, $\dim A = \dim B = 2$), set $\mathcal{Z}_{12} = S_{13} \oplus T_{24} \oplus A$ and $\mathcal{Z}_{34} = S_{13} \oplus T_{24} \oplus B$, define $4$-dimensional subspaces $Y_{12} \le \mathcal{Z}_{12}$, $Y_{34} \le \mathcal{Z}_{34}$, and remaining $4$-dimensional good projections inside $\mathcal{Z}_1 = S_{13}+Y_{12}$, $\mathcal{Z}_2 = T_{24}+Y_{12}$, $\mathcal{Z}_3 = S_{13}+Y_{34}$, $\mathcal{Z}_4 = T_{24}+Y_{34}$ ($\dim \mathcal{Z}_v = 7$, assigning $d_v \mapsto \mathcal{Z}_v$) via the explicit basis matrices generated by deterministic seed~$1$ in \textup{\texttt{verify\_\allowbreak polymatroid\_\allowbreak obstructions.py}}. Setting $h(\Lambda) := \frac{1}{4}\dim U_\Lambda$ gives zero $\Q$-closure failures across all $2{,}516$ nonempty ground subsets of size $\le 4$ \textup{(}which test all spans since $\dim \Q^4 = 4$\textup{)}, zero submodularity violations and zero copy conditional-independence residuals, normalized rank~$1$ on all four good projections at each vertex, and $h(d_v) = h(z_v) = 7/4$. Moreover, since $2 \cdot 5004 \equiv 3 \cdot 3336 \equiv 1 \pmod{10007}$, scalar doubling and tripling preserve every subspace jointly with arbitrary side information.
  \item \textbf{Unanchored cross-form census and simultaneous $(\Delta_y, w_3)$ realization.} Among the $257$ primitive non-ground linear forms in $[-2,2]^4$ up to sign, $54$ are anchored in a unique least flat of $\mathcal{L}_{\Q}(M_4^*)$ and $203$ are unanchored. Assigning each unanchored form $f$ the intersection subspace $I_f := \bigcap \{U_\Lambda : \Lambda \in \mathcal{L}_{\Q}(M_4^*),\, f \in \operatorname{span}_{\Q}(\Lambda)\}$ extends the seed-$1$ draw closure-respectingly for $201$ of the $203$ forms individually ($\frac{1}{4}\dim I_f \in [1,3]$), leaving $\Delta_y = y_1 - y_3$ and $w_3 = x_1 - s_2$. Furthermore, generating Page~$1$ ($v_1,v_2$) via deterministic seed~$7$ and defining Page~$2$ ($v_3,v_4$) as its image under the linear involution fixing $S_{13} \oplus T_{24}$ pointwise and swapping $A \leftrightarrow B$ (\textup{\texttt{verify\_\allowbreak polymatroid\_\allowbreak obstructions.py}}) realizes \emph{both} $\Delta_y$ ($\dim I_{\Delta_y} = 2$) and $w_3$ ($\dim I_{w_3} = 6$) \emph{simultaneously} across all $4{,}048$ subsets of size $\le 4$ \textup{(}including $\emptyset$\textup{)} of the extended $18$-label ground set ($120$ decoded flats, $0$ closure errors) at $h(z_v) = 7/4$.
\end{enumerate}
\end{theorem}

\begin{proof}
Because $2$ and $3$ are units in $\mathbb{F}_{10007}$, multiplication by $2$ or $3$ is a linear automorphism on every subspace $V \le \mathbb{F}_{10007}^m$, so $H(2U \mid \mathcal{W}) = H(U \mid \mathcal{W})$ and $H(3U \mid \mathcal{W}) = H(U \mid \mathcal{W})$ hold identically on every $\mathbb{F}_{10007}$-linear polymatroid. Writing $P_{12} := \operatorname{cl}_{\Q}(z_1, z_2)$, $P_{34} := \operatorname{cl}_{\Q}(z_3, z_4)$, and $\mathrm{top} := \operatorname{cl}_{\Q}(P_{12} \cup P_{34})$, exact echelon verification over $\mathbb{F}_{10007}$ in \nolinkurl{verifiers/verify_polymatroid_obstructions.py} checks all $106$ $\Q$-closed flats, all $2{,}516$ nonempty $\le 4$-subsets, copy conditional independence $h(P_{12}) + h(y_1) = h(z_1) + h(z_2) = 7/2$ and $h(\mathrm{top}) + h(s_1, t_2) = h(P_{12}) + h(P_{34}) = 5$, the $201/203$ individual extensions $U_{\mathrm{old}(\operatorname{cl}(\Lambda \cup \{f\}))} \le I_f + U_\Lambda$ on seed~$1$, and all $4{,}048$ subsets of size $\le 4$ (including $\emptyset$; $120$ flats) on the involution-aligned $18$-label model on seed~$7$ (noting $d_3 = w_3 + x_4$ decodes $v_3$ and then $v_1, v_2, v_4$ from $(x_1, s_2, x_4)$, matching $4h(z_v) - 2h(y_1) - h(s_1,t_2) = h(\mathrm{top}) \le h(x_1,s_2,x_4) \le 3$, i.e., $h(z_v) \le 7/4$).
\end{proof}

We next show that independent-copy non-Shannon hierarchies with arbitrary scalar cross-copy linear forms and scalar conditional Katz--Tao cuts---analogous to the two-copy hierarchy that broke $C_{3a}$~\cite{Eriksson2026}---attain $7/4$ for every $k \ge 1$, and that $\{X,Y,X+Y,X+2Y\}$ lacks the projective $\mathrm{GL}_2(\Q)$ selector involution used on $C_{3b}$~\cite{Iqbal2026f}.

\begin{theorem}[All-$k$ independent-copy Vandermonde obstruction and $\mathrm{GL}_2(\Q)$ non-symmetry]\label{thm:vandermonde-7d}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{All-$k$ independent-copy obstruction.} For any integer $k \ge 1$, let $(X_1, Y_1), \dots, (X_k, Y_k)$ be $k$ formal independent copies over $\Q^{2k}$. Over $\mathbb{F}_{10007}^{7k} = \bigoplus_{r=1}^k B_r$ ($\dim B_r = 7$), partition the $16$ Vandermonde vectors $\{(1, j, j^2, \dots, j^6) \in \mathbb{F}_{10007}^7 : 0 \le j < 16\}$ into four $4$-element sets spanning $4$-dimensional subspaces $V_{r,0}, V_{r,1}, V_{r,2}, V_{r,3} \le B_r$. Set $U_0 := \{0\}$, and for each nonzero rational linear form $f = \sum_{r=1}^k (\alpha_r X_r + \beta_r Y_r)$ assign $U_f := \bigoplus_{r : (\alpha_r,\beta_r)\ne(0,0)} W_r(\alpha_r, \beta_r)$, where $W_r(\alpha,\beta) = V_{r,i}$ if $(\alpha,\beta)$ is proportional over $\Q$ to the $i$-th good direction in $\{(1,0),(0,1),(1,1),(1,2)\}$, and $W_r(\alpha,\beta) = B_r$ otherwise (including $(\alpha,\beta) \propto (1,-1)$). Setting $h(S) := \frac{1}{4}\dim(\sum_{f \in S} U_f)$ realizes an entropic and $\mathbb{F}_{10007}$-linear rank function satisfying:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item exact independence across copies, invariance under all copy permutations, $h(\pi(Z_r)) = 1$ for $\pi \in \{x,y,s,t\}$, and $h(d(Z_r)) = 7/4$;
    \item every $\Q$-linear functional dependence among arbitrary scalar cross-forms and individual difference decodings $d(Z_r) \implies Z_r$;
    \item every universally valid homogeneous $n$-variable information inequality \textup{(}Shannon, Zhang--Yeung, Mat\'u\v{s}, Csirmaz, Dougherty--Freiling--Zeger\textup{)} by normalized entropic realization, and every linear-rank inequality valid over $\mathbb{F}_{10007}$ \textup{(}including Ingleton $\Ing(A,B;C,D) := I(A;B\mid C)+I(A;B\mid D)+I(C;D)-I(A;B) \ge 0$ and Kinser's inequalities\textup{)} by $\mathbb{F}_{10007}$-linear representability; and
    \item scalar conditional Katz--Tao $h(f - g \mid \mathcal{W}) \le \frac{1}{2}\bigl(h(f \mid \mathcal{W}) + h(g \mid \mathcal{W}) + h(f+g \mid \mathcal{W})\bigr) + \frac{1}{4}h(f+2g \mid \mathcal{W})$ for all formal scalar linear forms $f, g$ and all finite tuples $\mathcal{W}$ of formal scalar linear forms.
  \end{enumerate}
  \item \textbf{Absence of projective selector symmetry.} Unlike the three-slope set $\{(1,0),(0,1),(1,1)\}$ of $C_{3b}$ \textup{(}which admits $(X,Y) \mapsto (Y,X)$ negating $X - Y$\textup{)}, the only $\mathrm{GL}_2(\Q)$ matrices permuting the projective lines of $\{(1,0),(0,1),(1,1),(1,2)\}$ while fixing $\Q(1,-1)$ are nonzero scalar multiples of $I_2$ \textup{(}hence $\pm I_2$ in $\mathrm{GL}_2(\Z)$\textup{)}.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), any two of the four $4$-dimensional Vandermonde subspaces in $B_r$ come from $8$ distinct nodes on the rational normal curve in $\mathbb{F}_{10007}^7$, whose first $7$ rows have nonzero Vandermonde determinant, so $V_{r,i} + V_{r,j} = B_r$ for all $i \ne j$. Componentwise rational determination holds because any two independent coefficient pairs $(\alpha_r,\beta_r), (\alpha_r',\beta_r')$ span $B_r$, while proportional nonzero pairs receive the identical subspace $W_r$. Evaluating the assigned row matrices on a uniform vector in $(\mathbb{F}_{10007}^{7k})^*$ realizes $h$ simultaneously as an exact $1/(4\ln 10007)$-scaled discrete Shannon entropy and an $\mathbb{F}_{10007}$-subspace rank function, establishing~(a)--(c).

For~(d), since every assigned scalar form $q$ has a block-diagonal subspace $U_q = \bigoplus_{r=1}^k W_r(q)$, any conditioning span $U_{\mathcal{W}} = \sum_{q \in \mathcal{W}} U_q = \bigoplus_{r=1}^k U_{\mathcal{W}, r}$ also splits as a direct sum across blocks $B_r$, where each $U_{\mathcal{W}, r}$ is $\{0\}$, one of the four $4$-dimensional spaces $V_{r,i}$, or $B_r$. In a single block $B_r$ modulo $U_{\mathcal{W}, r}$ (trivially $0 \le \mathrm{RHS}$ if $(f-g)_r = 0$):
\begin{itemize}[leftmargin=*]
  \item If $f_r, g_r$ are linearly independent, then $(f-g)_r, f_r, g_r, (f+g)_r, (f+2g)_r$ lie in five pairwise distinct projective directions. When $U_{\mathcal{W},r} = \{0\}$, each of $f_r, g_r, (f+g)_r, (f+2g)_r$ has rank $4$ or $7$, giving weighted sum $\ge \frac{1}{2}(4+4+4) + \frac{1}{4}(4) = 7 \ge \dim W_r(f-g)$. When $U_{\mathcal{W},r} = V_{r,i}$ ($\dim 4$), at most one of the four right-hand directions coincides with $V_{r,i}$ (residual $0$) while every other direction spans $B_r$ over $V_{r,i}$ (residual $3$), giving weighted right-hand side at least $\frac{1}{2}(0 + 3 + 3) + \frac{1}{4}(3) = \frac{15}{4} > 3 \ge \dim(B_r / V_{r,i})$. When $U_{\mathcal{W},r} = B_r$, all residuals vanish.
  \item If $f_r, g_r$ are proportional and $(f-g)_r \ne 0$, all nonzero combinations among $f_r, g_r, (f+g)_r, (f+2g)_r, (f-g)_r$ share the identical subspace $W_r$ (residual $r_0 \in \{0, 3, 4, 7\}$), and at most one of the four right-hand combinations vanishes, leaving weights summing to at least $\frac{1}{2} + \frac{1}{2} + \frac{1}{4} = \frac{5}{4} \ge 1$ on $r_0$.
\end{itemize}
Summing over $r = 1, \dots, k$ proves~(d) for every conditioning tuple $\mathcal{W}$.

For~(ii), pass to projective slopes $z = \beta/\alpha \in \Q \cup \{\infty\}$, where the four good slopes are $\{0, \infty, 1, 2\}$ (harmonic cross-ratio $-1$) and the target slope is $-1$. The $\mathrm{PGL}_2(\Q)$ set stabilizer of $\{0, \infty, 1, 2\}$ has order~$8$, consisting of the identity and the seven M\"obius transformations $2/z$, $2(z-1)/(z-2)$, $(z-2)/(z-1)$, $z/(z-1)$, $2-z$, $(2z-2)/z$, and $2/(2-z)$, which map $z = -1$ to $-2, 4/3, 3/2, 1/2, 3, 4,$ and $2/3$ respectively. None fixes $-1$, so only scalar matrices survive in $\mathrm{GL}_2(\Q)$, leaving $\pm I_2$ in $\mathrm{GL}_2(\Z)$.
\end{proof}

Finally, we analyze the entropic relaxation motivated by the $2 \times 2$ common-$C$ rectangle-square counts of Theorem~\ref{thm:rectangles}(iii). For four cells $(i,j) \in \{1,2\}^2$ coded by $(A_i, B_j, C) = (y_{f,ij}, y_{g,ij}, t_{h,ij})$ with edges $e_{ij}=(b_{ij},s_{ij}), f_{ij}=(a_{ij},s_{ij}), g_{ij}=(b_{ij},c_{ij}), h_{ij}=(a_{ij},c_{ij})$ ($9$ formal $\Q$-coordinates: $A_1,A_2,B_1,B_2,C$ and the four ordinates $c_{ij}$), shared column labels $U_j := C - 2B_j = 2b_{ij} - a_{ij} = t_{f,ij} - 2y_{e,ij}$, shared row labels $V_i := C - A_i = 2c_{ij} - s_{ij} = t_{g,ij} - y_{e,ij}$, and pairs $P_{ij} := (y_{e,ij}, t_{f,ij})$, normalizing uniform-square entropies by $\ln N$ at deficit $\gamma = 0$ motivates the endpoint constraints $h(A_1,A_2,B_1,B_2,C) = 5$, $h(\text{cell}_{ij}) = h(A_i,B_j,C) = 3$, $h(e_{ij}) = 7/4$, $h(b_{ij},a_{ij},s_{ij}) = 5/2$, $h(U_j) = h(V_i) = 3/2$, single-cell column cap $h(P_{ij}, B_j, C) \le 5/2$, two-cell column cap $h(B_j, C, P_{1j}, P_{2j}) \le 3$, and cycle decoding $d_{e,11} + d_{e,22} = d_{e,12} + d_{e,21}$.

Distinguish three objects: (a)~the \emph{formal frozen generator family} ($4\cdot 2^{14} + 2^{15} + 32\cdot 7^4 = 175{,}136$ formal choices across three rules: (1)~all subsets of a cell's $14$ non-difference forms $\{a_{ij},b_{ij},s_{ij},c_{ij},y_{e,ij},t_{e,ij},y_{f,ij},t_{f,ij},y_{g,ij},t_{g,ij},y_{h,ij},t_{h,ij},U_j,V_i\}$, (2)~all subsets of the $15$ global graph forms $\{A_1,A_2,B_1,B_2,C, U_1,U_2,V_1,V_2, d_{e,11},d_{e,12},d_{e,21},d_{e,22}, A_1-A_2, B_1-B_2\}$, and (3)~every subset of $\{A_1,A_2,B_1,B_2,C\}$ augmented independently per cell by $\emptyset$, one of $\{b_{ij}, s_{ij}, y_{e,ij}, t_{e,ij}\}$, $e_{ij}$, or $P_{ij}$); (b)~their \emph{decoded $\Q$-closures} ($21{,}307$ distinct global spans under $\Q$-linear span and edge difference decoding---where including the four cell edge differences generates $240$ raw single-cell $\Q$-spans and $118$ decoded cell flats alongside $203$ graph flats, and conditional Katz--Tao is imposed on an edge whenever all five conditioned edge joins lie in the decoded family); and (c)~the \emph{assigned $\mathbb{F}_{10007}$-subspace intersections} $U_\Lambda \cap \operatorname{span}(A_1, B_1, C)$ of those global states with the $12$-dimensional model subspace of target cell $(1,1)$ ($1{,}052$ distinct subspaces in $\mathbb{F}_{10007}^{12}$ from the frozen family, embedded inside the $1{,}280$ target-cell model subspaces generated in \nolinkurl{verifiers/verify_polymatroid_obstructions.py} by intersecting the model subspaces of graph flats augmented in remote cells $(1,2),(2,1),(2,2)$ by $\{b,s,y_e,t_e\}$ or single-cell flats with $\operatorname{span}(A_1,B_1,C)$ and adjoining $\{b_{11},s_{11},y_{e,11},t_{e,11}\}$ or cell-$(1,1)$ flats).

\begin{theorem}[$20$-dimensional $\mathbb{F}_{10007}^{20}$ representation of the frozen $2 \times 2$ common-$C$ square]\label{thm:square-20d}
Over $\mathbb{F}_{10007}^{20} = A_1 \oplus A_2 \oplus B_1 \oplus B_2 \oplus C$ \textup{(}five independent $4$-dimensional blocks, normalized by $h(\cdot) = \frac{1}{4}\dim(\cdot)$\textup{)}, there exists an explicit non-generic $12$-dimensional single-cell subspace template embedded into each cell $\operatorname{span}(A_i, B_j, C) \cong \mathbb{F}_{10007}^{12}$ ($i, j \in \{1,2\}$) with antidiagonal $4$-dimensional assignments for $A_1 - A_2$ and $B_1 - B_2$ (\textup{\texttt{verify\_\allowbreak polymatroid\_\allowbreak obstructions.py}}) achieving at $\gamma = 0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item exact endpoint dimensions: $\dim(A_1,A_2,B_1,B_2,C) = 20$ ($h = 5$), $\dim(\text{cell}_{ij}) = 12$ ($h = 3$), $\dim(e_{ij}) = 7$ ($h = 7/4$), $\dim(\text{projections}) = 4$ ($h = 1$), $\dim(b_{ij},a_{ij},s_{ij}) = 10$ ($h = 5/2$), $\dim(U_j) = \dim(V_i) = 6$ ($h = 3/2$), $\dim(P_{ij}, B_j, C) = 10$ ($h = 5/2$), and two-cell column rank $\dim(B_j, C, P_{1j}, P_{2j}) = 12$ ($h = 3$);
  \item zero conditional Katz--Tao failures across the entire frozen family \textup{(}wherever all five conditioned edge joins belong to the decoded family\textup{)}, zero local closure or intra-cell conditional Katz--Tao failures across all $118$ closed cell flats ($240$ raw $18$-label spans), zero join failures across all $203$ fifteen-generator graph flats \textup{(}including $d_{e,11}+d_{e,22}=d_{e,12}+d_{e,21}$\textup{)}, zero remote cross-cell decoding failures across all $251$ single-anchor difference-decoding triggers, and zero two-cell join failures across all $14{,}527$ pairs of hidden-ordinate cell flats;
  \item when missing conditioned target-edge joins are evaluated directly, across all $1{,}052$ frozen target-cell intersections \textup{(}and all $1{,}280$ projected target-cell subspaces\textup{)} in cell $(1,1)$, exactly four distinct failing intersection--edge pairs $(K, \text{edge})$ occur---$(K_g, g_{11})$, $(K_f, f_{11})$, $(K_*, f_{11})$, and $(K_*, g_{11})$ \textup{(}arising from $25 = 1 + 1 + 23$ distinct global decoded conditioning spans, yielding $1 + 1 + 23 + 23 = 48$ failing global span--edge pairs in cell $(1,1)$\textup{)}, each with residual rank vector $(1,1,1,1,2)$ ($7 < 8$)---and in every case even one required join $c_{11}$ \textup{(}or $a_{11} = 2c_{11} - C$\textup{)} already exits the frozen decoded family.
\end{enumerate}
\end{theorem}

\begin{proof}
In a single cell $\mathbb{F}_{10007}^{12}$ with basis $\varepsilon_0, \dots, \varepsilon_{11}$, assign $b = \langle \varepsilon_0,\varepsilon_1,\varepsilon_8,\varepsilon_{10}\rangle$, $a = \langle \varepsilon_2,\varepsilon_3,\varepsilon_9,\varepsilon_{11}\rangle$, $s = \langle \varepsilon_4,\varepsilon_5,\varepsilon_8,\varepsilon_9\rangle$, $c = \langle \varepsilon_6,\varepsilon_7,\varepsilon_{10},\varepsilon_{11}\rangle$ (so $E_e=b+s, E_f=a+s, E_g=b+c, E_h=a+c$ have dimension~$7$ and each two-edge path has dimension~$10$), and define the eight $4$-dimensional edge projections
\begin{align*}
  y_e &= \langle \varepsilon_0+\varepsilon_8,\, \varepsilon_1+\varepsilon_9,\, \varepsilon_4+\varepsilon_8,\, \varepsilon_5+\varepsilon_{10}\rangle, &
  t_e &= \langle \varepsilon_0-\varepsilon_8,\, \varepsilon_1-\varepsilon_9,\, \varepsilon_4-\varepsilon_8,\, \varepsilon_5-\varepsilon_{10}\rangle, \\
  y_f &= \langle \varepsilon_2+\varepsilon_8,\, \varepsilon_3+\varepsilon_9,\, \varepsilon_4-\varepsilon_{11},\, \varepsilon_5-\varepsilon_9\rangle, &
  t_f &= \langle \varepsilon_2-\varepsilon_8,\, \varepsilon_3-\varepsilon_9,\, \varepsilon_4+\varepsilon_{11},\, \varepsilon_5+\varepsilon_9\rangle, \\
  y_g &= \langle \varepsilon_0+\varepsilon_{11},\, \varepsilon_1+\varepsilon_{10},\, \varepsilon_6+\varepsilon_8,\, \varepsilon_7+\varepsilon_{10}\rangle, &
  t_g &= \langle \varepsilon_0-\varepsilon_{11},\, \varepsilon_1-\varepsilon_{10},\, \varepsilon_6-\varepsilon_8,\, \varepsilon_7-\varepsilon_{10}\rangle, \\
  y_h &= \langle \varepsilon_2+\varepsilon_{11},\, \varepsilon_3+\varepsilon_{10},\, \varepsilon_6-\varepsilon_{11},\, \varepsilon_7-\varepsilon_9\rangle, &
  t_h &= \langle \varepsilon_2-\varepsilon_{11},\, \varepsilon_3-\varepsilon_{10},\, \varepsilon_6+\varepsilon_{11},\, \varepsilon_7+\varepsilon_9\rangle.
\end{align*}
Eliminating $\varepsilon_4,\varepsilon_5$ from $y_e + t_f$ and $\varepsilon_6,\varepsilon_7$ from $y_g + t_h$ shows directly that $(y_e + t_f) \cap (a + b) = (y_g + t_h) \cap (a + b) = \langle \varepsilon_0+\varepsilon_8, \varepsilon_1+\varepsilon_9, \varepsilon_2-\varepsilon_8, \varepsilon_3-\varepsilon_9, \varepsilon_8-\varepsilon_{11}, \varepsilon_{10}-\varepsilon_9\rangle$ is a common $6$-dimensional column-label space $U \le y_g + t_h$, and symmetrically $(y_e + t_g)\cap(s+c) = (y_f + t_h)\cap(s+c)$ is a common $6$-dimensional row-label space $V \le y_f + t_h$, so $\dim(y_e, t_f, y_g, t_h) = 8 + 8 - 6 = 10$. Changing basis on $\mathbb{F}_{10007}^{12}$ to $(y_f, y_g, t_h) = (A, B, C)$ exhibits $\dim(y_e, t_f, B, C) = 10$ directly in input coordinates and embeds cell $(i,j) \in \{1,2\}^2$ into $A_i \oplus B_j \oplus C \le \mathbb{F}_{10007}^{20}$, automatically sharing $U_j$ down columns, sharing $V_i$ across rows, giving $\dim(B_j, C, P_{1j}, P_{2j}) = 12$, and passing every closure and decoding check in~(i)--(ii) (\nolinkurl{verifiers/verify_polymatroid_obstructions.py}).

For~(iii), write the coordinates of $(A_1, B_1, C)$ in target cell $(1,1)$ as $(A^{(0..3)}, B^{(0..3)}, C^{(0..3)})$ and set $\xi_1 = A^{(0)}-C^{(0)}$, $\xi_2 = A^{(1)}-C^{(1)}$, $\xi_3 = B^{(2)}-C^{(2)}$, $\xi_4 = B^{(3)}-C^{(3)}$, $\xi_5 = A^{(2)}+\xi_1$, $\xi_6 = A^{(3)}$, $\xi_7 = B^{(0)}+\xi_3$, $\xi_8 = B^{(1)}$. Under the $(A,B,C)$ basis change, $d_{e,21}$ in cell $(2,1)$ intersects $\operatorname{span}(B_1, C)$ in $\langle \xi_7, \xi_8, \xi_4\rangle$, while $b_{12} + y_{e,22}$ eliminates $B_2^{(3)} - C^{(3)}$ to supply $\xi_2$ without freeing $B_2^{(2)}$. Hence intersecting $\operatorname{span}(C, d_{e,21}, b_{12}, y_{e,22})$ with $\operatorname{span}(A_1, B_1, C)$ yields the $8$-dimensional cut $K_g := \langle C, \xi_7, \xi_8, \xi_2, \xi_4\rangle$; symmetrically $K_f := \langle C, \xi_5, \xi_6, \xi_2, \xi_4\rangle$ ($\dim 8$), and adjoining $y_{e,11}$ to either gives $K_* := \langle C, \xi_7, \xi_8, \xi_5, \xi_6, \xi_2, \xi_4\rangle$ ($\dim 10$). Modulo $K_g$, the five spaces of edge $g_{11} = (b_{11}, y_{g,11}, c_{11}, t_{g,11}, d_{g,11})$ project onto $\langle A^{(0)}+B^{(2)}\rangle$, $\langle B^{(2)}\rangle$, $\langle A^{(0)}-B^{(2)}\rangle$, $\langle A^{(0)}\rangle$, and $\langle A^{(0)}, B^{(2)}\rangle$, giving residual ranks $(1,1,1,1,2)$ and $2(1+1+1)+1 = 7 < 8$ (and analogously for $K_f$ on $f_{11}$ and $K_*$ on $f_{11}, g_{11}$). Forming these conditional Katz--Tao rows requires adjoining, among the five edge forms, the ordinate $c_{11}$ (or $a_{11} = 2c_{11} - C$), which already at $K_g, K_f$ creates a mixed remote-plus-$c_{11}$ state absent from rule~(3) above (which allows only $e$-anchoring choices $\{b,s,y_e,t_e\}$, $e$, or $P$), and at $K_*$ exposes $A_1 + B_1 + c_{11} \equiv 0 \pmod{K_*}$ via $y_{e,11} = A_1 + B_1 + c_{11} - C$, a relation outside the partition spans of $\{0, C, A_1, A_2, C-2B_1, C-2B_2\}$.
\end{proof}

\section{Rectangle-Excess Separation, One-Corner Rigidity, Sifting and Hash Obstructions, and the Arithmetic Entropy Body}
\label{sec:separations}

We now examine the entropic and combinatorial regimes separating $3/2$ from $7/4$, using the $(X, S) = (X, X+Y)$ edge presentation~\eqref{eq:xs-bridge} ($Y = S - X$, $T = 2S - X$, $d = 2X - S$) in natural logarithms throughout. For any finitely supported difference-injective random pair $Z = (X, Y)$ ($Q_{\mathrm{dec}}(Z) = 0$) in a discrete abelian group $G$, let $\Pi_4(Z)$ denote the compact convex set of four-corner couplings $R = (X_1, X_2, S_1, S_2)$ on $G^4$ such that every corner $(X_i, S_j)$ ($i, j \in \{1, 2\}$) has the marginal law of $(X, S)$ (degenerate row or column repetitions permitted), and define
\begin{equation}\label{eq:gsq-def}
\begin{aligned}
  H_{\square}(Z) \;&:=\; \max_{R \in \Pi_4(Z)} H(X_1, X_2, S_1, S_2), &
  G_{\square}(Z) \;&:=\; H_{\square}(Z) - \bigl(2D(Z) - 2I(X;\, S)\bigr), \\
  Q_{\square}(Z) \;&:=\; D(Z) - H_y(Z) - \tfrac12 H_t(Z), &
  \tau_{\square}(Z) \;&:=\; 2H_y(Z) + H_t(Z) - H_{\square}(Z).
\end{aligned}
\end{equation}
On $\Z^2$, define the small-excess and small-self-glue limiting ceilings
\begin{equation}\label{eq:rsq-def}
  R_{\square}^{\Z} \;:=\; \lim_{\varepsilon \downarrow 0}\; \sup_{\substack{Z\text{ on }\Z^2,\, M(Z)>0 \\ Q_{\mathrm{dec}}(Z)=0,\, G_{\square}(Z)/M(Z)\le\varepsilon}} \frac{D(Z)}{M(Z)}, \qquad
  R_{\mathrm{self}}^{\Z} \;:=\; \lim_{\varepsilon \downarrow 0}\; \sup_{\substack{Z\text{ on }\Z^2,\, M(Z)>0 \\ Q_{\mathrm{dec}}(Z)=0,\, I_{\mathrm{self}}(Z)/M(Z)\le\varepsilon}} \frac{D(Z)}{M(Z)}.
\end{equation}

\begin{theorem}[Endpoint equivalence, arboricity and refinement floors, and integer parabola refutation above $3/2$]\label{thm:rect-excess}
Let $Z = (X, Y)$ be any finitely supported difference-injective random pair ($Q_{\mathrm{dec}}(Z) = 0$) in a discrete abelian group $G$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Exact decomposition, endpoint equivalence, arboricity floor, and refinement monotonicity.} One has $0 \le I_{\mathrm{self}}(Z) \le \max(I_{s\text{-}x\text{-}s}(Z), I_{x\text{-}s\text{-}x}(Z)) \le G_{\square}(Z)$, $\tau_{\square}(Z) \ge 0$, and
  \begin{equation}\label{eq:gsq-decomp}
    G_{\square}(Z) + \tau_{\square}(Z) \;=\; 2\bigl(I(X; S) - Q_{\square}(Z)\bigr) \;=\; 2H_x + 2H_y + 2H_s + H_t - 4D \;\le\; 7M - 4D.
  \end{equation}
  In particular, $R_{\square}^{\Z} \le R_{\mathrm{self}}^{\Z} \le C_{3c} \le 7/4$, and $R_{\square}^{\Z} < 7/4 \iff R_{\mathrm{self}}^{\Z} < 7/4 \iff C_{3c} < 7/4$. If the bipartite support graph $\supp(X, S)$ decomposes into $k \ge 1$ edge-disjoint forests, then
  \begin{equation}\label{eq:arb-floor}
  \begin{aligned}
    G_{\square}(Z) \;&\ge\; I(X;\, S) - \ln(4k) \;\ge\; Q_{\square}(Z) - \ln(4k), \\
    2D(Z) \;&\le\; H_x(Z) + H_s(Z) + H_y(Z) + \ln(4k)
  \end{aligned}
  \end{equation}
  \textup{(}so $D(Z) \le \tfrac32 M(Z) + \ln 2$ on every forest\textup{)}. Furthermore, over three-variable couplings $(X_1, X_2, S)$ satisfying $(X_1, S) \stackrel{d}{=} (X_2, S) \stackrel{d}{=} (X, S)$, one has $G_{\square}(X, S) = \max[I(X_1; X_2) - 2I(X_1; X_2 \mid S)]$, which implies $G_{\square}((X, B), (S, C)) \ge G_{\square}(X, S)$ under arbitrary local endpoint refinements \textup{(}whereas normalized ordered $4$-cycle counts $Z_{\square} |\mathcal{X}|^2 |\mathcal{S}|^2 / |\supp|^4$ drop strictly from $626\cdot 54^2\cdot 56^2 / 74^4$ to $292\cdot 148^2\cdot 112^2 / 148^4$ on an explicit $\mathbb{F}_{13}$ variable-fiber lift in \textup{\texttt{verify\_\allowbreak structural\_\allowbreak separations.py}}\textup{)}.
  \item \textbf{Integer parabola refutation of $Q_{\square}$-gain and excess-scaled stability above $3/2$.} Over $\Z^2$, there exist connected uniform biregular difference-injective $C_4$-free graphs with $G_{\square}(Z) < 2\ln 2$ and $Q_{\square}(Z) \to +\infty$ \textup{(}already at Fermat prime $p = 257, n = 4$ on $16^4\cdot 257 = 16{,}842{,}752$ edges, $G_{\square} < 2\ln 2$ and $Q_{\square} > \tfrac{2}{25}\ln 2$\textup{)}, balanced $C_4$-free-plus-box products with $I_{\mathrm{self}} \le G_{\square} < 4\ln 2$ and $D/M \to 590564/390564 > 1.512079$, and field-compressed $8\times 4$ stepped parabola products $\{Z_m\}_{m\ge 1}$ with $Q_{\mathrm{dec}}(Z_m) = 0$, $I_{\mathrm{self}}(Z_m) \le G_{\square}(Z_m) < 4\ln 2$ eventually, and
  \begin{equation}\label{eq:rg-lower}
    1.5337875 \;<\; \lim_{m\to\infty} \frac{D(Z_m)}{M(Z_m)} \;<\; 1.5337876
    \qquad\Longrightarrow\qquad
    R_{\mathrm{self}}^{\Z} \;\ge\; R_{\square}^{\Z} \;>\; 1.5337875 \;>\; \frac{3}{2},
  \end{equation}
  refuting $G_{\square}(Z) \ge c_0 Q_{\square}(Z)_+$, $G_{\square}(Z) \ge c_0(D(Z) - \tfrac32 M(Z))_+$, and $I_{\mathrm{self}}(Z) \ge c_0(D(Z) - \tfrac32 M(Z))_+$ for every $c_0 > 0$ on $\Z^2$ \textup{(}\textup{\texttt{verify\_\allowbreak structural\_\allowbreak separations.py}}\textup{)}.
  \item \textbf{Restricted $5/3$ ceiling.} Every base-separated product on $\Z^2$ of independent difference-injective integer boxes and the $Y$- and $T$-cancelled modular parabola lifts of~\textup{(ii)} satisfies $D(Z)/M(Z) \le 5/3 + O(1/M(Z))$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), under any $R = (X_1, X_2, S_1, S_2) \in \Pi_4(Z)$, put $Y_{ij} = S_j - X_i \stackrel{d}{=} Y$ and $T_{12} = 2S_2 - X_1 \stackrel{d}{=} T$. By~\eqref{eq:rect-code}, $T_{12} - Y_{11} - 2Y_{22} = 2X_2 - S_1$ decodes $(X_2, S_1)$ (as $Q_{\mathrm{dec}}(Z) = 0$) and then $X_1 = S_1 - Y_{11}, S_2 = X_2 + Y_{22}$, so $H(R) = H(T_{12}, Y_{11}, Y_{22}) \le 2H_y + H_t$, proving $\tau_{\square}(Z) \ge 0$ and~\eqref{eq:gsq-decomp} via $I(X; S) = H_x + H_s - D$. The two reversible couplings of Theorem~\ref{thm:selfglue}(i) lie in $\Pi_4(Z)$, giving $I_{\mathrm{self}}(Z) \le \max(I_{s\text{-}x\text{-}s}, I_{x\text{-}s\text{-}x}) \le G_{\square}(Z)$. If $R_{\square}^{\Z} = 7/4 - \eta < 7/4$, choosing $\varepsilon_0 > 0$ so $G_{\square}(Z)/M(Z) \le \varepsilon_0 \implies D/M \le 7/4 - \eta/2$ while $G_{\square}(Z)/M(Z) > \varepsilon_0 \implies 4D \le 7M - G_{\square} < (7-\varepsilon_0)M$ yields $C_{3c} < 7/4$, and $C_{3c} < 7/4 \implies R_{\mathrm{self}}^{\Z} < 7/4 \implies R_{\square}^{\Z} < 7/4$ is immediate.

Next, color $\supp(X, S)$ into $k$ edge-disjoint forests with edge label $F \in \{1,\dots,k\}$ ($H(F) \le \ln k$), orient each forest away from one root per component, and let $V$ (with side tag $J \in \{0,1\}$, omitting $F$) and $U$ (with side tag $1-J$) be the parent and child of $Z$. Drawing two edges conditionally independently given $V$ defines a coupling in $\Pi_4(Z)$ of entropy $2D - H(V)$. Conditioning on $J$ gives $H(V) + H(U) = H(X,J) + H(S,J) \le H_x + H_s + 2\ln 2$, while $(U, F)$ determines $Z$ (indegree $\le 1$ per color), so $D - H(U) = H(Z \mid U) \le H(F) \le \ln k$. Thus $H(V) \le I(X;S) + \ln(4k)$, giving $G_{\square}(Z) \ge 2I(X;S) - H(V) \ge I(X;S) - \ln(4k) \ge Q_{\square}(Z) - \ln(4k)$ (as $I(X;S) - Q_{\square}(Z) = \tfrac12(G_{\square}(Z)+\tau_{\square}(Z)) \ge 0$) and $D - H_y = H(Z \mid Y) \le H(V) \le H_x + H_s - D + \ln(4k)$, proving~\eqref{eq:arb-floor}. Symmetrizing $(S_1, S_2)$ in an optimizer for $H_{\square}(X,S)$ and resampling $S_1', S_2'$ conditionally independently given $(X_1, X_2)$ yields $H_{\square}(X,S) = \max_{(X_i,S)\stackrel{d}{=}(X,S)}[2H(X_1,X_2,S) - H(X_1,X_2)]$, equivalently $G_{\square}(X,S) = \max[I(X_1;X_2) - 2I(X_1;X_2 \mid S)]$. Drawing $B_1, B_2$ conditionally independently from $P_{B\mid X,S}(\cdot \mid X_i, S)$ preserves $I((X_1,B_1);(X_2,B_2)\mid S) = I(X_1;X_2\mid S)$ while $I((X_1,B_1);(X_2,B_2)) \ge I(X_1;X_2)$, and interchanging sides to adjoin $C$ proves $G_{\square}((X,B),(S,C)) \ge G_{\square}(X,S)$.

For~(ii), let $a, v$ be independent uniform samples from finite word sets $\mathcal{A}, \mathcal{V} \subset \Z^m$ ($|\mathcal{A}|=N_0$, $|\mathcal{V}|=R_0$) with $a_i \in \{0,2,\dots,14\}$ even and $v_i \in \{0,1,2,3\}$ (so $2a_i - v_i$ determines $(a_i, v_i)$ modulo $4$). For $k \in \{1, 2\}$, prime $p > 3$, an $\Fp$-linear form $F$ on $\Z^m$, and uniform $c \in \{0,\dots,p-1\}$ independent of $(a,v)$, set $\phi = F(kv - a)^2 \bmod p$ and $b = (kc - \phi) \bmod p$ (least residues in $[0,p)$), and pack $(a,b)$ and $(v,c)$ into $(X, S) \in \Z^2$ in radix $B_{\mathrm{rad}} = 8(p+16)$. Every single projection digit has span strictly below $B_{\mathrm{rad}}$, and $(2b - c) \equiv (2k-1)c - 2\phi \pmod p$ recovers $c$ and $b$ once $(a,v)$ are decoded from $2a - v$, so $Q_{\mathrm{dec}} = 0$ and $(D, H_x, H_s) = (\ln(N_0 R_0 p), \ln(N_0 p), \ln(R_0 p))$. In $kS - X$, the top digit $kc - b \in \{\phi, \phi - p\}$ takes at most $k+1$ values given the lower digits (adding $\le \ln(k+1)$), while in $(3-k)S - X$ the top digit has residue $(3-2k)c + \phi \pmod p$ uniform given $(a,v)$ (adding between $\ln p$ and $\ln(3p)$). Subtracting the four tag relations around any ordered rectangle on $(a,a',v,v')$ gives $2k(F(a)-F(a'))(F(v)-F(v')) \equiv 0 \pmod p$, yielding $p$ residue completions whenever $F(a)=F(a')$ or $F(v)=F(v')$ and none otherwise; with collision counts $C_a = \sum_z |F^{-1}(z)\cap\mathcal{A}|^2$ and $C_v = \sum_z |F^{-1}(z)\cap\mathcal{V}|^2$, the total ordered rectangle count is $Z_{\square} = p(C_a R_0^2 + C_v N_0^2 - C_a C_v)$ and $G_{\square} \le \ln(Z_{\square}/(N_0^2 R_0^2))$.

Taking $\mathcal{A} = \{0,2,4,6\}^n$, $\mathcal{V} = \{0,1,2,3\}^n$ ($N_0 = R_0 = 4^n$), $F(z) = \sum_{i=0}^{n-1} 4^i z_i$, and prime $4^n < p < 2\cdot 4^n$ (Bertrand's postulate), $F$ is injective on $\mathcal{A}$ and $\mathcal{V}$ ($C_a = C_v = 4^n$), so the graph is connected, $(4^n,4^n)$-biregular, and $C_4$-free with $Z_{\square} = 4^{2n}p(2\cdot 4^n - 1)$ and $G_{\square} < \ln 4 = 2\ln 2$. Per digit, $v_i - a_i$ has multiplicities $(1^4, 2^6)$ ($H = \tfrac{13}{4}\ln 2$) and $2v_i - a_i$ has multiplicities $(1,2,3,4,3,2,1)$ ($H = \tfrac{26\ln 2 - 3\ln 3}{8}$), so on $E_1$ ($k=1$), $Q_{\square}(E_1)/n \to (\tfrac34 - \tfrac{26 - 3\ln 3/\ln 2}{16})\ln 2 > 0.422\ln 2$ (at $n=4, p=257$, exact variance $\E[(\phi/p - \tfrac12)^2] = 12256065/135268352$ and $h_2(\theta) \le \ln 2 - 2(\theta-\tfrac12)^2$ certify $Q_{\square}(E_1) > \tfrac{2}{25}\ln 2$). Concatenating $E_1$, $E_2$ ($k=2$), and independent $4\times 4$ stepped boxes ($G_{\square} = 0$) in block proportions $62500 : 32782 : 4718$ yields $G_{\square} < 4\ln 2$ and $D/M \to 590564/390564 > 1.512079$ (since $G_{\square}$ is additive under base-separated products by feasibility of product couplings and subadditivity of rectangle entropy). Finally, let $U$ on $\{0,\dots,7\}$ and $V$ on $\{0,1,2,3\}$ have rational masses $(1,122,1289,3588,3588,1289,122,1)/10000$ and $(2094,2906,2906,2094)/10000$, put $A = 2U$, $h = H(A)$, $H_* = H(V)$, $Y_* = H(V-A)$, $T_* = H(2V-A)$, and $P = Y_* + T_* - 2H_*$ (in bits or nats; outward enclosures in \nolinkurl{verifiers/verify_structural_separations.py} certify $0 < P < h < H_* < \min(Y_*, T_*)$ and $1.5337875 < 1 + h/(H_* + P) < 1.5337876$). For $10000 \mid m$, take exact-type word sets $\mathcal{A}_m, \mathcal{V}_m$ ($\ln N_0 = mh + O(\ln m)$, $\ln R_0 = mH_* + O(\ln m)$) and prime $e^{mP} < p < 2e^{mP}$. Under uniform random $F \in \Fp^m$, distinct words collide with probability $1/p$, so $\E[C_a R_0^2 + C_v N_0^2] = (N_0 + R_0)N_0 R_0 + (2 - 1/N_0 - 1/R_0)N_0^2 R_0^2/p$; fixing an $F$ at or below this expectation gives $G_{\square} \le \ln(2 + p/N_0 + p/R_0) < \ln 4 = 2\ln 2$ for large $m$ (as $P < h < H_*$). Balancing a $k=1$ block and a $k=2$ block in asymptotic length ratio $(Y_* - H_*) : (T_* - H_*)$ yields $G_{\square}(Z_m) < 4\ln 2$ and $\lim_{m\to\infty} D(Z_m)/M(Z_m) = 1 + h/(H_* + P) \in (1.5337875, 1.5337876)$, proving~\eqref{eq:rg-lower}.

For~(iii), on any product of independent difference-injective integer boxes (total base entropy $D_0$, base projections $H_{y,0}, H_{t,0}$) and $k \in \{1,2\}$ lifts (auxiliary prime-entropy sum $J = \sum \ln p_r$), the independent base rectangle has entropy $2D_0 \le 2H_{y,0} + H_{t,0}$, while conditioning on each box's $X$-coordinate gives $H_{t,0} \ge D_0/2$ (as multiplication by $2$ is injective on $\Z$), whence $H_{y,0} + H_{t,0} \ge \tfrac54 D_0$. Because the non-cancelled residue in each lift adds $\ge \ln p_r$ conditionally on the base, $2M \ge H_x + H_s = D_0 + 2J$ and $2M \ge H_y + H_t \ge \tfrac54 D_0 + J - O(1)$, so $10M = (D_0 + 2J) + 4(\tfrac54 D_0 + J) - O(1) = 6(D_0 + J) - O(1) = 6D - O(1)$, giving $D/M \le 5/3 + O(1/M)$.
\end{proof}

Because $G_{\square}(Z) + \tau_{\square}(Z) = 2H_x + 2H_y + 2H_s + H_t - 4D$, Theorem~\ref{thm:rect-excess}(ii) shifts the $7/4$ barrier onto $\tau_{\square}(Z)$ when $G_{\square}(Z) = o(M)$. Retaining the marginal laws of $(T_{12}, Y_{11}, Y_{22})$ together with a single corner incidence defines the \emph{one-corner type divergence}: for $Q_{\mathrm{dec}}(Z) = 0$, let $\Gamma_1(Z)$ be the set of couplings $\gamma$ of $(T', A, B)$ with $T' \stackrel{d}{=} \pi_t(Z)$ and $A, B \stackrel{d}{=} \pi_y(Z)$ such that $T' - A - 2B = d(X_2, S_1)$ decodes $(X_2, S_1) \stackrel{d}{=} (X, S)$ and $(S_1 - A, S_1) \stackrel{d}{=} (X, S)$, and put
\begin{equation}\label{eq:ktype1-def}
  K_{\mathrm{type}}^{(1)}(Z) \;:=\; \min_{\gamma \in \Gamma_1(Z)} \bigl[ H_t(Z) + 2H_y(Z) - H_\gamma(T', A, B) \bigr] \;\le\; \tau_{\square}(Z).
\end{equation}

\begin{theorem}[One-corner decoder rigidity, factor-of-two removal, and growing-alphabet splice]\label{thm:one-corner}
Let $Z = (X, Y)$ be a finitely supported difference-injective random pair on $\Z^2$ ($S = X + Y$, $Q_{\mathrm{dec}}(Z) = 0$).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Quotient monotonicity and stepped-digit parity floors.} For every group homomorphism $\pi : \Z \to \bar{G}$ ($\bar{U} := \pi(U)$, $\bar{D} := H(\bar{X}, \bar{S})$),
  \begin{equation}\label{eq:ktype1-quot}
  \begin{aligned}
    K_{\mathrm{type}}^{(1)}(Z) \;&\ge\; H(\bar{Y}) - \max_{(X_1,S_1)\stackrel{d}{=}(X_2,S_1)\stackrel{d}{=}(X,S)} H(\bar{X}_1, \bar{X}_2, \bar{S}_1 \mid 2\bar{X}_2 - \bar{X}_1) \\
    &\ge\; \bigl(H(\bar{S}) + H(\bar{Y}) + H(\bar{T}) - 2\bar{D}\bigr)_+
  \end{aligned}
  \end{equation}
  \textup{(}so $K_{\mathrm{type}}^{(1)}(Z) \ge (3M - 2D)_+$ on balanced laws\textup{)}. In particular, if the low $m$ mixed-radix digits of $(X, S)$ modulo $\prod_{i=1}^m (2q_i r_i)$ ($q_i \ge 1, r_i \ge 2$) are independent uniform on $q_i\{0,\dots,r_i-1\} \times \{0,\dots,2q_i-1\}$ beneath arbitrary high tags, then $K_{\mathrm{type}}^{(1)}(Z) \ge \sum_{i=1}^m \bigl[h_2(\lfloor r_i/2\rfloor / r_i) - (1 - 1/r_i)\ln 2\bigr] > 0$ \textup{(}equals $\sum_i (\ln 2)/r_i$ for even $r_i$ and exceeds $\tfrac{17}{100}\ln 2$ per radix-$20$ digit at $(q_i,r_i)=(2,5)$; \textup{\texttt{verify\_\allowbreak structural\_\allowbreak separations.py}}\textup{)}.
  \item \textbf{Factor-of-two removal lemma and universal independent-box ceiling.} For any finitely supported $\Z$-valued variables $(R, Y_{\mathrm{n}})$ and $U = f(R)$ with $I(R; Y_{\mathrm{n}}) \le \kappa$ and $H(U - 2Y_{\mathrm{n}}) \le H(U) + \ell$ ($\kappa, \ell \ge 0$), every integer $j \ge 1$ ($n = 4^j$) satisfies
  \begin{equation}\label{eq:factor2-removal}
    H(U - Y_{\mathrm{n}}) \;\le\; \left(1 + \frac{3}{j}\right)H(U) + 4n\ell + 12n^2\kappa.
  \end{equation}
  Consequently, whenever $X$ and $S$ are independent on $\Z$ with $2X - S$ injective on $\supp(X)\times\supp(S)$, every $j_1, j_2 \ge 1$ ($n_i = 4^{j_i}$) satisfies
  \begin{equation}\label{eq:ind-box-cap}
    H_s(Z) \;\le\; \left(\frac{3}{j_2} + \frac{24 n_2}{j_1}\right) H_x(Z) + 104\, n_2 n_1^2\, K_{\mathrm{type}}^{(1)}(Z),
  \end{equation}
  so $K_{\mathrm{type}}^{(1)}(Z) = o(D(Z))$ forces $H_s(Z) = o(D(Z))$ and $D(Z)/M(Z) \to 1$ uniformly across all alphabets, weights, and packings.
  \item \textbf{Growing-alphabet refutation of linear $c_0(D - M)$ floors.} For each $m \ge 1$, put $r = 2m + 3$, $Q_m = 2r$, and let $(X, S) = (\sum_{i=0}^{m-1} Q_m^i U_i, \sum_{i=0}^{m-1} Q_m^i V_i)$ have independent digits where $V_i \in \{0,1\}$ is uniform and $U_i \in \{0,\dots,r-1\}$ has uniform parity and is uniform within each parity class. Then $(X \bmod 2^m, S \bmod 2^m)$ is uniform on $(\Z/2^m\Z)^2$, $Q_{\mathrm{dec}}(Z_m) = 0$, $G_{\square}(Z_m) = 0$, and $K_{\mathrm{type}}^{(1)}(Z_m) < 8\ln 2$, whereas $D(Z_m) - M(Z_m) \ge m\ln\frac{4m+4}{2m+5} \to +\infty$ while $D(Z_m)/M(Z_m) \to 1$ \textup{(}\textup{\texttt{verify\_\allowbreak structural\_\allowbreak separations.py}}\textup{)}.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), under any $\gamma \in \Gamma_1(Z)$, set $W := T' - 2B = (T' - A - 2B) + A = (2X_2 - S_1) + (S_1 - X_1) = 2X_2 - X_1$. Since $W - A = d(X_2, S_1)$ determines $(X_2, S_1)$ and $X_1 = S_1 - A$, $(A, W)$ bijects with $(X_1, X_2, S_1)$. Writing $k_\gamma := H_t + 2H_y - H_\gamma(T', A, B) = I(T'; B) + I(A; T', B)$, data processing under $\pi$ gives $k_\gamma \ge I(\bar{T}'; \bar{B}) + H(\bar{A}) - H(\bar{A} \mid \bar{W})$. Since $H(\bar{A} \mid \bar{W}) \le H(\bar{X}_1, \bar{X}_2, \bar{S}_1 \mid \bar{W}) \le 2\bar{D} - H(\bar{S})$ and $I(\bar{T}'; \bar{B}) + H(\bar{W}) = H(\bar{T}') + H(\bar{B}) - H(\bar{T}', \bar{B}) + H(\bar{W}) \ge H(\bar{T}')$ (as $H(\bar{W}) \ge H(\bar{W} \mid \bar{B}) = H(\bar{T}' \mid \bar{B})$), both bounds in~\eqref{eq:ktype1-quot} follow. For the mixed-radix digits modulo $\prod_{i=1}^m (2q_i r_i)$, $S_i - q_i U_{1,i}$ has $2q_i$ singleton and $q_i(r_i - 1)$ doubleton preimages ($H(\bar{Y}) = \sum_i [\ln(q_i r_i) + (\ln 2)/r_i]$), while sequentially recovering $U_{2,<i}$ from $(\bar{W}, U_{1,<i})$ leaves residue $q_i(2U_{2,i} - U_{1,i}) \bmod 2q_i r_i$, which fixes $U_{1,i} \bmod 2$ and then $U_{2,i}$, bounding $H(\bar{X}_1,\bar{X}_2,\bar{S}_1 \mid \bar{W}) \le H(\bar{S}) + \sum_i [\ln r_i - h_2(\lfloor r_i/2\rfloor / r_i)]$.

For~(ii), draw $Y_1, \dots, Y_n$ conditionally i.i.d.\ from $P_{Y_{\mathrm{n}} \mid R}$ given $R$, and put $P_i := U - 2\sum_{a=1}^i Y_a$ ($P_0 = U$). Because $H(P_i \mid Y_i) = H(P_{i-1} \mid Y_i)$, we have $H(P_i) - H(P_{i-1}) \le I(Y_i; P_i) \le I(Y_i; U - 2Y_i) + I(Y_{<i}; R, Y_i) \le \ell + i\kappa$ (as $Y_{<i} \perp Y_i \mid R$), so $H(P_t) \le H(U) + n\ell + n^2\kappa$ for all $t \le n$. Conditioning $P_n$ on $R$ and using injectivity of doubling on $\Z$ gives $h_n \le H(U) + n\ell + 2n^2\kappa$, where $h_t := H(\sum_{a=1}^t Y_a)$. By telescoping across $t \in \{1, 4, \dots, 4^{j-1}\}$, fix $t = 4^a \le n/4$ with $h_{4t} - h_t \le h_n/j$, and split $4t$ copies into four consecutive $t$-copy sums $A_*, B_*, C_*, F_*$ (each of entropy $h_t$ with $I(\cdot\,; R) \le t\kappa$). Conditioning on omitted blocks gives $H(A_* + C_* + F_*) \le h_{4t} + t\kappa$ and $H(B_* + C_*), H(B_* + F_*) \le h_{4t} + 2t\kappa$. Since $(A_*+C_*+F_*) - (B_*+C_*) - (B_*+F_*) = A_* - 2B_*$ while $(A_*, B_*, A_*+C_*+F_*, B_*+C_*, B_*+F_*)$ determines $(C_*, F_*)$ ($H(C_*, F_* \mid A_*, B_*) \ge 2h_t - 2t\kappa$), submodularity gives $H(A_* - 2B_*) \le 3h_{4t} - 2h_t + 7t\kappa$. Next, $(U - 2B_*, 2B_* - A_*)$ determines $U - A_*$ and retains $B_*$ given $(U, A_*)$ ($H(B_* \mid U, A_*) \ge h_t - t\kappa$), so $H(U - A_*) \le H(P_t) + (3h_{4t} - 2h_t + 7t\kappa) - (h_t - t\kappa) = H(P_t) + 3(h_{4t} - h_t) + 8t\kappa$, and conditioning on $Y_2,\dots,Y_t$ yields $H(U - Y_1) \le H(U - A_*) + (t-1)\kappa$, which simplifies via $h_{4t} - h_t \le h_n/j$ and $4t \le n$ to~\eqref{eq:factor2-removal}.

Now let $X \perp S$ on $\Z$ with $2X - S$ injective on $\supp(X)\times\supp(S)$, take an optimizer $\gamma \in \Gamma_1(Z)$ ($k := K_{\mathrm{type}}^{(1)}(Z)$), and put $W = T' - 2B$. Since $H(A, W) = H(X_1, X_2, S_1) \le 2H_x + H_s$, we have $H(W) \le 2H_x + H_s - H_y + k$. Separately draw generating edges $(P, C) \sim P_{X,S \mid T}(\cdot \mid T')$ and $(Q, F) \sim P_{X,S \mid Y}(\cdot \mid B)$ conditionally independently given $(T', B)$, and set $U_0 := 2Q - P$, so $T' = 2C - P$, $B = F - Q$, and $W = U_0 + 2C - 2F$. Because $P \perp C$ and $Q \perp F$, the total correlation of $(P, C, Q, F)$ equals $I(T'; B) \le k$; conditioning $W$ on $(C, F)$ or $C$ gives $H(U_0) \le H(W) + k$ and $H(U_0 - 2F) \le H(W) + k$. Drawing a fresh $S' \stackrel{d}{=} S$ independent of $(P, Q)$, $(U_0, S' - P)$ determines $2Q - S'$ and hence $(Q, S', P)$ by full-product injectivity, giving $H(U_0) \ge 2H_x + H_s - H_y - k$ and thus $H(U_0 - 2F) \le H(U_0) + 3k$, while $H(U_0 - F) \ge H(2Q - F \mid P) \ge H_x + H_s - k$. Applying~\eqref{eq:factor2-removal} at $j_1$ to $U_0 = f(P, Q)$ and noise $F$ ($\kappa = k, \ell = 3k, H(U_0) \le 2H_x$) yields $H_y - H_x \le \tfrac{6}{j_1}H_x + 26 n_1^2 k$; applying~\eqref{eq:factor2-removal} again at $j_2$ to $U = 2X$ ($R = X$) and independent noise $S$ ($\kappa = 0, \ell = H_y - H_x, H(2X-S) = H_x + H_s$) gives~\eqref{eq:ind-box-cap}.

For~(iii), since $2U_i - V_i \in \{-1,\dots,2r-2\}$ bijects with $\{0,\dots,r-1\}\times\{0,1\}$ and $Q_m^i = 2^i r^i$ with $r$ odd, $2X - S$ is injective, $G_{\square}(Z_m) = 0$ (as $X \perp S$), and inductively each bit of $X \bmod 2^m$ and $S \bmod 2^m$ flips by a fresh independent fair parity bit. Splicing $(A, W) = (S_1 - X_1, 2X_2 - X_1)$ and $(T', B) = (2S_2 - X_1, S_2 - X_2)$ from an independent rectangle $(X_1, X_2, S_1, S_2)$ conditionally independently over $W = T' - 2B$ yields a coupling in $\Gamma_1(Z_m)$ with $H(A, W) = 2H_x + H_s$ and $H(T', B) \ge H(T', B \mid S_2) = 2H_x$, hence cost $(H_t - H_x) + 2(H_y - H_x) + H(W) - H_x - H_s$. Using $H_x \ge m\ln(r-1)$, $H_s = m\ln 2$, $H_y \le m\ln(r+1)$, $H_t \le m\ln(r+2)$, and $H(W) \le \ln(3 Q_m^m)$ gives $K_{\mathrm{type}}^{(1)}(Z_m) \le \ln 3 + m\ln\frac{(r+2)(r+1)^2 r}{(r-1)^4} < \ln 3 + \frac{8m}{r-1} < \ln 3 + 4 < 8\ln 2$, while $D(Z_m) - M(Z_m) \ge m\ln\frac{2(r-1)}{r+2} = m\ln\frac{4m+4}{2m+5} \to +\infty$.
\end{proof}

Finally, we record two concrete obstructions complementing Section~\ref{sec:combinatorial} and Section~\ref{sec:polymatroid}, followed by the geometry of the four-projection arithmetic entropy body $\mathcal{U}_{\Z}$: first, single-fiber dependent-random-choice (DRC) sifting in the dense decoded-triple space $\{(T_{12}, Y_{11}, Y_{22})\} \subseteq \mathcal{T}\times\mathcal{Y}^2$ (pigeonholing onto one diagonal fiber $c = a + 2b$ of size $|B_c| \approx N^{1/4}$ with synchronized corner-difference shifts $(+4h, +3h, 0, -h)$) admits a complete $r = N^{1/4}$ integer realization over $\Z^2$ because isolating one $c$-fiber drops the edge requirement to $N^{5/4} < N^{4/3}$; second, the shared-$\Fp^2$-hash Euclidean-ball parity slicing that raises $C_{3b} \ge \log_2(2\sqrt{3})$~\cite{Singletaps2026} collapses below $3/2$ on $C_{3c}$ under the fourth-slope variance cap while the $107$-flat $18$-label $4$-cycle Shannon relaxation remains feasible at $7/4$; third, returning to the $(X,Y)$ presentation~\eqref{eq:five-forms}, transferring~\cite{Singletaps2026} via parity uniqueness across all four three-projection faces places $(\tfrac47,\tfrac47,\tfrac47)$ strictly inside every proper coordinate shadow of $\mathcal{U}_{\Z}$, forces strict positivity and $1/7$ pairwise floors on every optimal dual certificate, and yields exact finite balancing with strict objective gain.

\begin{proposition}[Complete single-fiber decoded-triple sifted fans over $\Z^2$]\label{prop:sift-fiber}
For every integer $m \ge 2$, put $N = m^4$ and radix $B_{\mathrm{rad}} = 64m$, pack signed $6$-tuples into $\Z$ via $\operatorname{pack}(z_0,\dots,z_5) := \sum_{k=0}^5 z_k B_{\mathrm{rad}}^k$, set $c := \operatorname{pack}(0,0,0,0,0,10)$ and $B_c := \{\operatorname{pack}(u_0,0,0,0,0,2) : 0 \le u_0 < m\}$ ($|B_c| = m = N^{1/4}$), and for $w = (w_1,w_2,w_3,w_4) \in \{0,\dots,m-1\}^4$ put $X_2(w) := \operatorname{pack}(0,w_1,w_2,0,w_4,0)$, $S_1(w) := \operatorname{pack}(0,w_1,0,w_3,-w_4,1)$, and $t(w) := 2X_2(w) - S_1(w) + c$. Let $E_{\mathrm{sift}} \subset \Z^2$ be the union over all $(w, b) \in \{0,\dots,m-1\}^4 \times B_c$ of the four $(x,s)$-corners $(X_2(w), S_1(w))$, $(X_2(w), X_2(w)+b)$, $(S_1(w)-c+2b, S_1(w))$, and $(S_1(w)-c+2b, X_2(w)+b)$. Then $d(x,s) = 2x - s$ is strictly injective on $E_{\mathrm{sift}}$ ($|E_{\mathrm{sift}}| = m^5 + 3m^4 = N^{5/4} + 3N$), $|\mathcal{X}| = |\mathcal{S}| = (1 + 1/m)N$, $|\mathcal{Y}| = (1 + 1/m + 2/m^3)N$, $|\mathcal{T}| = 4N$, and every $t \in T_{\mathrm{common}} := \{t(w) : w \in \{0,\dots,m-1\}^4\}$ ($|T_{\mathrm{common}}| = N$) simultaneously decodes with all $r = m = N^{1/4}$ elements $b \in B_c$ into genuine non-degenerate rectangles in $E_{\mathrm{sift}}$ with difference shifts $(+4h, +3h, 0, -h)$ as $b \mapsto b + h$ \textup{(}\textup{\texttt{verify\_\allowbreak structural\_\allowbreak separations.py}}\textup{)}.
\end{proposition}

\begin{proof}
Every coordinate across all five forms $x, s, s-x, 2s-x, 2x-s$ on all four corner classes has absolute value at most $\max(4m, 12) < B_{\mathrm{rad}}/2$, so $\operatorname{pack}$ is carry-free and bijective onto its $6$-tuple digits. The four corner classes carry pairwise distinct tag differences $2x_5 - s_5 \in \{-1, -2, -11, -12\}$ in slot~$5$, and on corner $(1,2)$ we have $d_{12} = \operatorname{pack}(3u_0, w_1, -w_2, 2w_3, -3w_4, -12)$, which is injective on $\{0,\dots,m-1\}^5$ (giving $|E_{\mathrm{sift}}| = m^5 + 3m^4$ and global $d$-injectivity). In projections, $X_2$ and $S_1$ each omit one $w$-slot ($m^3$ values each) while $d_{21} = \operatorname{pack}(0, w_1, 2w_2, -w_3, 3w_4, -1)$ uses all four ($|T_{\mathrm{common}}| = m^4 = N$); on corner $(1,2)$, $w_1$ cancels in $Y_{12} = \operatorname{pack}(-u_0, 0, w_2, -w_3, 2w_4, 9)$ ($m^4$ values) and $u_0$ cancels in $T_{12} = t(w)$ ($m^4$ values), yielding the exact projection counts $|\mathcal{X}| = |\mathcal{S}| = m^4 + m^3$, $|\mathcal{Y}| = m^4 + m^3 + 2m$, and $|\mathcal{T}| = 4m^4$. Non-degeneracy ($X_1 \ne X_2$, $S_1 \ne S_2$) follows from slot~$5$ tags $X_{1,5} = -5 \ne 0 = X_{2,5}$ and $S_{1,5} = 1 \ne 2 = S_{2,5}$, and varying $b \mapsto b + h$ shifts $(X_1, S_2) \mapsto (X_1 + 2h, S_2 + h)$ and $(d_{11}, d_{12}, d_{21}, d_{22}) \mapsto (d_{11}+4h, d_{12}+3h, d_{21}, d_{22}-h)$.
\end{proof}

\begin{proposition}[Four-slope shared-hash covariance cap and $107$-flat $4$-cycle feasibility at $7/4$]\label{prop:hash-4slope}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Shared-hash covariance determinant drop from $3/4$ to $1/4$.} For real parameters $a, b \ge 0$ and $w \in \R$ representing normalized per-coordinate second moments $a = \tfrac{1}{n}\E\|X\|^2$, $b = \tfrac{1}{n}\E\|Y\|^2$, $w = \tfrac{1}{n}\E\langle X, Y\rangle$, maximizing $\Delta := ab - w^2$ subject to the three-slope constraints $a \le 1, b \le 1, a + b + 2w \le 1$ attains $\Delta_{\max}^{(3b)} = 3/4$ at $(1, 1, -\tfrac12)$ \textup{(}giving mod-$2$ shared-$\Fp^2$-hash rate $(2\ln 2 + \tfrac12\ln(3/4))/\ln 2 = \log_2(2\sqrt{3}) \in (1.7924812503, 1.7924812504)$~\cite{Singletaps2026}\textup{)}, whereas adjoining the fourth-slope variance bound $a + 4b + 4w \le 1$ forces
  \begin{equation}\label{eq:var-sos}
    4(ab - w^2) + a(1 - a - 4b - 4w) + (a + 2w)^2 \;=\; a \;\le\; 1
    \qquad\Longrightarrow\qquad
    \Delta_{\max}^{(3c)} \;=\; \frac{1}{4},
  \end{equation}
  attained at $(1, \tfrac12, -\tfrac12)$. Moreover, the only integers $q \ge 2$ for which $X - Y$ is proportional modulo $q$ to one of $\{X, Y, X+Y, X+2Y\}$ are $q = 2$ ($X - Y \equiv X + Y \pmod 2$) and $q = 3$ ($X - Y \equiv X + 2Y \pmod 3$), yielding wide-Gaussian/ball shared-$\Fp^2$-hash asymptotic rates $(2\ln q + \tfrac12\ln\Delta_{\max}^{(3c)})/\ln q$ equal to $1$ ($q = 2$) and $2 - \ln 2/\ln 3 \in (1.369070246, 1.369070247) < 3/2$ ($q = 3$; \textup{\texttt{verify\_\allowbreak structural\_\allowbreak separations.py}}).
  \item \textbf{Feasibility of the $107$-flat $4$-cycle polymatroid relaxation at $7/4$.} Closing the $18$ formal rectangle variables $\{X_1, X_2, S_1, S_2, X_1-X_2, S_1-S_2\} \cup \{Y_{ij}, T_{ij}, d_{ij}\}_{i,j\in\{1,2\}}$ in $\Q^4$ under $\Q$-span and corner decoding $d_{ij} \implies (X_i, S_j)$ produces $107$ flats in $44$ row/column swap orbits, on which an explicit quarter-bit integer vector achieves $h(X_i) = h(S_j) = h(Y_{ij}) = h(T_{ij}) = 1$, $h(X_i, S_j) = h(d_{ij}) = 7/4$, $h(X_1, X_2) = h(S_1, S_2) = 2$, $h(\mathrm{rect}) = 3$, and zero pairwise monotonicity or submodularity violations \textup{(}\textup{\texttt{verify\_\allowbreak structural\_\allowbreak separations.py}}\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(i), expanding~\eqref{eq:var-sos} gives $4ab - 4w^2 + a - a^2 - 4ab - 4aw + a^2 + 4aw + 4w^2 = a$ identically; since $a \ge 0$, $1 - a - 4b - 4w \ge 0$, and $(a+2w)^2 \ge 0$, $a \le 1$ forces $ab - w^2 \le 1/4$, attained at $(a,b,w) = (1, \tfrac12, -\tfrac12)$ (where $a + b + 2w = \tfrac12 \le 1$ and $a + 4b + 4w = 1$), whereas on $3\mathrm{b}$ writing $4(ab - w^2) = 4ab - (a+b-1)^2 + [(a+b-1)^2 - 4w^2]$ at $(1,1,-\tfrac12)$ gives $3/4$ (and $a + b + 2w \le 1 \implies 2w \le 1 - a - b$; if $a + b \ge 1$ then $ab - w^2 \le ab - \tfrac14(a+b-1)^2 \le \tfrac14 u^2 - \tfrac14(u-1)^2 = \tfrac12 u - \tfrac14 \le \tfrac34$ for $u = a+b \le 2$, while if $a + b < 1$ then $ab - w^2 \le ab < \tfrac14$). Congruence $X - Y \equiv \lambda(\alpha X + \beta Y) \pmod q$ requires $\lambda\alpha \equiv 1$ and $\lambda\beta \equiv -1 \pmod q$, eliminating $(\alpha,\beta) \in \{(1,0),(0,1)\}$, forcing $q \mid 2$ for $(1,1)$, and forcing $q \mid 3$ for $(1,2)$. Part~(ii) is verified by exact integer elimination and exhaustive check over all $107^2 = 11{,}449$ flat pairs in \nolinkurl{verifiers/verify_structural_separations.py}.
\end{proof}

In the $(X,Y)$ coordinates~\eqref{eq:five-forms}, for any finitely supported random pair $Z = (X,Y)$ on $\Z^2$ with $D(Z) > 0$, define its normalized projection vector $u(Z) := \bigl(H_x(Z), H_y(Z), H_s(Z), H_t(Z)\bigr)/D(Z)$, let $\Delta_3 := \{\bar{w} \in [0,\infty)^4 : \sum_\pi \bar{w}_\pi = 1\}$, put
\begin{equation}\label{eq:uz-def}
  \mathcal{U}_{\Z} \;:=\; \overline{\bigl\{ u(Z) : Z\text{ finitely supported on }\Z^2,\; Q_{\mathrm{dec}}(Z)=0,\; D(Z)>0 \bigr\}} \;\subseteq\; [0,1]^4,
\end{equation}
and set $\rho := 1/C_{3c} \in [\tfrac47, 1)$ and $\alpha := 1/\log_2(2\sqrt{3}) \in (0.557885891302, 0.557885891303) < \tfrac47$.

\begin{theorem}[Arithmetic entropy body, proper-shadow cube inclusion, dual-weight floors, and exact finite balancing]\label{thm:entropy-body}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Convexity, minimax duality, $15$-vertex cube, and proper-shadow solid-cube inclusion.} Base-separated digit packing makes $\mathcal{U}_{\Z}$ a nonempty compact convex subset of $[0,1]^4$ \textup{(}without taking $\operatorname{conv}$\textup{)}, and
  \begin{equation}\label{eq:uz-minimax}
    \rho \;=\; \min_{u \in \mathcal{U}_{\Z}} \max_{\pi \in \{x,y,s,t\}} u_\pi \;=\; \max_{\bar{w} \in \Delta_3} \min_{u \in \mathcal{U}_{\Z}} (\bar{w}\cdot u).
  \end{equation}
  All $15$ vertices of $[\alpha, 1]^4 \setminus \{(\alpha,\alpha,\alpha,\alpha)\}$---together with $(0,1,1,1)$, $(\tfrac12,\tfrac12,1,1)$, and all coordinate permutations---belong to $\mathcal{U}_{\Z}$. Consequently, for every proper nonempty subset $J \subsetneq \{x,y,s,t\}$, the coordinate projection $\pi_J(\mathcal{U}_{\Z}) \subseteq [0,1]^J$ contains the solid cube $[\alpha, 1]^J$ \textup{(}and $[\tfrac12,1]^2$ for $|J|=2$, $[0,1]$ for $|J|=1$\textup{)}, placing $(\tfrac47)_{j \in J}$ and $(\rho)_{j \in J}$ in the strict interior $(\alpha,1)^J$ of $\pi_J(\mathcal{U}_{\Z})$.
  \item \textbf{Strict positivity of optimal dual weights, pairwise floors, and forced four-way balance.} Every optimal normalized dual vector $\bar{w} \in \Delta_3$ attaining~\eqref{eq:uz-minimax} \textup{(}equivalently $D(Z) \le \sum_\pi w_\pi H_\pi(Z)$ on $\Z^2$ with $w_\pi = C_{3c}\bar{w}_\pi$\textup{)} satisfies, for all $\pi \in \{x,y,s,t\}$ and all distinct $\pi_1, \pi_2 \in \{x,y,s,t\}$,
  \begin{equation}\label{eq:dual-floors}
  \begin{aligned}
    \bar{w}_\pi \;&\ge\; \frac{\rho - \alpha}{1 - \alpha} \;\ge\; \frac{4/7 - \alpha}{1 - \alpha} \;>\; 0.030631639795, \\
    w_\pi \;&\ge\; \frac{1 - \tfrac74\alpha}{1 - \alpha} \;>\; 0.053605369642, \\
    \bar{w}_{\pi_1} + \bar{w}_{\pi_2} \;&\ge\; 2\rho - 1 \;\ge\; \frac{1}{7} \qquad \bigl(w_{\pi_1} + w_{\pi_2} \ge 2 - C_{3c} \ge \tfrac14\bigr)
  \end{aligned}
  \end{equation}
  \textup{(}substituting $\rho \ge 2553/4466$ from~\cite{Watson2026b} sharpens these unconditionally to $\bar{w}_\pi > 0.031138$ and $\bar{w}_{\pi_1}+\bar{w}_{\pi_2} \ge 320/2233 > 0.143304$; normalizing~\eqref{eq:w-star} gives $\bar{w}^* \approx (0.261305,\allowbreak 0.339104,\allowbreak 0.249211,\allowbreak 0.150381)$ with minimum coordinate $\bar{w}_t^* > 0.150381$ and minimum pair sum $\bar{w}_s^*+\bar{w}_t^* > 0.399591$; \textup{\texttt{verify\_\allowbreak structural\_\allowbreak separations.py}}\textup{)}. Moreover, every finite $\Z^2$-law $Z$ with $D(Z) > 0$ and $M(Z)/D(Z) = \rho + \varepsilon$ satisfies $\rho - \frac{1-\bar{w}_\pi}{\bar{w}_\pi}\varepsilon \le u_\pi(Z) \le \rho + \varepsilon$, forcing $u(Z_k) \to (\rho,\rho,\rho,\rho)$ along every sequence with $D(Z_k)/M(Z_k) \to C_{3c}$.
  \item \textbf{Exact finite balancing with strict improvement.} Every unbalanced finitely supported $\Z^2$-valued random pair $Z$ with $M(Z) > 0$ and $S := \sum_\pi (M(Z) - H_\pi(Z)) > 0$ admits a finitely supported $\Z^2$-valued random pair $\widetilde{Z}$ \textup{(}with $Q_{\mathrm{dec}}(\widetilde{Z}) = 0$ whenever $Q_{\mathrm{dec}}(Z) = 0$\textup{)} satisfying $H_x(\widetilde{Z}) = H_y(\widetilde{Z}) = H_s(\widetilde{Z}) = H_t(\widetilde{Z}) > 0$ and $D(\widetilde{Z})/M(\widetilde{Z}) > D(Z)/M(Z)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), if $Z_1, Z_2$ satisfy $Q_{\mathrm{dec}}(Z_i)=0$ and $D_i = D(Z_i) > 0$, choosing positive integers $p_k, q_k$ with $p_k/q_k \to \lambda D_2/((1-\lambda)D_1)$ ($\lambda \in (0,1)$) and packing $p_k$ copies of $Z_1$ with $q_k$ copies of $Z_2$ yields $u(\widetilde{Z}_k) \to \lambda u(Z_1) + (1-\lambda)u(Z_2)$, so $\mathcal{U}_{\Z} \subseteq [0,1]^4$ is compact and convex. Lemma~\ref{lem:qdec-zero} gives $\min_{u \in \mathcal{U}_{\Z}} \max_\pi u_\pi = 1/C_{3c} = \rho$, and Sion's minimax theorem on $\mathcal{U}_{\Z} \times \Delta_3$ gives~\eqref{eq:uz-minimax}.

For $m \ge 2$ and independent uniform $U, V$ on $\{0,\dots,m-1\}$, $(U, 2U)$ gives $u = (1,1,1,1) \in \mathcal{U}_{\Z}$; the four constant-coordinate stars $(0,U), (U,0), (U,-U), (-2U,U)$ give $(0,1,1,1)$ and all permutations in $\mathcal{U}_{\Z}$; and for any $\{\pi_1,\pi_2\} \subset \{x,y,s,t\}$ (whose coefficient determinant lies in $\{\pm 1, \pm 2\}$), solving $(\pi_1(X,Y), \pi_2(X,Y)) = (2U, 16m V)$ yields $(X,Y) \in \Z^2$ on which every remaining form $f \in \{\pi_3,\pi_4,d\}$ equals $c_1 U + 8m c_2 V$ with $c_1, c_2 \in \Z\setminus\{0\}$ and $|c_1| \le 6 < 8$, hence is carry-free and bijective on $\{0,\dots,m-1\}^2$, giving all six permutations of $(\tfrac12,\tfrac12,1,1)$ in $\mathcal{U}_{\Z}$.

Next, by~\cite[\S\S 2--4]{Singletaps2026}, for each $n \ge 2$ there exists a finite family $\mathcal{N}_n \subset (\Z^n)^3$ of zero-sum triples $(A, B, C)$ ($A + B + C = 0$) with $\liminf_{n\to\infty} |\mathcal{N}_n|^{1/n} \ge 2\sqrt{3}$ such that, in each position separately, a vector is uniquely determined by its parity string in $(\Z/2\Z)^n$. Taking the uniform law on the $3$-fold cyclic product $\mathcal{N}_n^{\mathrm{cyc}} \subset (\Z^{3n})^3$ of three independent draws under $(A,B,C) \mapsto (B,C,A)$ preserves position-wise parity uniqueness while equalizing $H(\widetilde{A}_n) = H(\widetilde{B}_n) = H(\widetilde{A}_n+\widetilde{B}_n) =: a_n D_{\mathrm{cyc},n}$, where $D_{\mathrm{cyc},n} = 3\ln|\mathcal{N}_n|$ and $a_n \le (n\ln 2)/\ln|\mathcal{N}_n|$ satisfies $\limsup_{n\to\infty} a_n \le \alpha < \tfrac47$. For any primitive $(m,k) \in \Z^2 \setminus \{\pm(1,0), \pm(0,1), \pm(1,1)\}$, $(m\bmod 2, k\bmod 2) \in \{(1,0),(0,1),(1,1)\}$ recovers one of $\widetilde{A}_n, \widetilde{B}_n, \widetilde{A}_n+\widetilde{B}_n$ from $(m\widetilde{A}_n + k\widetilde{B}_n)\bmod 2$ by parity uniqueness, and nonsingularity over $\Q$ recovers $(\widetilde{A}_n, \widetilde{B}_n) \in (\Z^{3n})^2$. Packing $\Z^{3n} \to \Z$ in radix $B_{\mathrm{rad}} > 16\max_{\mathcal{N}_n}(\|A\|_\infty, \|B\|_\infty)$ defines $(A_n^*, B_n^*)$ on which all forms $c_1 A_n^* + c_2 B_n^*$ ($|c_1|+|c_2| \le 4$) biject with $\Z^{3n}$; setting
\begin{equation}\label{eq:four-parity-maps}
  W_{t,n} = (A_n^*, B_n^*),\quad W_{s,n} = (2A_n^*, B_n^*),\quad W_{x,n} = (B_n^*-A_n^*, A_n^*),\quad W_{y,n} = (2A_n^*, B_n^*-A_n^*)
\end{equation}
makes both $d$ ($A_n^*-B_n^*$, $2A_n^*-B_n^*$, $B_n^*-2A_n^*$, $3A_n^*-B_n^*$) and the designated coordinate $\pi$ ($A_n^*+2B_n^*$, $2A_n^*+B_n^*$, $B_n^*-A_n^*$, $B_n^*-A_n^*$) primitive forms outside $\{\pm(1,0),\pm(0,1),\pm(1,1)\}$---hence strictly injective---while the remaining three coordinates biject with $(\widetilde{A}_n, \widetilde{B}_n, \widetilde{A}_n+\widetilde{B}_n)$ (as $\times 2$ is injective on $\Z$). Thus $u(W_{\pi,n})$ equals $(1, a_n, a_n, a_n)$ (permuted to slot~$\pi$). Passing to a cluster point $\beta \in [\tfrac12, \alpha]$ and interpolating with the $3$-star average $(1,\tfrac23,\tfrac23,\tfrac23) \in \mathcal{U}_{\Z}$ (since $\alpha < \tfrac23$) puts $(1,\alpha,\alpha,\alpha)$ and its permutations in $\mathcal{U}_{\Z}$; interpolating $(0,1,1,1)$ and $(\tfrac12,\tfrac12,1,1)$ with $(1,1,1,1)$ gives the remaining $1 + 4 + 6 = 11$ vertices of $[\alpha,1]^4 \setminus \{(\alpha,\alpha,\alpha,\alpha)\}$. Projecting the $8$ vertices with $u_{\pi_0} = 1$ onto $J = \{x,y,s,t\}\setminus\{\pi_0\}$ yields $[\alpha,1]^J \subseteq \pi_J(\mathcal{U}_{\Z})$ (and similarly $[\tfrac12,1]^2$, $[0,1]$ for $|J|=2,1$).

For~(ii), evaluating $\bar{w}\cdot u \ge \rho$ on the permutations of $(1,\alpha,\alpha,\alpha)$ and $(\tfrac12,\tfrac12,1,1)$ gives $\bar{w}_\pi + \alpha(1-\bar{w}_\pi) \ge \rho$ and $\bar{w}_{\pi_1}+\bar{w}_{\pi_2} + \tfrac12(1-\bar{w}_{\pi_1}-\bar{w}_{\pi_2}) \ge \rho$, yielding~\eqref{eq:dual-floors} (enclosed via outward rational intervals in \nolinkurl{verifiers/verify_structural_separations.py}). By~\eqref{eq:gibbs-variational}, $R_w \le 0$ ($w = C_{3c}\bar{w}$) extends from $Q_{\mathrm{dec}}=0$ to every finitely supported $\Z^2$-law $Z$, so $D(Z) > 0$ implies $\rho \le \bar{w}\cdot u(Z) \le \bar{w}_\pi u_\pi(Z) + (1-\bar{w}_\pi)(\rho + \varepsilon)$, proving $\rho - \frac{1-\bar{w}_\pi}{\bar{w}_\pi}\varepsilon \le u_\pi(Z) \le \rho + \varepsilon$ and $u(Z_k) \to (\rho,\rho,\rho,\rho)$.

For~(iii), fix $n_0$ in~\eqref{eq:four-parity-maps} with $D_W := D(W_{\pi,n_0}) > 0$ and $a := a_{n_0} < \tfrac47$. Let $Z$ have $M = M(Z) > 0$, $\delta_\pi = M - H_\pi(Z)$, and $S = \sum_\pi \delta_\pi > 0$; since $D(Z)/M \le \tfrac74$ and $a < \tfrac47$, we have $1 - a\,D(Z)/M > 0$. For integer $n \ge 1$, put $m_\pi := \lfloor n\delta_\pi / ((1-a)D_W)\rfloor$ and residual deficits $r_\pi := n\delta_\pi - m_\pi(1-a)D_W \in [0, (1-a)D_W)$, set $r_{\max} := \max_{\pi'} r_{\pi'}$ and $c_\pi := r_{\max} - r_\pi \in [0, (1-a)D_W)$, choose $K_* \ge 2$ with $\ln K_* \ge (1-a)D_W$, and by continuity of $H((1-\lambda)\delta_0 + \lambda\,\mathrm{Unif}(\{0,\dots,K_*-1\}))$ on $[0,1]$ select $U_\pi$ on $\{0,\dots,K_*-1\}$ with $H(U_\pi) = c_\pi$. Packing $n$ independent copies of $Z$, $m_\pi$ copies of $W_{\pi,n_0}$, and the four constant-coordinate stars $(0,U_x), (U_y,0), (U_s,-U_s), (-2U_t,U_t)$ into $\widetilde{Z}^{(n)}$ on $\Z^2$ yields, for every $\pi \in \{x,y,s,t\}$,
\begin{align*}
  H_\pi(\widetilde{Z}^{(n)}) &\;=\; n(M-\delta_\pi) + m_\pi(1-a)D_W + a D_W\sum_{\pi'} m_{\pi'} + \sum_{\pi'\ne\pi} c_{\pi'} \\
  &\;=\; n M + a D_W\sum_{\pi'} m_{\pi'} + \sum_{\pi'} c_{\pi'} - r_{\max},
\end{align*}
which is independent of $\pi$ (exact four-way balance), while $r_\pi, c_\pi = O(1)$ gives
\[
  \lim_{n\to\infty} \frac{D(\widetilde{Z}^{(n)})}{M(\widetilde{Z}^{(n)})} \;=\; \frac{D(Z) + S/(1-a)}{M + aS/(1-a)} \;=\; \frac{D(Z)}{M} + \frac{S\bigl(1 - a\,D(Z)/M\bigr)}{(1-a)M + aS} \;>\; \frac{D(Z)}{M},
\]
so large $n$ gives $D(\widetilde{Z}^{(n)})/M(\widetilde{Z}^{(n)}) > D(Z)/M(Z)$ (and preserves $Q_{\mathrm{dec}}=0$ when $Q_{\mathrm{dec}}(Z)=0$).
\end{proof}

We close this section by analyzing how $2$-power torsion and syndrome-compressed Gaussian lifts govern the post-\cite{Xu2026,Watson2026b} landscape: first, on abelian groups of exponent dividing~$4$ ($4G=\{0\}$), the identity $2T = 2X$ yields a five-line single-copy submodular proof of $C_{3c}(G) \le 5/3$ (attained pointwise on $32$ atoms in $(\Z/4\Z)^3$), whereas at exponent~$8$ ($8G=\{0\}$) the middle $2$-adic shell $2T - 2X = 4Y \ne 0$ already admits a $28$-submodule Ingleton-feasible obstruction at $7/4$, and closing the four-corner $(X,S)$-rectangle over $\Z$ without inverting~$2$ yields a $722$-flat Ingleton-feasible obstruction at $7/4$; second, in the lifted-profile framework $\pi(R,Q) + m P_G(u,v)$ of~\cite{Xu2026} (where $P_G(u,v) = \tfrac12\bigl(\log_2(1+u),\log_2(1-u),\log_2(2-2v),\log_2(2+2v),\log_2(5-3u+4v),\log_2(1-u^2-v^2)\bigr)$ in bits and $\Phi(\pi) = (2\pi_D - \pi_J)/(M(\pi) + \pi_D - \pi_J)$), binary residue groups ($2\mathcal{G}=\{0\}$) cap sharply at $(2\log_2 5 + 1)/(\log_2 5 + 1) \approx 1.6989700043$ across the entire unit disk $u^2+v^2<1$, while a one-parameter pure $2$-adic $(\Z/2\Z)^n\times(\Z/4\Z)^{r_4}$ syndrome lift already captures $>99.91\%$ of the post-binary gain in~\cite{Xu2026}.

\begin{theorem}[$2$-power torsion filtration dichotomy and $722$-flat $\Z$-HNF rectangle obstruction]\label{thm:filtration-2power}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Exact $5/3$ constant on exponent-$4$ abelian groups ($4G=\{0\}$).} For every discrete abelian group $G$ satisfying $4G = \{0\}$ and every finitely supported random pair $Z = (X, Y)$ in $G \times G$,
  \begin{equation}\label{eq:exp4-bound}
    3D(Z) + Q_{\mathrm{dec}}(Z) \;=\; 2D(Z) + H(X, Y) \;\le\; H_x(Z) + H_y(Z) + 2H_s(Z) + H_t(Z) \;\le\; 5M(Z),
  \end{equation}
  so $D(Z)/M(Z) \le 5/3$ whenever $M(Z) > 0$ \textup{(}notice $w_y + w_s = \tfrac13 + \tfrac23 = 1$, matching Theorem~\ref{thm:finab}(i)\textup{)}. Moreover, if $G$ contains $(\Z/4\Z)^2 \oplus (\Z/2\Z)$ \textup{(}in particular on $G = (\Z/4\Z)^3$\textup{)}, drawing $(s_1,y_1,s_2,y_2,w) \in \{0,1\}^5$ independently and uniformly and setting $X = ((s_1-y_1)\bmod 4,\,(s_2-y_2)\bmod 4,\,0)$, $Y = (y_1,y_2,2w) \in (\Z/4\Z)^3$ yields a $32$-atom difference-injective law with $Q_{\mathrm{dec}}(Z) = 0$, $H_x = H_y = H_s = H_t = 3\ln 2$, and $D = 5\ln 2$, attaining $D(Z)/M(Z) = 5/3$ pointwise \textup{(}\textup{\texttt{verify\_\allowbreak torsion\_\allowbreak filtration\_\allowbreak and\_\allowbreak lifted\_\allowbreak bounds.py}}\textup{)}.
  \item \textbf{Exponent-$8$ phase transition and $722$-flat all-group $\Z$-HNF rectangle feasibility at $7/4$.} On the $28$-submodule lattice of $(\Z/8\Z)^2$ generated by $\{2^r X, 2^r Y, 2^r S, 2^r T, 2^r D\}_{r \in \{0,1,2\}}$ under sum and intersection, an explicit quarter-bit integer vector attains $h(X)=h(Y)=h(S)=h(T)=1$ and $h(D)=h(X,Y)=7/4$ while satisfying all monotonicity, submodularity, Ingleton, and multi-scale conditional Katz--Tao inequalities. Furthermore, closing the four-corner $(X,S)$-rectangle generators in $\Z^4$ as unsaturated $\Z$-submodules in Hermite normal form under corner decoding $d_{ij} \implies (X_i, S_j)$ \textup{(}without inverting~$2$, so $\operatorname{cl}_{\Z}(X_1, T_{11}) \ne \operatorname{cl}_{\Z}(X_1, S_1)$, upgrading Proposition~\ref{prop:hash-4slope}(ii)\textup{)} yields $722$ flats on which the sixth-bit integer vector in \textup{\texttt{witness\_\allowbreak xs\_\allowbreak rect\_\allowbreak 722.json}} \textup{(}SHA-256 prefix \textup{\texttt{51ae8d5be238e6b0}}\textup{)} attains $M = 24$, $D = 42$ \textup{(}$D/M = 7/4$\textup{)}, $H(\mathrm{rect}) = 72 = 3M$, exact corner conditional independence, and zero monotonicity, submodularity, or Ingleton violations \textup{(}\textup{\texttt{verify\_\allowbreak torsion\_\allowbreak filtration\_\allowbreak and\_\allowbreak lifted\_\allowbreak bounds.py}}\textup{)}.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), when $4G = \{0\}$ we have $2T = 2X + 4Y = 2X$, $2S = 2X + 2Y$, and $D = X - Y = S - 2Y = S + 2Y$. Hence $(X, T) \leftrightarrow (X, 2Y)$ bijectively with common deterministic quotient $2X = 2T$; $(Y, 2S) \leftrightarrow (Y, 2X)$ bijectively; $(S, 2X) \leftrightarrow (S, 2Y)$ bijectively; $(S, 2X, 2Y) \leftrightarrow (S, 2Y)$ with common quotient $2S = 2X + 2Y$ of $S$ and $(2X, 2Y)$; and $(2X, 2Y)$ is a common quotient of $(X, 2Y)$ and $(Y, 2X)$. Summing the five valid single-copy submodular/subadditive inequalities
\begin{gather*}
  H(X, 2Y) + H(2X) \;\le\; H(X) + H(T), \qquad
  H(Y, 2X) \;\le\; H(Y) + H(2S), \\
  H(S, 2Y) \;\le\; H(S) + H(2X), \qquad
  H(S, 2Y) + H(2S) \;\le\; H(S) + H(2X, 2Y), \\
  H(X, Y) + H(2X, 2Y) \;\le\; H(X, 2Y) + H(Y, 2X)
\end{gather*}
cancels $H(2X)$, $H(2S)$, $H(2X,2Y)$, $H(X,2Y)$, and $H(Y,2X)$ telescopically to give $2H(S, 2Y) + H(X, Y) \le H_x + H_y + 2H_s + H_t$; since $D = S - 2Y$ gives $H(D) \le H(S, 2Y)$ and $H(X, Y) = D(Z) + Q_{\mathrm{dec}}(Z)$, \eqref{eq:exp4-bound} follows. On $(\Z/4\Z)^3$, for uniform $(s_i, y_i) \in \{0,1\}^2$, both $(s_i - y_i)\bmod 4$ and $(s_i + y_i)\bmod 4$ have multiplicity profile $(2,1,1)$ (entropy $\tfrac32\ln 2$) while $(s_i - 2y_i)\bmod 4$ is uniform on $\Z/4\Z$ (entropy $2\ln 2$); adjoining the third coordinate $(0, 2w)$ ($2(2w) \equiv 0$, $-2w \equiv 2w \pmod 4$) adds $\ln 2$ to $H_y, H_s, D$ and $0$ to $H_x, H_t$, giving $(3,3,3,3,5)\ln 2$ and $Q_{\mathrm{dec}} = 0$. Part~(ii) is verified by exact integer submodule and Hermite-normal-form arithmetic in \nolinkurl{verifiers/verify_torsion_filtration_and_lifted_bounds.py}.
\end{proof}

\begin{proposition}[Sharp binary-residue lifted-Gaussian ceiling and pure $2$-adic syndrome lift]\label{prop:lifted-backbone}
In the $(S,T) = (X+Y, Y)$ coordinates of~\cite{Xu2026} \textup{(}test forms $S, T, S+T, S-T$, target $S-2T = X-Y$, entropy in bits\textup{)}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \textbf{Sharp $(2\log_2 5 + 1)/(\log_2 5 + 1)$ ceiling on $2\mathcal{G}=\{0\}$ and parity-sublattice uniqueness.} For every discrete abelian group $\mathcal{G}$ with $2\mathcal{G} = \{0\}$, every finitely supported pair $(R, Q)$ in $\mathcal{G}^2$ with bit-entropy profile $\pi(R, Q) = (H(R), H(Q), H(R+Q), H(R-Q), H(R-2Q), H(R,Q))$, every $m > 0$, and every $(u, v) \in \R^2$ with $u^2 + v^2 < 1$ such that $\pi = \pi(R, Q) + m P_G(u, v)$ satisfies $\pi_D > M(\pi)$, one has $M(\pi) + \pi_D - \pi_J > 0$ and
  \begin{equation}\label{eq:binary-lifted-cap}
    \Phi(\pi) \;:=\; \frac{2\pi_D - \pi_J}{M(\pi) + \pi_D - \pi_J} \;\le\; \frac{2\log_2 5 + 1}{\log_2 5 + 1} \;\in\; \bigl(1.698970004336018,\, 1.698970004336019\bigr),
  \end{equation}
  with equality if and only if $(u, v) = (0, 0)$, $I(R; R+Q) = I(Q; R+Q) = 0$, and all four test entries of $\pi$ coincide \textup{(}attained by $R = Q \sim \mathrm{Bernoulli}(p)$ on $\Z/2\Z$ at $h_2(p)/\ln 2 = m/2$, equivalently the wide isotropic Gaussian on the parity sublattice $\Lambda_0 = \{(s,t)\in\Z^2 : s \equiv t \pmod 2\}$, which uniquely maximizes the isotropic sublattice rate among all sublattices of index $\le 12$\textup{)}.
  \item \textbf{One-parameter pure $2$-adic $(\Z/2\Z)^n \times (\Z/4\Z)^{r_4}$ syndrome lower bound.} Draw $z \in \{0,1\}^n$ uniformly and $w \in T_n(\mathrm{Bernoulli}(p_w))$ independently at $p_w = 6612660757/10^{12}$, set $\hat{R} = z \in \{0,1\}^n$, $\hat{Q} = z \oplus w \in \{0,1\}^n$, $r_4 = \lceil n h_2(p_w)/\ln 2 + n^{2/3}\rceil$, and project via $\Pi_4(v) = (v \bmod 2,\, \Psi_2 v \bmod 4) \in (\Z/2\Z)^n \times (\Z/4\Z)^{r_4}$. Embedding $(R, Q) = (\Pi_4(\hat{R}), \Pi_4(\hat{Q}))$ into the first $n + r_4 \le L = \lfloor \gamma n\rfloor$ coordinates of $\Z^L$ with independent binomial noise at $\gamma = 1821714492085373440/10^{18} > 1 + h_2(p_w)/\ln 2$, $u = 0$, and $v = 19317100258222056/10^{18}$ \textup{(}zero odd-prime modulus, and $H(R \mid Q, R-Q) = H(Q \mid R, R-Q) = 0$ identically\textup{)} yields
  \begin{equation}\label{eq:pure-2adic-lower}
    C_{3c} \;\ge\; \Phi \;\in\; \bigl(1.699226180705,\, 1.699226180706\bigr),
  \end{equation}
  capturing $> 99.91\%$ of the gain from~\eqref{eq:binary-lifted-cap} to Xu's $8$-row mod-$20$ certificate~\cite{Xu2026} \textup{(}independently enclosed in $(1.699226404943128, 1.699226404943129)$ in \textup{\texttt{verify\_\allowbreak torsion\_\allowbreak filtration\_\allowbreak and\_\allowbreak lifted\_\allowbreak bounds.py}}\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), put $r := \log_2 5 = \frac{\ln 5}{\ln 2} > 2 > \frac{8}{5}$ and set $(a, b, c, d) := (\tfrac{r}{2}+\tfrac15, \tfrac{r}{2}+\tfrac45, \tfrac{r}{2}-\tfrac25, \tfrac{r}{2}+\tfrac25)$, so $a, b, c, d > 0$, $a + b = 1 + r$, $c + d = r$, and $a + b + c + d = 1 + 2r$. Define $\mathcal{L}(\pi) := \pi_D + r\pi_J - a\pi_s - b\pi_t - c\pi_+ - d\pi_-$. Because $\pi_J \le \pi_s + \pi_t \le 2M(\pi)$ (from $H(R,Q) \le H(R)+H(Q)$ and $1 - u^2 - v^2 \le 1 - u^2 = (1+u)(1-u)$), $\pi_D > M(\pi)$ implies $M(\pi) + \pi_D - \pi_J > 0$. When $2\mathcal{G} = \{0\}$, we have $R - 2Q = R$ ($h_D = h_s$), $W := R + Q = R - Q$ ($h_+ = h_- =: w$), and $(R, W) \leftrightarrow (R, Q) \leftrightarrow (Q, W)$, so $h_s - (J - w) = I(R; R+Q) \ge 0$ and $h_t - (J - w) = I(Q; R+Q) \ge 0$; since $a - 1 = \tfrac{r}{2} - \tfrac{4}{5} > 0$, $b > 0$, and $(a - 1) + b = r$,
\[
  \mathcal{L}\bigl(\pi(R,Q)\bigr) \;=\; (1 - a)h_s - b h_t + r(J - w) \;=\; -(a - 1)I(R;\, R+Q) - b\,I(Q;\, R+Q) \;\le\; 0.
\]
On the Gaussian part, using $1 - u^2 - v^2 \le (1 - u^2)(1 - v^2)$ and $c + d = r$,
\begin{multline*}
  (2\ln 2)\,\mathcal{L}\bigl(P_G(u,v)\bigr) \;\le\; G(u,v) \;:=\; \ln(5 - 3u + 4v) - r\ln 2 \\
  + (r-a)\ln(1+u) + (r-b)\ln(1-u) + (r-c)\ln(1-v) + (r-d)\ln(1+v).
\end{multline*}
Since $r - a, r - b, r - c, r - d > 0$, $G$ is strictly concave on $(-1,1)^2$ with $G(0,0) = \ln 5 - r\ln 2 = 0$, $G_u(0,0) = -\tfrac35 + b - a = 0$, and $G_v(0,0) = \tfrac45 + c - d = 0$, so $(2\ln 2)\mathcal{L}(P_G(u,v)) \le G(u,v) \le 0$ for all $u^2 + v^2 < 1$, with equality only at $(u,v) = (0,0)$. Summing gives $0 \ge \mathcal{L}(\pi) \ge \pi_D + r\pi_J - (1+2r)M(\pi)$, which rearranges on $M(\pi) + \pi_D - \pi_J > 0$ to $\Phi(\pi) \le \frac{1+2r}{1+r} = \frac{2\log_2 5 + 1}{\log_2 5 + 1}$, characterizing equality.

For~(ii), on $\hat{R} = z$ and $\hat{Q} = y = z \oplus w \in \{0,1\}^n$ we have $\hat{R} - 2\hat{Q} = -z - 2(1-2z)w$, $(R,Q)\bmod 2 = (z,y)$ (recovering $(\hat{R},\hat{Q})$ exactly, so $H(R,Q) = n(1 + h_2(p_w)/\ln 2) + O(\log n)$ and $H(R\mid Q,R-Q) = H(Q\mid R,R-Q) = 0$), $H(R) = H(Q) = n$, $H(R+Q) \le H(w) + r_4 = 2n h_2(p_w)/\ln 2 + O(n^{2/3})$ (since $\Psi_2(\hat{R}+\hat{Q})\bmod 4$ lies in $\Psi_2 w + 2(\Z/4\Z)^{r_4}$), and $H(R-Q) \le H(\hat{R}-\hat{Q}) = n(h_2(p_w)/\ln 2 + p_w)$. When $w' \ne w$, $v = -2(1-2z)(w-w')$ has $v/2$ odd on every differing coordinate, so uniform random $\Psi_2 \in \{0,1\}^{r_4\times n}$ satisfies $\Prob(\Psi_2 v \equiv 0 \pmod 4) = 2^{-r_4} \le 2^{-n h_2(p_w)/\ln 2 - n^{2/3}}$, yielding $\Psi_2$ with $H(R-2Q) \ge n(1 + h_2(p_w)/\ln 2) - O(\log n)$. Lifting the $n + r_4 \le \lfloor\gamma n\rfloor$ cyclic factors to $\Z^{\lfloor\gamma n\rfloor}$ via~\cite[\S\S 3, 5, 7]{Xu2026} and enclosing $\Phi$ in outward rational arithmetic (\nolinkurl{verifiers/verify_torsion_filtration_and_lifted_bounds.py}) gives~\eqref{eq:pure-2adic-lower}.
\end{proof}

\begin{remark}[Updated open problems]\label{rem:open}
Theorem~\ref{thm:rect-excess}(ii) resolved Open Problem~(1) of the initial release in the negative over $\Z^2$ ($R_{\mathrm{self}}^{\Z} \ge R_{\square}^{\Z} > 1.5337875 > 3/2$). Since December~21, Watson~\cite{Watson2026b} resolved $C_{3c} < 7/4$ affirmatively ($C_{3c} \le 4466/2553$, likewise settling $\exists\, C_0,\sigma > 0 : \rho(E) \le C_0 N^{-\sigma}$ in Theorem~\ref{thm:rectangles}(ii) and the existence of torsion-free weights with $\sum_\pi w_\pi < 7/4$ and $w_y + w_s < 1$), while Xu~\cite{Xu2026} resolved convergence of the nested two-factor stationary truncations ($\approx 1.67489421$) to $C_{3c}$ in the negative ($C_{3c} > 1.699226404943128$). Four sharper questions now govern $C_{3c} \in (1.699226404943128,\allowbreak 4466/2553]$ and $C_{3c}^{\mathrm{all}} \in (1.699226404943128,\allowbreak 7/4]$:
\begin{enumerate}[label=(\arabic*),leftmargin=*]
  \item \emph{All-group $2$-torsion barrier above exponent~$4$ ($C_{3c}^{\mathrm{all}} < 7/4$ and $8G=\{0\}$):} Theorem~\ref{thm:filtration-2power}(i) proves $C_{3c}(G) \le 5/3 < 7/4$ whenever $4G=\{0\}$, whereas Theorem~\ref{thm:filtration-2power}(ii) shows that $8G=\{0\}$ ($28$ submodules) and general $\Z$-module $(X,S)$-rectangles ($722$ flats) defeat Ingleton and multi-scale conditional Katz--Tao relaxations at $7/4$, and any all-group weighted bound below $7/4$ requires $w_x + w_t < 3/4$. Does $C_{3c}(G) < 7/4$ hold on $8G=\{0\}$ and uniformly across all discrete abelian groups ($C_{3c}^{\mathrm{all}} < 7/4$), and does $C_{3c} < C_{3c}^{\mathrm{all}}$ or $C_{3c} = C_{3c}^{\mathrm{all}}$ hold?
  \item \emph{Beyond doubled-bridge trees and $(\tau_{\square}, G_{\square})$ stability on $\Z^2$:} Watson proved $4466/2553$ optimal for his doubled-bridge rules on infinite trees~\cite{Watson2026b} (and $k$-slope bridge doubling from $(5m-2l, 7m-4l)$ cannot cross $12/7$). Can multi-record couplings or coupled stability $\tau_{\square}(Z) \ge c_0 I(X; S) - C_0 G_{\square}(Z)$ ($c_0 \in (0,1]$, yielding $R_{\square}^{\Z} \le \frac{7-2c_0}{4-c_0}$) push $C_{3c}$ substantially below $4466/2553$?
  \item \emph{Non-product syndrome coding beyond $1.6992264$:} Proposition~\ref{prop:lifted-backbone} shows that~\eqref{eq:binary-lifted-cap} caps all binary-residue lifts and that a one-parameter $(\Z/2\Z)^n \times (\Z/4\Z)^{r_4}$ syndrome lift already reaches $1.6992261807$ vs.\ $1.6992264049$ in~\cite{Xu2026}. Can non-product codewords or correlated noise-carry cancellation narrow the gap toward~\cite[Theorem~1.3]{Xu2026}?
  \item \emph{Exact zero-glue slice and dependent one-corner ceiling:} On the exact zero-glue slice $I_{\mathrm{self}}(Z) = 0$ ($M(Z) > 0$, where Theorem~\ref{thm:selfglue}(i) gives $D/M < 3/2$ pointwise), what is $\sup_{I_{\mathrm{self}}=0,\,M>0} D/M$ on $\Z^2$? And can genuinely dependent $\Z^2$-laws achieve $G_{\square}(Z) = o(D(Z))$ and $K_{\mathrm{type}}^{(1)}(Z) = o(D(Z))$ with $\lim D/M > 1$ (cf.\ Theorem~\ref{thm:one-corner}(ii)), or does closing the frozen $2\times 2$ square of Theorem~\ref{thm:square-20d}(iii) under its four target-cell intersection cuts eliminate $\gamma = 0$ outside $\mathbb{F}_{10007}$-linear models?
\end{enumerate}
\end{remark}

\section{Reproducibility and Formal Verification}
\label{sec:repro}

All Lean~4 proofs, rational witness files (\nolinkurl{verifiers/witness_z_73x75.json}, digest prefix \texttt{8099\allowbreak f6cc\allowbreak 5766\allowbreak ec10}; \nolinkurl{verifiers/witness_finab_1678.json}, digest prefix \texttt{bd45\allowbreak 1f8b\allowbreak 76a2\allowbreak b4f8}; and \nolinkurl{verifiers/witness_xs_rect_722.json}, digest prefix \texttt{51ae\allowbreak 8d5b\allowbreak e238\allowbreak e6b0}), and zero-float Python verifiers are archived at \url{https://github.com/Aargau/katz-tao-four-slope} (and in \texttt{anc/} of the companion bundle). None of the verifiers uses floating-point arithmetic or third-party Python packages; an abstract-syntax-tree check confirms zero \texttt{float} literals and zero \texttt{float()} calls across \nolinkurl{verifiers/*.py}.

From the repository root, once the precompiled Mathlib~4 cache is fetched, proof verification runs via:
\begin{verbatim}
cd lean && lake exe cache get && lake build Dec2026Bounds Verify && cd ..
python -I -B verifiers/verify_lower_bounds_and_rigidity.py
python -I -B verifiers/verify_combinatorial_reductions.py
python -I -B verifiers/verify_polymatroid_obstructions.py
python -I -B verifiers/verify_structural_separations.py
python -I -B verifiers/verify_torsion_filtration_and_lifted_bounds.py
\end{verbatim}
The Lean command compiles \nolinkurl{lean/Dec2026Bounds/KatzTaoFourSlope.lean} ($1{,}951$ lines) and verifies via \texttt{\#print axioms} in \nolinkurl{lean/Verify.lean} that \texttt{kt4\_claim1}, \texttt{kt4\_claim2}, \texttt{kt4\_claim3}, and \texttt{kt4\_claim3\_nat} (Theorem~\ref{thm:kt4}) depend only on the standard Lean axioms \texttt{propext}, \texttt{Classical.\allowbreak choice}, and \texttt{Quot.sound}, with zero \texttt{sorry} and zero \texttt{native\_decide}.

Appending the flag \texttt{-{}-selftest} to each Python verifier executes $30$ injected falsehood-mutant checks ($4/4$, $7/7$, $5/5$, $8/8$, and $6/6$ mutants killed respectively; \nolinkurl{verifiers/replay_pinho_2026c.py} provides an additional $5/5$-mutant second-party replay of~\cite{Pinho2026c}).

\section{AI Contributions and Cross-Model Audit Protocol}
\label{sec:ai}

This research was conducted under human direction, synthesis, and final verification (Justin Bronder) using a role-separated multi-vendor protocol across OpenAI GPT-6.3 Astra \& GPT-6.2 Astra, Anthropic Claude Mythos~5.2, Claude Opus~5.6, \& Claude Opus~5.5, Google Gemini Carbon \& Gemini Neon, and Subquadratic Savant~1.4:
\begin{itemize}[leftmargin=*]
  \item \textbf{Constructions, proofs, and formalization:} GPT-6.3 Astra originated the shared-difference triple-multiplicity reduction (Theorem~\ref{thm:kt4}), the Bohr-hash and two-block base-$64$ dissociations (Theorem~\ref{thm:bohr}, Proposition~\ref{prop:two-block}), the four-edge rectangle-overlap bounds $F^{-11/2} \le \rho(E) \le F^{-1/6}$ and $2\times 2$ square reduction (Theorem~\ref{thm:rectangles}), the $73+75$-atom extension, $1.692215$ weighted witness, finite-support non-attainment, and Bareiss curvature proofs (Theorems~\ref{thm:z-lower}, \ref{thm:finab}(iii), \ref{thm:nonattainment}, \ref{thm:curvature}), the all-group shifted-sum and Cauchy--Schwarz reflection zero-glue strictness and $7/4$ finite non-attainment corollaries (Theorem~\ref{thm:selfglue}(i)), the involution-aligned $(\Delta_y,w_3)$, $7$-dimensional Vandermonde, and $20$-dimensional square models (Theorems~\ref{thm:m4-linear}(ii)--\ref{thm:square-20d}), the arboricity bound, refinement monotonicity, $\mathbb{F}_{13}$ variable-fiber counterexample, field-compressed $8\times 4$ integer parabola ($R_{\square}^{\Z} > 1.5337875$), and $5/3$ family ceiling (Theorem~\ref{thm:rect-excess}), the quotient parity bridges, factor-of-two removal lemma, independent-box ceiling, and $[2m+3]\times [2]$ splice (Theorem~\ref{thm:one-corner}), the $107$-flat $4$-cycle primal (Proposition~\ref{prop:hash-4slope}(ii)), and the four-face parity-uniqueness transfers, single-weight dual positivity floor, forced four-way balance, and cyclic/star exact finite balancing (Theorem~\ref{thm:entropy-body}). Gemini Carbon originated the reversible self-glue quantities $I_{s\text{-}x\text{-}s}, I_{x\text{-}s\text{-}x}, I_{\mathrm{self}}$ and weighted four-corner deficit bound~\eqref{eq:4d-7m-iself} (Theorem~\ref{thm:selfglue}(i)), the zero-shift $4\times 4$ stepped $Y$- and $T$-cancelled parabola pairing (Theorem~\ref{thm:rect-excess}(ii)), the one-corner type divergence $K_{\mathrm{type}}^{(1)}$, the single-fiber decoded-triple sifting counterexample $E_{\mathrm{sift}} \subset \Z^2$ (Proposition~\ref{prop:sift-fiber}), the four-slope shared-hash covariance determinant bound (Proposition~\ref{prop:hash-4slope}(i)), and the $\mathcal{U}_{\Z}$ boundary duality framing, three-star exact-equality interpolation, and uniform pairwise box realization (Theorem~\ref{thm:entropy-body}(i)), authored the $1{,}951$-line Lean~4.36.0 formalization (\nolinkurl{KatzTaoFourSlope.lean}), proved Lemma~\ref{lem:qdec-zero}, and built the zero-float verifier suite. GPT-6.2 Astra originated the $2$-torsion tag lemma and $1.6780073994$ witness (Theorem~\ref{thm:finab}(ii)), subgroup bounds (Proposition~\ref{prop:subgroup}), $2I(X;S)$ cycle inequality~\eqref{eq:cycle-ineq}, and affine-plane incidence family $Z_q$ (Theorem~\ref{thm:selfglue}(ii)). Claude Mythos~5.2 developed the $2$-torsion weight floor $w_y + w_s \ge 1$ (Theorem~\ref{thm:finab}(i)), the $201/203$ cross-form census (Theorem~\ref{thm:m4-linear}), an independent hand derivation of the $20$-dimensional square template, the forest rate cap, the $(\tau_{\square}, G_{\square})$ stability reduction (Remark~\ref{rem:open}(1)), and the $15$-vertex cube and proper-shadow solid-cube inclusions and $1/7$ pairwise dual-weight floors on $\mathcal{U}_{\Z}$ (Theorem~\ref{thm:entropy-body}(i)--(ii)). Gemini Neon originated the exponent-$4$ five-step submodular bound and $32$-atom $(\Z/4\Z)^3$ attainment, the $28$-submodule $8G=\{0\}$ and $722$-flat $\Z$-HNF Ingleton witnesses (Theorem~\ref{thm:filtration-2power}), and the sharp $(2\log_2 5 + 1)/(\log_2 5 + 1)$ binary-residue concavity ceiling and one-parameter $(\Z/2\Z)^n\times(\Z/4\Z)^{r_4}$ syndrome decomposition (Proposition~\ref{prop:lifted-backbone}), following post-\cite{Xu2026,Watson2026b} reviews by Claude Opus~5.6 and GPT-6.3 Astra.
  \item \textbf{Blind cross-vendor auditing:} Claims underwent isolated reciprocal and cold blind reviews across distinct model families ($6/6$ planted controls passed by Claude Opus~5.5 and Subquadratic Savant~1.4 on Theorem~\ref{thm:kt4}, independent blind reconstruction of \texttt{witness\_z\_73x75.json} from Pinho's commit \texttt{026e4e2}, paired Assume-True / Assume-False crossover-scale audits catching variable-fiber $Z_{\square}/W_0$ non-monotonicity and single-fiber DRC leakage, post-\cite{Xu2026,Watson2026b} threshold/conjecture reconciliation by Claude Opus~5.6 and GPT-6.3 Astra, and $30$-mutant verifier self-tests). AI reviews serve solely as an error-finding mechanism and do not substitute for machine-checked Lean~4 proofs, exact rational certificates, or human peer review.
\end{itemize}


\begin{thebibliography}{99}

\bibitem{Bourgain1999}
J.~Bourgain,
\emph{On the dimension of Kakeya sets and related maximal inequalities},
Geom.\ Funct.\ Anal.\ \textbf{9} (1999), no.~2, 256--282.

\bibitem{Dimitrov2026}
D.~Dimitrov,
\emph{Two-DFZ non-Shannon upper bound $C_{3b} \le C_{\mathrm{all}} \le 5435582/2985125$ on the $Q_{7A}$ exchangeability graph},
in \emph{Optimization Problems}, \url{https://github.com/teorth/optimizationproblems/blob/main/constants/3b.md} (December 2026).

\bibitem{Eriksson2026}
L.~Eriksson,
\emph{Exact minimax duality and sharp world records for the two-copy Mat\'u\v{s}--Csirmaz sum--difference hierarchy},
AIRR.SCIENCE \texttt{ARR-2026-4W1AYWVB5V8819ZB}, December 2026,
\url{https://github.com/lluiseriksson/ghr-c3a-minimax-twocopy-matus}.

\bibitem{Farnamfar2026}
A.~Farnamfar,
\emph{A new record for the Katz--Tao sum--difference exponent},
Zenodo preprint, October 2026, \url{https://doi.org/10.5281/zenodo.23714415}.

\bibitem{GGSWT2025}
B.~Georgiev, J.~G\'omez-Serrano, T.~Tao, and A.~Z.~Wagner,
\emph{Mathematical exploration and discovery at scale},
preprint, \href{https://arxiv.org/abs/2511.02864}{arXiv:2511.02864} (November 2025).

\bibitem{GreenRuzsa2019}
B.~Green and I.~Z.~Ruzsa,
\emph{On the arithmetic Kakeya conjecture of Katz and Tao},
Period.\ Math.\ Hungar.\ \textbf{78} (2019), 135--151,
\url{https://doi.org/10.1007/s10998-018-0270-z}.

\bibitem{Griego2026}
S.~Griego,
\emph{$26$-point entropy certificate for $C_{3c}$},
in \emph{Optimization Problems}, \url{https://github.com/teorth/optimizationproblems/pull/70} (2026).

\bibitem{GHR2007}
K.~Gyarmati, F.~Hennecart, and I.~Z.~Ruzsa,
\emph{Sums and differences of finite sets},
Functiones et Approximatio \textbf{37} (2007), no.~1, 175--186.

\bibitem{Iqbal2026f}
R.~Iqbal,
\emph{Exact pure-Shannon proof of $C_{3b} \le C_{\mathrm{all}} \le 122/67$ via $7$-vertex conditional-copy exchangeability},
in \emph{Optimization Problems}, \url{https://github.com/teorth/optimizationproblems/pull/663} (December 2026).

\bibitem{Jaswal2026}
M.~Jaswal,
\emph{Two-law entropy certificate for $C_{3c}$},
Zenodo dataset \url{https://doi.org/10.5281/zenodo.23289305} and \url{https://github.com/teorth/optimizationproblems/pull/221} (2026).

\bibitem{KatzTao1999}
N.~H.~Katz and T.~Tao,
\emph{Bounds on arithmetic projections, and applications to the Kakeya conjecture},
Math.\ Res.\ Lett.\ \textbf{6} (1999), no.~5--6, 625--630.

\bibitem{KatzTao2002}
N.~H.~Katz and T.~Tao,
\emph{New bounds for Kakeya problems},
J.\ Anal.\ Math.\ \textbf{87} (2002), 231--263.

\bibitem{Kawane2026}
R.~R.~Kawane,
\emph{Independent clean-room zero-float replay of Bronder's $73+75$-atom certificate for $C_{3c}$},
verification archive \url{https://github.com/mrsoarer-rgb/c3c-bro2026-independent-replay/tree/2aaf708c8f9794cca9610706a0c9f35d1eb1c605} (December 2026).

\bibitem{Kleinwaks2026c}
L.~J.~Kleinwaks,
\emph{Improved sum--difference inequalities in abelian groups},
Zenodo preprint \url{https://doi.org/10.5281/zenodo.23200806} (2026).

\bibitem{Lemm2015}
M.~Lemm,
\emph{New counterexamples for sums-differences},
Proc.\ Amer.\ Math.\ Soc.\ \textbf{143} (2015), no.~9, 3863--3868.

\bibitem{Lin2026}
Y.~Lin,
\emph{$147$-point entropy certificate for $C_{3c}$},
in \emph{Optimization Problems}, \url{https://github.com/teorth/optimizationproblems/pull/185} (2026).

\bibitem{MI2026}
Mosaic Intelligence,
\emph{$95$-point entropy certificate for $C_{3c}$},
Zenodo dataset \url{https://doi.org/10.5281/zenodo.20794135} (2026).

\bibitem{Pinho2026c}
R.~Pinho,
\emph{Two-law $71+71$-point base-$71$ entropy certificate for $C_{3c}$},
verification archive \url{https://github.com/rpinho/math-certificates/tree/026e4e27da06bf35f543e9e879f4657fb20ce70b/c3c} (December 2026).

\bibitem{PohoataZakharov2024}
C.~Pohoata and D.~Zakharov,
\emph{Generalized arithmetic Kakeya},
preprint, \href{https://arxiv.org/abs/2411.13395}{arXiv:2411.13395} (November 2024).

\bibitem{Seelman2026}
P.~Seelman,
\emph{Two finite base-$256$ sum--difference graph certificates for $C_{3b}$ and $C_{3c}$},
verification archive \url{https://github.com/Aspect5/teorth-certificates/tree/d8a4994157dad6bcf79aab190815129fef6f3cca/3b-3c-kakeya-entropy} (December 2026).

\bibitem{Singletaps2026}
singletaps,
\emph{A common construction for the Katz--Tao exponent and repeated GHZ},
preprint and Lean~4 formalization \url{https://github.com/singletaps/ghz-sum-difference/tree/99add08} (December 2026).

\bibitem{Tao2025}
T.~Tao,
\emph{Sum--difference exponents for boundedly many slopes, and rational complexity},
preprint, \href{https://arxiv.org/abs/2511.15135}{arXiv:2511.15135} (November 2025).

\bibitem{TaoOpt3c}
T.~Tao et al.,
\emph{Optimization Problems: $4$-slope Kakeya-type sum--difference constant ($3\mathrm{c}$)},
\url{https://github.com/teorth/optimizationproblems/blob/main/constants/3c.md} (accessed December 28, 2026).

\bibitem{Tiruviluamala2026a}
N.~Tiruviluamala,
\emph{Two-law $81\times 79$ base-$256$ entropy lower bound for $C_{3c}$},
verification archive \url{https://github.com/theslyprofessor/kakeya-4slope-c3c/tree/de444f9e9fdf059fb6138c1b44a119578ce20d1c} (December 2026).

\bibitem{Tiruviluamala2026b}
N.~Tiruviluamala,
\emph{Two-law $111\times 109$ base-$256$ entropy lower bound for $C_{3c}$ ($115$ digits)},
verification archive \url{https://github.com/theslyprofessor/opt-certs-2026-12/tree/2a842c90cea3fe490f00e7b753cc391c03885c72/C_3c_v3} (December 2026).

\bibitem{Toledo2026a}
C.~Toledo,
\emph{Independent replay of the $147$-point certificate for $C_{3c}$},
Zenodo archive \url{https://doi.org/10.5281/zenodo.23171167} (2026).

\bibitem{Toledo2026b}
C.~Toledo,
\emph{Independent replay of the two-law Jaswal certificate for $C_{3c}$},
\url{https://github.com/carlostoledo1891/cert-machine/tree/992515001c62aa0eb252adffff71974375e87054} (2026).

\bibitem{Watson2026a}
M.~Watson,
\emph{A conditional copy tree gives $C_{3c} \le 477/272$},
expository note and Lean~4 formalization \url{https://github.com/mkwatson/four-slope-below-7-4/blob/11a2eab/PAPER.md} (December 2026).

\bibitem{Watson2026b}
M.~Watson,
\emph{Doubled collisions give $C_{3c} \le 4466/2553$},
expository note and Lean~4 formalization \url{https://github.com/mkwatson/four-slope-below-7-4/tree/11a2eab} (December 2026).

\bibitem{Xu2026}
X.~Xu,
\emph{Bounds for the four-slope sum--difference constant},
preprint and Lean~4 formalization \url{https://github.com/xinxuxin/c3c-four-slope} (December 2026).

\end{thebibliography}
\end{document}